\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Sorts}{\mathcal{S}}
\newcommand{\Func}{\mathcal{F}}
\newcommand{\DefF}{\mathcal{D}}
\newcommand{\ConF}{\mathcal{C}}
\newcommand{\Rules}{\mathcal{R}}
\newcommand{\Vars}{V}
\newcommand{\Terms}{\mathrm{T}}
\newcommand{\Pos}{\mathrm{Pos}}
\newcommand{\RPos}{\mathrm{RPos}}
\newcommand{\DPos}{\mathrm{DPos}}
\newcommand{\UPos}{\mathrm{UPos}}
\newcommand{\MPos}{\mathrm{MPos}}
\newcommand{\TPath}{\mathrm{TPath}}
\newcommand{\BPath}{\mathrm{BPath}}
\newcommand{\grp}{\mathrm{grp}}
\newcommand{\RA}{\mathit{RA}}
\newcommand{\DP}{\mathit{DP}}
\newcommand{\UP}{\mathit{UP}}
\newcommand{\UCP}{\mathit{UCP}}
\newcommand{\DCP}{\mathit{DCP}}
\newcommand{\DACP}{\mathit{DACP}}
\newcommand{\UACP}{\mathit{UACP}}
\newcommand{\Ctop}{\mathit{Ctop}}

\newcommand{\Cctx}{\mathit{Cctx}}
\newcommand{\topf}{\mathrm{top}}
\newcommand{\botf}{\mathrm{bot}}
\newcommand{\ntpf}{\mathrm{ntp}}
\newcommand{\nbtf}{\mathrm{nbt}}
\newcommand{\lftf}{\mathrm{lft}}
\newcommand{\midf}{\mathrm{mid}}
\newcommand{\rgtf}{\mathrm{rgt}}
\newcommand{\hole}{\square}
\newcommand{\doteqind}{\mathrel{\dot{=}}}
\newcommand{\vdashind}{\vdash_{\mathrm{ind}}}
\newcommand{\rew}{\to_{\Rules}}
\newcommand{\rewE}{\to_{\Rules/E}}
\newcommand{\rews}{\overset{*}{\to}_{\Rules}}
\newcommand{\rewEs}{\overset{*}{\to}_{\Rules/E}}
\newcommand{\rewEp}{\overset{+}{\to}_{\Rules/E}}

\newcommand{\convE}{\overset{*}{\leftrightarrow}_{\Rules \cup E}}
\newcommand{\sfname}[1]{\mathsf{#1}}

\title{\textbf{Bilateral, Equational, and Poly-Reflective Term Partitioning\\for Sound Lemma Generation in Inductive Theorem Proving}}
\author{Dominik Klein}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
In automated inductive theorem proving, generalizing common subterms of a conjecture to fresh variables is often essential for proof convergence, yet naive generalization frequently yields false conjectures (\emph{over-generalization}). Urso and Kounalis (2003, 2004) introduced \emph{term partition} and \emph{sound generalization} for monomorphic term rewriting systems (TRSs), guaranteeing that a generalized equation is inductively valid if and only if the original conjecture is. Aoto (FSTTCS 2008) uncovered a counterexample to their downward position criterion, restored soundness, and localized monomorphicness.

In this paper, we observe that the underlying mechanism of term partitioning is the algebra of \emph{cancellative monoids} on constructor ground normal forms, and we leverage this structure to extend term partitioning, sound generalization, and induction-free lemma synthesis along five axes:
(1)~We enlarge the upward and contextual argument classifications to admit \emph{pass-through delegation rules}, \emph{erasing down-contextual rules}, and \emph{tail-recursive accumulator positions} ($\DACP$/$\UACP$), allowing prominent paths to traverse the primary recursive argument of tail-recursive functions such as $\sfname{rev2}$.
(2)~We replace directional top/bottom paths with a \emph{bilateral (3-way) term partition} $\langle \lftf(t,p), \midf(t,p), \rgtf(t,p) \rangle$ along arbitrary prominent paths $\MPos(t)$, and identify \emph{$\otimes$-internalizing (coincide) functions} that certify associativity, object-level self-decomposition, and homomorphism/distributivity lemmas via a constant number of lookups of established classifications---showing that deciding the underlying base-slice criterion under $\UP(f) = 1$ is $\Pi_1^0$-complete.
(3)~We lift the framework to equational rewriting \emph{modulo $AC$} and commutative-monomorphic sorts ($\sfname{Nat}$, multisets): we syntactically bootstrap $AC(f)$ without induction, transfer positions across $(i,j)$-symmetric arguments, resolve an $AC$ unsoundness trap via \emph{direct-match completeness}, and establish cross-sort, non-right-linear diagonal, multi-path, and flattened $AC$-submultiset generalization theorems.
(4)~On unary-monomorphic sorts, we introduce \emph{comparative functions} ($\sfname{max}$, $\sfname{min}$, $\sfname{sub}$, $\sfname{diff}$, $\sfname{leq}$, $\sfname{eq}$), unlocking branched prominent paths, one-sided cancellation and sound generalization inside \emph{non-monomorphic $\sfname{Bool}$ equations}, and zero-search comparative distributivity.
(5)~Addressing Aoto's (2008) open problem on non-monomorphic data types, we generalize monomorphic sorts to \emph{poly-reflective (multi-spine) sorts}, extending bilateral partitioning, sound generalization, and $\otimes_\delta$-internalizing homomorphism synthesis to algebraic data types such as binary trees.
\end{abstract}

\section{Introduction}

Automated reasoning about recursively defined functions over algebraic data types relies heavily on mathematical induction: equations of interest typically hold not in all models of an equational specification, but in its initial (ground) model. Across both explicit induction provers~\cite{BoyerMoore79,Bundy01,BundyRippling05,HutterSengler96,KaufmannManoliosMoore00} and implicit induction frameworks such as inductionless induction, cover-set induction, and rewriting induction~\cite{BouhoulaKounalisRusinowitch95,Comon01,HuetHullot82,KapurZhang95,Reddy90,Stratulat01}, proof search frequently stalls or diverges unless suitable auxiliary lemmas are introduced~\cite{Gramlich05,IrelandBundy96,KapurSubramaniam96,Walsh96}.

One of the most fundamental lemma generation mechanisms is \emph{generalization}: replacing multiple occurrences of a common subterm in a conjecture $s \doteqind t$ by a fresh variable $x$. While generalization can simplify induction steps and unlock induction schemes blocked by compound subterms, an unguarded generalization easily turns a valid inductive theorem into a non-theorem (\emph{over-generalization}), causing hopeless proof attempts. To prevent over-generalization entirely, Urso and Kounalis~\cite{UrsoKounalis03,UrsoKounalis04} introduced \emph{term partition} and \emph{sound generalization} for monomorphic TRSs. Their method guarantees \emph{equivalence} of inductive validity ($\Rules \vdashind s \doteqind t \iff \Rules \vdashind s[x]_p \doteqind t[x]_q$), so the original goal can be safely replaced without backtracking. Subsequently, Aoto~\cite{Aoto08} discovered a counterexample to the main theorem of~\cite{UrsoKounalis04} caused by an overly permissive downward-position definition, restored a variable-linearity condition from~\cite{UrsoKounalis03}, relaxed the monomorphic signature requirement to a sort-local property, and broadened contextual positions.

\paragraph{Limitations of the Existing Framework.}
Despite Aoto's extensions~\cite{Aoto08}, four structural barriers severely limit the theorems obtainable via prominent paths and term partitioning:
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{Directional separation and tail-recursive accumulators.} In~\cite{Aoto08,UrsoKounalis04}, top paths ($\TPath$) cannot traverse downward positions ($\DP$) and bottom paths ($\BPath$) cannot traverse upward positions ($\UP$). Thus ``middle'' subterms such as $w$ in $\sfname{append}(a, \sfname{append}(w, b))$ have no prominent path at all. Worse, standard tail-recursive accumulator definitions---such as $\sfname{rev2}(\sfname{nil}, ys) \to ys$, $\sfname{rev2}(\sfname{cons}(x, xs), ys) \to \sfname{rev2}(xs, \sfname{cons}(x, ys))$---are opaque in their first argument: neither $\TPath$ nor $\BPath$ can enter the recursive argument of $\sfname{rev2}$, even though accumulator functions are canonical targets for generalization in inductive theorem proving. Similarly, pass-through upward wrappers (e.g.\ $\sfname{snoc}(xs, a) \to \sfname{append}(xs, \sfname{cons}(a, \sfname{nil}))$) and single-pass erasing reversals (e.g.\ reverse-and-filter) fall outside Aoto's syntactic criteria.
  \item \emph{Blindness to commutativity and rewriting modulo $AC$.} Even on $\sfname{Nat}$ with standard $\sfname{plus}$, where constructor join is commutative, Aoto's theorem cannot generalize $w$ in $\sfname{plus}(w, u) \doteqind \sfname{plus}(v, w)$ because $w$ sits on a top path on the left and a bottom path on the right. In equational rewriting modulo associativity and commutativity ($AC$)~\cite{JouannaudKirchner86,PetersonStickel81}---ubiquitous for arithmetic and multiset specifications---three further phenomena arise: (a)~functions defined diagonally without right-linearity, such as $\sfname{dbl}(x) \to \sfname{plus}(x, x)$ or $\sfname{weight}(xs) \to \sfname{plus}(\sfname{len}(xs), \sfname{sum}(xs))$; (b)~equations with asymmetric occurrence counts such as $\sfname{dbl}(\sfname{plus}(w, a)) \doteqind \sfname{plus}(w, \sfname{plus}(b, w))$; and (c)~flattened $AC$-clusters such as $\sfname{dbl}(\sfname{plus}(x, \sfname{plus}(a, \sfname{len}(ys))))$, where the generalizable sub-multiset $\{x, \sfname{len}(ys)\}$ does not even form a syntactic subterm.
  \item \emph{An unsoundness trap modulo $AC$.} Just as Aoto~\cite{Aoto08} showed that relaxing $\DP$ breaks soundness, we show (Counterexample~\ref{ex:ac-ucp-counterexample}) that naively applying Aoto's up-contextual definition ($\UCP$) to an $AC$ defined symbol $H \in F_{AC}$ is \emph{unsound}: $AC$-commutation at the root allows rewrite rules to inspect the non-contextual argument and break homomorphic decomposition.
  \item \emph{Exclusion of comparative operations and non-monomorphic sorts.} Multi-argument peeling functions such as $\sfname{max}$, $\sfname{min}$, truncated subtraction $\sfname{sub}$, and comparison predicates $\sfname{leq}, \sfname{eq} : \sfname{Nat} \times \sfname{Nat} \to \sfname{Bool}$ possess no upward, downward, or contextual positions at all (and were explicitly excluded when~\cite{UrsoKounalis04} weakened downward positions). Furthermore, monomorphic sorts require every non-constant constructor of sort $\tau$ to have \emph{uniquely one} argument of sort $\tau$ and a unique constant $\bot^\tau$; extending sound generalization to non-monomorphic equations---both $\sfname{Bool}$-valued predicates and branching data types such as binary trees ($\sfname{Tree}$)---was explicitly left open in Section~5 of~\cite{Aoto08}.
\end{enumerate}

\paragraph{Contributions and Algebraic Perspective.}
Our starting point is a simple algebraic observation: for any monomorphic sort $\tau$, the constructor ground normal forms $(\Terms(\ConF)^\tau, \otimes^\tau, \bot^\tau)$ form a \emph{free monoid}---in particular, a \emph{left- and right-cancellative monoid} with no non-trivial units. The five characteristic positions of~\cite{Aoto08,UrsoKounalis04} correspond precisely to left translations ($\RA, \DP$), right translations ($\UP$), monoid homomorphisms ($\UCP$), and monoid anti-homomorphisms ($\DCP$). Guided by this structure, we make five contributions:
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{Enlarged argument positions (Section~\ref{sec:positions}):} We introduce \emph{compatible upward argument maps} supporting mutual recursion, pass-through delegation rules, and $\varepsilon \in \UPos(t)$ (which simultaneously unlocks erasing branches in $\DCP$), together with \emph{down-} and \emph{up-accumulator contextual positions} ($\DACP$, $\UACP$) for tail-recursive functions.
  \item \textbf{Bilateral partitioning and $\otimes$-internalization (Section~\ref{sec:bilateral}):} For arbitrary prominent paths $p \in \MPos(t)$, we establish an explicit 3-way factorization $t\theta_g\downarrow \equiv \lftf(t,p)\theta_g\downarrow \otimes \midf(t,p)\theta_g\downarrow \otimes \rgtf(t,p)\theta_g\downarrow$ with remainder collapse $\lftf\downarrow \otimes \rgtf\downarrow \equiv t[\bot]_p\downarrow$, strictly subsuming Propositions~19 and~20 of~\cite{Aoto08}. When a defined symbol internalizes $\otimes^\tau$, a constant number of lookups of established classifications certifies associativity, object-level self-decomposition, and zero-search homomorphism/distributivity laws, while deciding the semantic base-slice criterion under $1 = \UP(f)$ is shown to be $\Pi_1^0$-complete.
  \item \textbf{Bootstrapping $AC$, symmetry transfer, and partitioning modulo $AC$ (Section~\ref{sec:modulo-ac}):} On commutative-monomorphic sorts, we characterize inductive commutativity under $1 = \UP(f)$ (showing it automatically implies associativity and certifying $AC(f)$ via a constant number of lookups of established classifications when $2 = \DP(f)$), transfer positions across $(i,j)$-symmetric arguments of arbitrary $n$-ary functions, isolate \emph{direct-match completeness} to avoid Counterexample~\ref{ex:ac-ucp-counterexample}, and establish cross-sort, non-right-linear diagonal, multi-path, and flattened $AC$-submultiset generalization theorems.
  \item \textbf{Comparative functions and non-monomorphic predicates (Section~\ref{sec:comparative}):} From a single left-linear constructor-peeling rule on unary-monomorphic sorts, we derive shift-equivariance ($\sfname{max}, \sfname{min}$) and shift-invariance ($\sfname{sub}, \sfname{diff}, \sfname{leq}, \sfname{eq}, \sfname{cmp}$), yielding branched prominent paths, one-sided cancellation and sound generalization inside \emph{non-monomorphic $\sfname{Bool}$ equations}, and an exact base-slice characterization (with a 3-term syntactic test) for distributivity over comparative functions.
  \item \textbf{Poly-reflective (multi-spine) sorts (Section~\ref{sec:trees}):} We generalize monomorphic sorts to \emph{poly-reflective sorts} (such as binary trees), proving that every \emph{spine selector} $\delta$ equips $\Terms(\ConF)^\tau$ with a cancellative monoid $\otimes_\delta$ and extending bilateral partitioning, sound generalization, and $\otimes_\delta$-internalizing homomorphism synthesis to tree traversals ($\sfname{mirror}$, $\sfname{graftL}$, $\sfname{graftR}$, $\sfname{inorder}$, $\sfname{revSpineL}$). Section~\ref{sec:case-studies} traces five end-to-end inductive proof case studies, and Section~\ref{sec:related-work} contrasts related work.
\end{itemize}

\section{Preliminaries}
\label{sec:prelim}

We follow the many-sorted term rewriting conventions of~\cite{Aoto08,BaaderNipkow98}, extending them cleanly to equational rewriting modulo $E$~\cite{JouannaudKirchner86} (with standard syntactic rewriting recovered when $E = \emptyset$).

\paragraph{Signatures, Terms, Positions, and Contexts.}
Let $\Sorts$ be a set of sorts and $\Func$ be an $\Sorts$-sorted signature equipped with $\mathrm{sort} : \Func \to \Sorts^* \times \Sorts$. We write $f : \tau_1 \times \dots \times \tau_n \to \tau_0$ (or $f : \tau_0$ when $n = 0$) if $\mathrm{sort}(f) = \langle \tau_1 \cdots \tau_n, \tau_0 \rangle$. For each $\tau \in \Sorts$, let $\Vars^\tau$ be a countably infinite set of variables of sort $\tau$, pairwise disjoint across sorts, and $\Vars = \bigcup_{\tau \in \Sorts} \Vars^\tau$. The set $\Terms(\Func, \Vars)^\tau$ of terms of sort $\tau$ and $\Terms(\Func, \Vars) = \bigcup_{\tau \in \Sorts} \Terms(\Func, \Vars)^\tau$ are defined as usual; $\Terms(\Func)^\tau$ and $\Terms(\Func)$ denote the corresponding sets of ground terms. For $t \in \Terms(\Func, \Vars)^\tau$, we write $\mathrm{sort}(t) = \tau$ and denote by $\Vars(t)$ the set of variables occurring in $t$. Syntactic identity of terms is written $\equiv$.

A \emph{position} is a finite sequence of positive integers, with empty sequence $\varepsilon$ and concatenation $p.q$. The set of positions $\Pos(t)$ and subterm $t/p$ at $p \in \Pos(t)$ are defined recursively by $\Pos(x) = \{\varepsilon\}$, $x/\varepsilon \equiv x$ for $x \in \Vars$, and $\Pos(f(t_1, \dots, t_n)) = \{\varepsilon\} \cup \{i.p \mid 1 \le i \le n,\, p \in \Pos(t_i)\}$ with $t/\varepsilon \equiv t$ and $f(t_1, \dots, t_n)/i.p \equiv t_i/p$. For $p \in \Pos(t)$ and $\mathrm{sort}(s) = \mathrm{sort}(t/p)$, $t[s]_p$ denotes the term obtained by replacing $t/p$ with $s$. We write $p \le q$ if $\exists r.\; q = p.r$, $p < q$ if $p \le q$ and $p \neq q$, and $p \mid q$ ($p$ and $q$ are \emph{disjoint}) if neither $p \le q$ nor $q \le p$. Given a finite set $P = \{p_1, \dots, p_k\} \subseteq \Pos(t)$ of pairwise disjoint positions and a term $s$ matching their sort, $t[s]_P$ abbreviates $t[s]_{p_1}\dots[s]_{p_k}$. For $p \in \Pos(t)$ with $t/p \notin \Vars$, $t(p) \in \Func$ denotes the root symbol of $t/p$. We write $t \triangleright u$ ($u$ is a \emph{proper subterm} of $t$) if $u \equiv t/p$ for some $p \in \Pos(t) \setminus \{\varepsilon\}$. A variable $x \in \Vars(t)$ is \emph{linear} in $t$ if $\{p \in \Pos(t) \mid t/p \equiv x\}$ is a singleton.

A \emph{context} $C \in \Terms(\Func \cup \{\hole^\tau \mid \tau \in \Sorts\}, \Vars)$ contains fresh sort-indexed hole constants $\hole^\tau$. In this paper, a context $C[\hole]$ has a single hole occurrence unless stated otherwise; $C[u]$ denotes the result of replacing $\hole^\tau$ by $u$ of sort $\tau$. A \emph{substitution} $\sigma : \Vars \to \Terms(\Func, \Vars)$ is a sort-preserving map with finite domain $\mathrm{dom}(\sigma) = \{x \in \Vars \mid \sigma(x) \not\equiv x\}$, extended homomorphically to terms ($t\sigma$). A substitution $\sigma_g$ is \emph{ground} on $U \subseteq \Vars$ if $U \subseteq \mathrm{dom}(\sigma_g)$ and $x\sigma_g \in \Terms(\Func)$ for all $x \in \mathrm{dom}(\sigma_g)$; as in~\cite{Aoto08}, whenever we write $t\sigma_g$ (or $s\sigma_g \doteqind t\sigma_g$), we assume $\Vars(t) \subseteq \mathrm{dom}(\sigma_g)$ (respectively $\Vars(s) \cup \Vars(t) \subseteq \mathrm{dom}(\sigma_g)$).

\paragraph{Equational Term Rewriting Systems and Inductive Validity.}
An \emph{equation} $l \doteqind r$ is an unordered pair of terms of the same sort. A \emph{rewrite rule} $l \to r$ is an ordered pair of terms of the same sort such that $l(\varepsilon) \in \Func$ and $\Vars(r) \subseteq \Vars(l)$. Given a set of rewrite rules $\Rules$, the sets of \emph{defined symbols} and \emph{constructor symbols} are $\DefF_{\Rules} = \{l(\varepsilon) \mid l \to r \in \Rules\}$ and $\ConF_{\Rules} = \Func \setminus \DefF_{\Rules}$ (subscripts omitted when clear). Terms in $\Terms(\ConF, \Vars)$ are \emph{constructor terms}.

Given a set of equational axioms $E$, let $=_E$ denote the congruence closure of $E$ under substitutions and contexts. An \emph{equational TRS} $(\Rules, E)$ induces the rewrite relation \emph{modulo $E$}, written $s \rewE t$, defined by $\exists s', t'.\; s =_E s' \rew t' =_E t$, where $s' \rew t'$ is a standard rewrite step ($s'/p \equiv l\sigma$ and $t' \equiv s'[r\sigma]_p$ for some $l \to r \in \Rules$). When $E = \emptyset$, $=_E$ is $\equiv$ and $\rewE$ coincides with $\rew$.

Throughout this paper, any axiom set $E$ we consider is \emph{separated and size-preserving}: $E = E_{\ConF} \cup AC(F_{AC})$, where
(i)~$E_{\ConF}$ consists of equations over $\Terms(\ConF, \Vars)$ preserving term size ($|u| = |v|$ whenever $u =_{E_{\ConF}} v$, where $|t| = |\Pos(t)|$), and
(ii)~$F_{AC} \subseteq \DefF$ is a set of binary symbols $f : \tau \times \tau \to \tau$ subject to associativity $f(f(x,y),z) \doteqind f(x,f(y,z))$ and commutativity $f(x,y) \doteqind f(y,x)$.
Notice that for any such $E$, $u =_E v$ implies $|u| = |v|$, and if $c \in \Terms(\ConF)$ and $c =_E u$, then $u \in \Terms(\ConF)$ and $c =_{E_{\ConF}} u$; in particular, every $c \in \Terms(\ConF)$ is $\rewE$-normal.

An equational TRS $(\Rules, E)$ is:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{$E$-terminating} if $\rewE$ is well-founded (no infinite chain $t_0 \rewE t_1 \rewE \cdots$);
  \item \emph{Church--Rosser modulo $E$} (or \emph{$E$-confluent} when $E$-terminating) if $s \convE t$ implies $\exists u, v.\; s \rewEs u =_E v \mathrel{\overset{*}{\leftarrow}_{\Rules/E}} t$;
  \item \emph{sufficiently complete modulo $E$} if for every $t_g \in \Terms(\Func)$ there exists $c_g \in \Terms(\ConF)$ with $t_g \convE c_g$.
\end{itemize}
If $(\Rules, E)$ is $E$-terminating, Church--Rosser modulo $E$, and sufficiently complete modulo $E$, then every ground term $t_g \in \Terms(\Func)$ reduces via $\rewEs$ to a constructor normal form $t_g\downarrow \in \Terms(\ConF)$ that is \emph{unique up to $=_{E_{\ConF}}$} (and syntactically unique when $E_{\ConF} = \emptyset$). An equation $s \doteqind t$ is an \emph{inductive theorem} of $(\Rules, E)$, written $\Rules/E \vdashind s \doteqind t$ (or $\Rules \vdashind s \doteqind t$ when $E = \emptyset$), if $s\sigma_g \convE t\sigma_g$---equivalently, $s\sigma_g\downarrow =_{E_{\ConF}} t\sigma_g\downarrow$---for every ground substitution $\sigma_g$. A sort $\tau \in \Sorts$ is \emph{ground-inhabited} if $\Terms(\Func)^\tau \neq \emptyset$ (every monomorphic or poly-reflective sort $\tau$ is automatically ground-inhabited via $\bot^\tau \in \Terms(\ConF)^\tau$); a term $u$ (or equation $s \doteqind t$) has \emph{ground-inhabited variable sorts} if $\Terms(\Func)^{\mathrm{sort}(y)} \neq \emptyset$ for every $y \in \Vars(u)$ (respectively, every $y \in \Vars(s) \cup \Vars(t)$).

\begin{lemma}[Well-foundedness of $\rewE$ union subterm modulo $E$]
\label{lem:wf-subterm-E}
Let $(\Rules, E)$ be $E$-terminating with size-preserving $E$. Define $u \triangleright_E v$ iff $\exists u', v'.\; u =_E u' \triangleright v' =_E v$. Then $(\rewE \cup \triangleright_E)^+$ is well-founded.
\end{lemma}
\begin{proof}
Suppose for contradiction that $t_0 \succ t_1 \succ t_2 \succ \cdots$ is an infinite chain with ${\succ} = (\rewE \cup \triangleright_E)$. Because $u \triangleright_E v$ implies $|u| > |v|$, there cannot be infinitely many consecutive $\triangleright_E$ steps. Grouping consecutive $\rewE$ steps, if only finitely many $\rewE$ steps occur in the entire chain, its tail consists solely of $\triangleright_E$ steps, impossible. Otherwise, we can write the chain in segments
$t_{k_m} \rewEs u_m =_E C_m[v_m] \triangleright C_m[v_m]/p_m \equiv v_m =_E t_{k_m + 1}$ ($m \ge 0$, where $C_m[\hole]$ may be $\hole$ if no $\triangleright_E$ step separates two $\rewE$ steps, and infinitely many segments contain at least one $\rewE$ step). Since both $\rewE$ and $=_E$ are closed under contexts, wrapping the $m$-th segment inside $C_0[C_1[\cdots C_{m-1}[\hole]\cdots]]$ produces an infinite $\rewE$-reduction starting from $t_0$, contradicting $E$-termination.
\end{proof}

\emph{Standing Assumption:} Throughout Sections~\ref{sec:positions}--\ref{sec:bilateral} and~\ref{sec:trees} we fix a standard TRS $\Rules$ ($E = \emptyset$) that is sufficiently complete, terminating, and confluent; Sections~\ref{sec:modulo-ac}--\ref{sec:comparative} treat general $(\Rules, E)$ satisfying the corresponding properties modulo $E$ (recovering standard TRSs when $E = \emptyset$).

\section{Enlarged Characteristic Argument Positions}
\label{sec:positions}

We begin by recalling Aoto's localized notion of monomorphic sort, join operator, and downward argument maps~\cite{Aoto08}, and then strictly enlarge the upward and contextual position classes.

\begin{definition}[Monomorphic sort and join operator~\cite{Aoto08}]
\label{def:monomorphic}
\begin{enumerate}[leftmargin=1.8em]
  \item A sort $\tau \in \Sorts$ is \emph{monomorphic} if (i)~there is a unique constructor constant of sort $\tau$, denoted $\bot^\tau \in \ConF$ (or $\bot$), and (ii)~for every non-constant constructor $g \in \ConF$ with $g : \tau_1 \times \dots \times \tau_n \to \tau$ ($n \ge 1$), there exists a unique $i \in \{1, \dots, n\}$ such that $\tau_i = \tau$, called the \emph{reflective argument position} of $g$ and written $\RA(g) = i$. A variable, term, or equation is \emph{monomorphic} if its sort is monomorphic.
  \item For a term $t$, the set $\RPos(t)$ of \emph{reflective positions} is defined by $\varepsilon \in \RPos(t)$, and $i.p \in \RPos(g(t_1, \dots, t_n))$ whenever $g \in \ConF$, $i = \RA(g)$, and $p \in \RPos(t_i)$. Since $\RPos(t)$ is linearly ordered by $\le$, its maximum element for monomorphic $t$ is the \emph{greatest reflective position}, written $\grp(t)$.
  \item For a monomorphic sort $\tau$ and $s_g, t_g \in \Terms(\ConF)^\tau$, their \emph{join} is $s_g \otimes^\tau t_g \equiv s_g[t_g]_{\grp(s_g)}$ (superscript omitted when clear).
\end{enumerate}
\end{definition}

\begin{lemma}[Cancellative monoid properties of $\otimes$~\cite{Aoto08}]
\label{lem:join-props}
For all monomorphic $s_g, t_g, u_g \in \Terms(\ConF)^\tau$:
(1)~$s_g \otimes t_g \equiv s_g \otimes u_g \implies t_g \equiv u_g$, and $s_g \otimes t_g \equiv u_g \otimes t_g \implies s_g \equiv u_g$;
(2)~$(s_g \otimes t_g) \otimes u_g \equiv s_g \otimes (t_g \otimes u_g)$;
(3)~$p \in \RPos(u_g) \implies u_g[s_g \otimes t_g]_p \equiv u_g[s_g]_p \otimes t_g$;
(4)~$\bot \otimes t_g \equiv t_g$, $s_g \otimes \bot \equiv s_g$, and $s_g \otimes t_g \equiv \bot \implies s_g \equiv t_g \equiv \bot$.
Moreover, for any monomorphic $t_g, u_g \in \Terms(\Func)^\tau$ and $p \in \RPos(t_g)$, $t_g[u_g]_p\downarrow \equiv t_g[\bot]_p\downarrow \otimes u_g\downarrow$.
\end{lemma}

\begin{definition}[Compatible downward argument map~\cite{Aoto08}]
\label{def:dp}
A \emph{downward argument map} is a partial function $\DP : \DefF \rightharpoonup \mathbb{N}$ such that if $i = \DP(f)$ for $f : \tau_1 \times \dots \times \tau_n \to \tau_0$, then $1 \le i \le n$, $\tau_i = \tau_0$, and $\tau_0$ is monomorphic. The set $\DPos(t)$ of \emph{downward positions} in $t$ is given by: (i)~$\varepsilon \in \DPos(t)$; (ii)~if $t \equiv g(t_1, \dots, t_n)$ with $g \in \ConF$, $i = \RA(g)$, and $p \in \DPos(t_i)$, then $i.p \in \DPos(t)$; (iii)~if $t \equiv f(t_1, \dots, t_n)$ with $f \in \DefF$, $i = \DP(f)$, and $p \in \DPos(t_i)$, then $i.p \in \DPos(t)$.
The map $\DP$ is \emph{compatible with $\Rules$} if for every $f \in \mathrm{dom}(\DP)$ with $i = \DP(f)$ and every $l \equiv f(l_1, \dots, l_n) \to r \in \Rules$, $l_i$ is a linear variable in $l$ and there exists $p \in \DPos(r)$ such that $r/p \equiv l_i$ and $l_i$ is linear in $r$.
\end{definition}

When $\DP$ is compatible with $\Rules$, Lemma~10 of~\cite{Aoto08} yields $t_g[u_g]_p\downarrow \equiv t_g[\bot]_p\downarrow \otimes u_g\downarrow$ for all monomorphic $t_g, u_g \in \Terms(\Func)$ and $p \in \DPos(t_g)$ (a generalized proof covering equational TRSs appears in Theorem~\ref{thm:ac-positions}).

\subsection{Pass-Through Upward Argument Maps and Erasing Down-Contextual Rules}

In~\cite{Aoto08} (Definition~11), upward argument positions ($\UP$) are restricted in two asymmetric ways relative to $\DP$: (a)~$\varepsilon$ is excluded from $\UPos(t)$, and (b)~pass-through delegation rules $f(l_1, \dots, x, \dots, l_n) \to r$ (where $x$ is forwarded to an upward position of $r$ without constructor case-splitting, as in $\sfname{snoc}(xs, a) \to \sfname{append}(xs, \sfname{cons}(a, \sfname{nil}))$) and mutually recursive upward helpers are disallowed. Removing both restrictions not only captures upward delegation, but also repairs an asymmetry in $\DCP$: in~\cite{Aoto08}, $\UCP$ admits erasing filter rules ($\sfname{filter}(\sfname{cons}(0, xs)) \to \sfname{filter}(xs)$) via $\varepsilon \in \DPos(r)$, whereas $\DCP$ rejected single-pass filter-and-reverse ($\sfname{rev\_nz}(\sfname{cons}(0, xs)) \to \sfname{rev\_nz}(xs)$) solely because $\varepsilon \notin \UPos(r)$.

\begin{definition}[Compatible upward argument map]
\label{def:up-ext}
\begin{enumerate}[leftmargin=1.8em]
  \item An \emph{upward argument map} is a partial function $\UP : \DefF \rightharpoonup \mathbb{N}$ such that if $i = \UP(f)$ for $f : \tau_1 \times \dots \times \tau_n \to \tau_0$, then $1 \le i \le n$, $\tau_i = \tau_0$, and $\tau_0$ is monomorphic.
  \item Given $\UP$, the set $\UPos(t)$ of \emph{upward positions} in $t$ is defined by: (i)~$\varepsilon \in \UPos(t)$; and (ii)~if $t \equiv f(t_1, \dots, t_n)$ with $f \in \DefF$, $i = \UP(f)$, and $p \in \UPos(t_i)$, then $i.p \in \UPos(t)$.
  \item $\UP$ is \emph{compatible with $\Rules$} if for every $f \in \mathrm{dom}(\UP)$ with $i = \UP(f)$ and every rule $l \equiv f(l_1, \dots, l_n) \to r \in \Rules$, one of the following holds:
  \begin{enumerate}[label=(\alph*)]
    \item \emph{(Base rule)} $l_i \equiv \bot^{\tau_0}$;
    \item \emph{(Step rule)} $l_i \equiv u[x]_p \in \Terms(\ConF, \Vars)$ with $p \in \RPos(u) \setminus \{\varepsilon\}$, $x$ linear in $l$, and $r \equiv u[l[x]_i]_p$;
    \item \emph{(Pass-through rule)} $l_i \equiv x \in \Vars$ is linear in $l$ and in $r$, and $r/q \equiv x$ for some $q \in \UPos(r)$.
  \end{enumerate}
\end{enumerate}
\end{definition}

\begin{remark}
In contrast to pass-through rules~(c), one cannot relax step rules~(b) to $r \equiv u[r']_p$ with $r'/q \equiv l[x]_i$ for $q \in \UPos(r') \setminus \{\varepsilon\}$. For instance, if $h(y) \to \sfname{append}(y, \sfname{cons}(0, \sfname{nil}))$ ($1 = \UP(h)$) and $f(\sfname{nil}) \to \sfname{nil}$, $f(\sfname{cons}(a, xs)) \to \sfname{cons}(a, h(f(xs)))$, then $f(\sfname{cons}(a, \sfname{nil}))\downarrow \equiv \sfname{cons}(a, \sfname{cons}(0, \sfname{nil})) \not\equiv \sfname{cons}(a, \sfname{nil}) \otimes f(\sfname{nil})\downarrow$.
\end{remark}

\begin{theorem}[Decomposition at upward positions]
\label{thm:up-decomp}
Suppose $\UP$ is compatible with $\Rules$. For all monomorphic $t_g, u_g \in \Terms(\Func)$ and $q \in \UPos(t_g)$, we have $t_g[u_g]_q\downarrow \equiv u_g\downarrow \otimes t_g[\bot]_q\downarrow$.
\end{theorem}
\begin{proof}
By confluence and sufficient completeness, $t_g[u_g]_q\downarrow \equiv t_g[u_g\downarrow]_q\downarrow$ with $u_g\downarrow \in \Terms(\ConF)$, so it suffices to show $s_g[w]_q\downarrow \equiv w \otimes s_g[\bot]_q\downarrow$ for all $s_g \in \Terms(\Func)$, $q \in \UPos(s_g)$, and $w \in \Terms(\ConF)$. By Lemma~\ref{lem:wf-subterm-E} (with $E = \emptyset$), ${\succ_1} = (\rew \cup \triangleright)^+$ is well-founded. We induct on $\mu(s_g, q, w) = \langle s_g[\bot]_q, |w| \rangle$ ordered lexicographically by $(\succ_1, >_{\mathbb{N}})_{\mathrm{lex}}$:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Case $q = \varepsilon$:} $s_g[w]_\varepsilon\downarrow \equiv w \equiv w \otimes \bot \equiv w \otimes s_g[\bot]_\varepsilon\downarrow$.
  \item \emph{Case $q = i.q'$ with $q' \neq \varepsilon$:} Write $s_g \equiv f(s_1, \dots, s_n)$ with $i = \UP(f)$ and $q' \in \UPos(s_i)$. Since $s_g[\bot]_{i.q'} \triangleright s_i[\bot]_{q'}$, the IH applies to $(s_i, q', w)$, yielding $s_i[w]_{q'}\downarrow \equiv w \otimes c_i$ where $c_i \equiv s_i[\bot]_{q'}\downarrow \in \Terms(\ConF)$. Because $q' \neq \varepsilon$, Definition~\ref{def:up-ext}(2) forces $s_i(\varepsilon) \in \DefF$, so $s_i[\bot]_{q'} \notin \Terms(\ConF)$ and therefore $s_i[\bot]_{q'} \overset{+}{\to}_{\Rules} c_i$. Letting $c_j \equiv s_j\downarrow \in \Terms(\ConF)$ for all $j \neq i$, we have
  $s_g[\bot]_{i.q'} \overset{+}{\to}_{\Rules} f(c_1, \dots, c_i, \dots, c_n) \triangleright^* f(c_1, \dots, \bot, \dots, c_n) \equiv: s'_g$.
  Hence $s_g[\bot]_{i.q'} \succ_1 s'_g[\bot]_i$, so we may apply the IH to $(s'_g, i, w \otimes c_i)$ and to $(s'_g, i, c_i)$:
  \begin{align*}
    s_g[w]_{i.q'}\downarrow &\equiv s'_g[w \otimes c_i]_i\downarrow \equiv (w \otimes c_i) \otimes s'_g[\bot]_i\downarrow \\
    &\equiv w \otimes \big(c_i \otimes s'_g[\bot]_i\downarrow\big) \equiv w \otimes s'_g[c_i]_i\downarrow \equiv w \otimes s_g[\bot]_{i.q'}\downarrow.
  \end{align*}
  \item \emph{Case $q = i$:} Write $s_g \equiv f(s_1, \dots, s_n)$ with $i = \UP(f)$. If some $s_j$ ($j \neq i$) is reducible, then $s_g[\bot]_i \overset{+}{\to}_{\Rules} f(s_1\downarrow, \dots, \bot, \dots, s_n\downarrow)$, decreasing component~1; confluence and the IH complete the step. Assume now $s_j \equiv c_j \in \Terms(\ConF)$ for all $j \neq i$. If $w \equiv \bot$, both sides equal $s_g[\bot]_i\downarrow$. If $w \not\equiv \bot$, all arguments of $s_g[w]_i \equiv f(c_1, \dots, w, \dots, c_n)$ are normal, so by sufficient completeness $s_g[w]_i$ reduces at $\varepsilon$ via some rule $l \to r \in \Rules$ and substitution $\sigma$. Since $w \not\equiv \bot$, $l \to r$ cannot be a base rule:
  \begin{itemize}[leftmargin=1.4em]
    \item If $l \to r$ is a step rule~(b), then $w \equiv u\sigma[w']_p$ with $w' \equiv \sigma(x) \in \Terms(\ConF)$ and $|w'| < |w|$ (as $p \neq \varepsilon$), while $s_g[\bot]_i$ is unchanged, so $\mu(s_g, i, w') <_{\mathrm{lex}} \mu(s_g, i, w)$. Moreover, $s_g[w]_i \rew u\sigma[s_g[w']_i]_p$ by linearity of $x$ in $l$. Applying Lemma~\ref{lem:join-props} (at $p \in \RPos(u\sigma)$) and the IH gives
    $s_g[w]_i\downarrow \equiv u\sigma[\bot]_p\downarrow \otimes s_g[w']_i\downarrow \equiv u\sigma[\bot]_p \otimes (w' \otimes s_g[\bot]_i\downarrow) \equiv (u\sigma[\bot]_p \otimes w') \otimes s_g[\bot]_i\downarrow \equiv w \otimes s_g[\bot]_i\downarrow$.
    \item If $l \to r$ is a pass-through rule~(c), let $\sigma_0 = \sigma[x := \bot]$. By linearity of $x$ in $l$ and $r$ with $r/q_r \equiv x$ ($q_r \in \UPos(r)$), we have $q_r \in \UPos(r\sigma_0)$, $s_g[w]_i \rew (r\sigma_0)[w]_{q_r}$, and $s_g[\bot]_i \rew (r\sigma_0)[\bot]_{q_r}$. Thus $s_g[\bot]_i \succ_1 (r\sigma_0)[\bot]_{q_r}$, and the IH on $(r\sigma_0, q_r, w)$ yields $s_g[w]_i\downarrow \equiv (r\sigma_0)[w]_{q_r}\downarrow \equiv w \otimes (r\sigma_0)[\bot]_{q_r}\downarrow \equiv w \otimes s_g[\bot]_i\downarrow$. \qedhere
  \end{itemize}
\end{itemize}
\end{proof}

With $\UPos(r)$ enlarged as in Definition~\ref{def:up-ext}(2), we retain Aoto's Definition~13~\cite{Aoto08} verbatim for $\DCP(f)$ and $\UCP(f)$: for $f : \tau_1 \times \dots \times \tau_n \to \tau$ with $\tau, \tau_i$ monomorphic, $i = \DCP(f)$ (resp.\ $i = \UCP(f)$) iff for every $l \equiv f(l_1, \dots, l_n) \to r \in \Rules$, either ($l_i \equiv \bot^{\tau_i}$ and $r \equiv \bot^\tau$) or ($l_i \equiv u[x]_p \in \Terms(\ConF, \Vars)$ with $p \in \RPos(u) \setminus \{\varepsilon\}$, $x$ linear in $l$ and $r$, and $r/q \equiv l[x]_i$ for some $q \in \UPos(r)$, resp.\ $q \in \DPos(r)$). Because Theorem~\ref{thm:up-decomp} holds for all $q \in \UPos(r)$ (including $q = \varepsilon$), Lemma~14 of~\cite{Aoto08} continues to hold:
\begin{align}
  i = \DCP(f) &\implies t_g[\bot]_i\downarrow \equiv \bot \;\land\; t_g[u_g \otimes v_g]_i\downarrow \equiv t_g[v_g]_i\downarrow \otimes t_g[u_g]_i\downarrow, \label{eq:dcp}\\
  i = \UCP(f) &\implies t_g[\bot]_i\downarrow \equiv \bot \;\land\; t_g[u_g \otimes v_g]_i\downarrow \equiv t_g[u_g]_i\downarrow \otimes t_g[v_g]_i\downarrow. \label{eq:ucp}
\end{align}

\begin{example}
\label{ex:snoc-revnz}
Over $\Sorts = \{\sfname{Nat}, \sfname{List}\}$ with $\ConF = \{0, \sfname{s}, \sfname{nil}, \sfname{cons}\}$ and standard $\sfname{append}$ ($1 = \UP(\sfname{append})$, $2 = \DP(\sfname{append})$), consider:
\[
  \sfname{snoc}(xs, a) \to \sfname{append}(xs, \sfname{cons}(a, \sfname{nil})), \quad
  \begin{cases}
    \sfname{rev\_nz}(\sfname{nil}) \to \sfname{nil} \\
    \sfname{rev\_nz}(\sfname{cons}(0, xs)) \to \sfname{rev\_nz}(xs) \\
    \sfname{rev\_nz}(\sfname{cons}(\sfname{s}(n), xs)) \to \sfname{snoc}(\sfname{rev\_nz}(xs), \sfname{s}(n)).
  \end{cases}
\]
Under Definition~\ref{def:up-ext}, $\UP = \{\sfname{append} \mapsto 1, \sfname{snoc} \mapsto 1\}$ is compatible with $\Rules$ (via pass-through position $q = 1 \in \UPos(\sfname{append}(\dots))$). Consequently, in $\sfname{rev\_nz}$, the second rule satisfies $\DCP$ with $q = \varepsilon \in \UPos(r)$ and the third rule satisfies $\DCP$ with $q = 1 \in \UPos(\sfname{snoc}(\dots))$, establishing $1 = \DCP(\sfname{rev\_nz})$. Neither $\UP(\sfname{snoc})$ nor $\DCP(\sfname{rev\_nz})$ is defined in~\cite{Aoto08,UrsoKounalis04}.
\end{example}

\subsection{Accumulator Contextual Positions (\texorpdfstring{$\DACP$ and $\UACP$}{DACP and UACP})}

Tail-recursive functions accumulate intermediate results in an extra parameter $k$ while recursing on parameter $i$. Because the base rule returns the accumulator $l_k$ rather than $\bot$, and the step rule modifies argument $k$ in the recursive call, argument $i$ is neither $\UCP$ nor $\DCP$. Nevertheless, when $k$ itself is a downward or upward argument position of $f$, argument $i$ obeys a clean \emph{affine} monoid law.

\begin{definition}[Accumulator contextual positions]
\label{def:acp}
Let $f \in \DefF$ have sort $\tau_1 \times \dots \times \tau_n \to \tau$ with $\tau$ monomorphic, and let $i, k \in \{1, \dots, n\}$ ($i \neq k$) with $\tau_i$ monomorphic and $\tau_k = \tau$.
\begin{enumerate}[leftmargin=1.8em]
  \item $(i, k) \in \DACP(f)$ (\emph{down-accumulator contextual}) if $k = \DP(f)$ and for every rule $l \equiv f(l_1, \dots, l_n) \to r \in \Rules$:
  \begin{itemize}[leftmargin=1.4em]
    \item either $l_i \equiv \bot^{\tau_i}$ and $r \equiv l_k$,
    \item or $l_i \equiv u[x]_p \in \Terms(\ConF, \Vars)$ with $p \in \RPos(u) \setminus \{\varepsilon\}$, $x$ linear in $l$, and $r \equiv l[x]_i[w]_k$ where $x \notin \Vars(w)$, $l_k$ is linear in $w$, and $w/q \equiv l_k$ for some $q \in \DPos(w)$.
  \end{itemize}
  \item $(i, k) \in \UACP(f)$ (\emph{up-accumulator contextual}) if $k = \UP(f)$ and the same conditions hold with $q \in \UPos(w)$ in place of $q \in \DPos(w)$.
\end{enumerate}
\end{definition}

\begin{example}
\label{ex:accumulators}
Standard tail-recursive definitions immediately satisfy Definition~\ref{def:acp}:
\begin{itemize}[leftmargin=1.8em]
  \item Tail-recursive reverse: $\sfname{rev2}(\sfname{nil}, ys) \to ys$, $\sfname{rev2}(\sfname{cons}(x, xs), ys) \to \sfname{rev2}(xs, \sfname{cons}(x, ys))$ has $2 = \DP(\sfname{rev2})$ and $(1, 2) \in \DACP(\sfname{rev2})$.
  \item Tail-recursive length/sum/multiplication: $\sfname{len\_acc}(\sfname{cons}(x, xs), y) \to \sfname{len\_acc}(xs, \sfname{s}(y))$ and $\sfname{sum\_acc}(\sfname{cons}(x, xs), y) \to \sfname{sum\_acc}(xs, \sfname{plus}(x, y))$ (with $2 = \DP(\sfname{plus})$) satisfy $(1, 2) \in \DACP$; $\sfname{mult\_acc}(\sfname{s}(x), y, z) \to \sfname{mult\_acc}(x, y, \sfname{plus}(y, z))$ satisfies $(1, 3) \in \DACP(\sfname{mult\_acc})$.
  \item Tail-recursive list copy: the rules $\sfname{copy\_acc}(\sfname{nil}, ys) \to ys$ and
  \[
    \sfname{copy\_acc}(\sfname{cons}(x, xs), ys) \;\to\; \sfname{copy\_acc}(xs, \sfname{snoc}(ys, x))
  \]
  satisfy $2 = \UP(\sfname{copy\_acc})$ (by Definition~\ref{def:up-ext}(3c)) and $(1, 2) \in \UACP(\sfname{copy\_acc})$.
\end{itemize}
\end{example}

\begin{lemma}[Decomposition at accumulator contextual positions]
\label{lem:acp-decomp}
Let $t_g \in \Terms(\Func)$ with $t_g(\varepsilon) = f$ and let $u_g, v_g \in \Terms(\ConF)^{\tau_i}$.
\begin{enumerate}[leftmargin=1.8em]
  \item If $(i, k) \in \DACP(f)$, then $t_g[\bot]_i\downarrow \equiv (t_g/k)\downarrow$ and
  \[
    t_g[u_g \otimes v_g]_i\downarrow \;\equiv\; t_g[v_g]_i[\bot]_k\downarrow \;\otimes\; t_g[u_g]_i\downarrow \;\equiv\; t_g[v_g]_i[\bot]_k\downarrow \;\otimes\; t_g[u_g]_i[\bot]_k\downarrow \;\otimes\; (t_g/k)\downarrow.
  \]
  \item If $(i, k) \in \UACP(f)$, then $t_g[\bot]_i\downarrow \equiv (t_g/k)\downarrow$ and
  \[
    t_g[u_g \otimes v_g]_i\downarrow \;\equiv\; t_g[u_g]_i\downarrow \;\otimes\; t_g[v_g]_i[\bot]_k\downarrow \;\equiv\; (t_g/k)\downarrow \;\otimes\; t_g[u_g]_i[\bot]_k\downarrow \;\otimes\; t_g[v_g]_i[\bot]_k\downarrow.
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
We prove~(1); (2)~is completely dual using Theorem~\ref{thm:up-decomp}. Let $c_j \equiv (t_g/j)\downarrow \in \Terms(\ConF)$ for $j \neq i$ and write $F(z, y) \equiv f(c_1, \dots, z_i, \dots, y_k, \dots, c_n)$. In $F(\bot, c_k)$, all arguments are normal constructor terms, so by sufficient completeness $F(\bot, c_k)$ reduces at $\varepsilon$; since $\bot$ cannot match $u[x]_p$ with $p \neq \varepsilon$, a base rule applies and $F(\bot, c_k) \rew c_k$, proving $t_g[\bot]_i\downarrow \equiv c_k$. Moreover, since $k = \DP(f)$, Lemma~10 of~\cite{Aoto08} gives $F(z, c_k)\downarrow \equiv F(z, \bot)\downarrow \otimes c_k$. We prove $F(u_g \otimes v_g, c_k)\downarrow \equiv F(v_g, \bot)\downarrow \otimes F(u_g, c_k)\downarrow$ by induction on $|u_g|$ simultaneously for all $c_k \in \Terms(\ConF)^\tau$:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Base $u_g \equiv \bot$:} $F(\bot \otimes v_g, c_k)\downarrow \equiv F(v_g, c_k)\downarrow \equiv F(v_g, \bot)\downarrow \otimes c_k \equiv F(v_g, \bot)\downarrow \otimes F(\bot, c_k)\downarrow$.
  \item \emph{Step $u_g \not\equiv \bot$:} By sufficient completeness, $F(u_g, c_k)$ reduces at $\varepsilon$ by a step rule $l \to l[x]_i[w]_k$ with substitution $\sigma$, where $u_g \equiv u\sigma[u']_p$, $u' \equiv \sigma(x) \in \Terms(\ConF)$, $|u'| < |u_g|$, and $F(u_g, c_k) \rew F(u', w\sigma)$. By Lemma~\ref{lem:join-props}(3) ($p \in \RPos(u\sigma)$), $u_g \otimes v_g \equiv u\sigma[u' \otimes v_g]_p$. Setting $\sigma' = \sigma[x := u' \otimes v_g]$, linearity of $x$ in $l$ and $x \notin \Vars(w)$ yield $w\sigma' \equiv w\sigma$ and $F(u_g \otimes v_g, c_k) \equiv l\sigma' \rew F(u' \otimes v_g, w\sigma)$. Letting $c'_k \equiv (w\sigma)\downarrow \in \Terms(\ConF)$, the IH on $|u'| < |u_g|$ yields
  $F(u_g \otimes v_g, c_k)\downarrow \equiv F(u' \otimes v_g, c'_k)\downarrow \equiv F(v_g, \bot)\downarrow \otimes F(u', c'_k)\downarrow \equiv F(v_g, \bot)\downarrow \otimes F(u_g, c_k)\downarrow$.
\end{itemize}
Expanding $F(u_g, c_k)\downarrow \equiv F(u_g, \bot)\downarrow \otimes c_k$ gives the three-factor identity.
\end{proof}

\section{Bilateral (3-Way) Term Partitioning and Sound Generalization}
\label{sec:bilateral}

\subsection{Monomorphic Prominent Paths and Universal Bilateral Factorization}

Rather than splitting paths into disjoint top paths ($\TPath$) and bottom paths ($\BPath$), we now allow prominent paths to compose \emph{any} sequence of characteristic positions and track both the left prefix and right suffix around the extracted middle factor.

\begin{definition}[Monomorphic prominent paths and bilateral components]
\label{def:bilateral}
For any monomorphic term $t$, the set $\MPos(t)$ of \emph{monomorphic prominent paths} is the smallest set satisfying $\varepsilon \in \MPos(t)$ and $i.p' \in \MPos(f(t_1, \dots, t_n))$ whenever $p' \in \MPos(t_i)$ and either $i \in \{\RA(f), \DP(f), \UP(f), \UCP(f), \DCP(f)\}$ or $(i, k) \in \DACP(f) \cup \UACP(f)$ for some $k$.

For $p \in \MPos(t)$, we define terms $\lftf(t, p)$, $\rgtf(t, p) \in \Terms(\Func, \Vars)^{\mathrm{sort}(t)}$ and a single-hole context $\Cctx_{t, p}$ recursively as follows (assuming compatible $\DP, \UP$, where at most one clause applies to a given $(f, i)$; if both $i = \DP(f)$ and $i = \UP(f)$ were possible, only $f(x) \to x$ can occur and both clauses give $\bot$):
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}llll@{}}
\toprule
Case for $(t, p)$ & $\lftf(t, p)$ & $\Cctx_{t, p}$ & $\rgtf(t, p)$ \\
\midrule
$p = \varepsilon$ & $\bot$ & $\hole$ & $\bot$ \\
$p = i.p'$, $i \in \{\RA(f), \DP(f)\}$ & $t[\lftf(t_i, p')]_i$ & $\Cctx_{t_i, p'}$ & $\rgtf(t_i, p')$ \\
$p = i.p'$, $i = \UP(f)$ & $\lftf(t_i, p')$ & $\Cctx_{t_i, p'}$ & $t[\rgtf(t_i, p')]_i$ \\
$p = i.p'$, $i = \UCP(f)$ & $t[\lftf(t_i, p')]_i$ & $t[\Cctx_{t_i, p'}]_i$ & $t[\rgtf(t_i, p')]_i$ \\
$p = i.p'$, $i = \DCP(f)$ & $t[\rgtf(t_i, p')]_i$ & $t[\Cctx_{t_i, p'}]_i$ & $t[\lftf(t_i, p')]_i$ \\
$p = i.p'$, $(i, k) \in \DACP(f)$ & $t[\rgtf(t_i, p')]_i[\bot]_k$ & $t[\Cctx_{t_i, p'}]_i[\bot]_k$ & $t[\lftf(t_i, p')]_i$ \\
$p = i.p'$, $(i, k) \in \UACP(f)$ & $t[\lftf(t_i, p')]_i$ & $t[\Cctx_{t_i, p'}]_i[\bot]_k$ & $t[\rgtf(t_i, p')]_i[\bot]_k$ \\
\bottomrule
\end{tabular}
\end{center}
The \emph{middle part} is $\midf(t, p) \equiv \Cctx_{t, p}[t/p]$. Observe that for any term $u$ of sort $\mathrm{sort}(t/p)$, $\lftf(t[u]_p, p) \equiv \lftf(t, p)$, $\rgtf(t[u]_p, p) \equiv \rgtf(t, p)$, and $\Cctx_{t[u]_p, p} \equiv \Cctx_{t, p}$.
\end{definition}

\begin{theorem}[Universal Bilateral Factorization]
\label{thm:bilateral-factor}
Let $t$ be a monomorphic term and $p \in \MPos(t)$. For every ground substitution $\theta_g$:
\begin{enumerate}[leftmargin=1.8em]
  \item $t\theta_g\downarrow \;\equiv\; \lftf(t, p)\theta_g\downarrow \;\otimes\; \midf(t, p)\theta_g\downarrow \;\otimes\; \rgtf(t, p)\theta_g\downarrow$;
  \item \emph{(Remainder collapse)} $\lftf(t, p)\theta_g\downarrow \;\otimes\; \rgtf(t, p)\theta_g\downarrow \;\equiv\; t[\bot]_p\theta_g\downarrow$;
  \item $\Cctx_{t, p}[\bot]\theta_g\downarrow \;\equiv\; \bot$.
\end{enumerate}
\end{theorem}
\begin{proof}
By induction on $p$. For $p = \varepsilon$, $\lftf(t,\varepsilon)\theta_g\downarrow \equiv \bot \equiv \rgtf(t,\varepsilon)\theta_g\downarrow$ and $\midf(t,\varepsilon)\theta_g\downarrow \equiv t\theta_g\downarrow$, so (1)--(3) hold trivially. For $p = i.p'$ with $t \equiv f(t_1, \dots, t_n)$, let $L_i \equiv \lftf(t_i, p')\theta_g\downarrow$, $M_i \equiv \midf(t_i, p')\theta_g\downarrow$, and $R_i \equiv \rgtf(t_i, p')\theta_g\downarrow$. By the IH, $t_i\theta_g\downarrow \equiv L_i \otimes M_i \otimes R_i$, $L_i \otimes R_i \equiv t_i[\bot]_{p'}\theta_g\downarrow$, and $\Cctx_{t_i, p'}[\bot]\theta_g\downarrow \equiv \bot$. Note that (3) follows immediately in all cases because $\Cctx_{t, i.p'}[\bot]$ is either $\Cctx_{t_i, p'}[\bot]$ or $t'[\Cctx_{t_i, p'}[\bot]]_i$ with $i \in \{\UCP(f), \DCP(f)\}$ (using~\eqref{eq:dcp}--\eqref{eq:ucp}) or $t[\Cctx_{t_i, p'}[\bot]]_i[\bot]_k$ with $(i, k) \in \DACP(f) \cup \UACP(f)$ (using Lemma~\ref{lem:acp-decomp}: $t'[\bot]_i[\bot]_k\downarrow \equiv \bot\downarrow \equiv \bot$). For~(1) and~(2):
\begin{itemize}[leftmargin=1.8em]
  \item \emph{$i \in \{\RA(f), \DP(f)\}$:} By Lemma~\ref{lem:join-props} / Lemma~10 of~\cite{Aoto08},
  $t\theta_g\downarrow \equiv t[\bot]_i\theta_g\downarrow \otimes (L_i \otimes M_i \otimes R_i) \equiv (t[\bot]_i\theta_g\downarrow \otimes L_i) \otimes M_i \otimes R_i \equiv t[L_i]_i\theta_g\downarrow \otimes M_i \otimes R_i$, proving~(1), and $t[L_i]_i\theta_g\downarrow \otimes R_i \equiv t[\bot]_i\theta_g\downarrow \otimes (L_i \otimes R_i) \equiv t[t_i[\bot]_{p'}]_i\theta_g\downarrow \equiv t[\bot]_{i.p'}\theta_g\downarrow$, proving~(2).
  \item \emph{$i = \UP(f)$:} Dual by Theorem~\ref{thm:up-decomp}: $t\theta_g\downarrow \equiv (L_i \otimes M_i \otimes R_i) \otimes t[\bot]_i\theta_g\downarrow \equiv L_i \otimes M_i \otimes t[R_i]_i\theta_g\downarrow$, and $L_i \otimes t[R_i]_i\theta_g\downarrow \equiv (L_i \otimes R_i) \otimes t[\bot]_i\theta_g\downarrow \equiv t[\bot]_{i.p'}\theta_g\downarrow$.
  \item \emph{$i = \UCP(f)$:} By~\eqref{eq:ucp}, $t\theta_g\downarrow \equiv t\theta_g[L_i \otimes M_i \otimes R_i]_i\downarrow \equiv t\theta_g[L_i]_i\downarrow \otimes t\theta_g[M_i]_i\downarrow \otimes t\theta_g[R_i]_i\downarrow$, and $t\theta_g[L_i]_i\downarrow \otimes t\theta_g[R_i]_i\downarrow \equiv t\theta_g[L_i \otimes R_i]_i\downarrow \equiv t[\bot]_{i.p'}\theta_g\downarrow$.
  \item \emph{$i = \DCP(f)$:} By~\eqref{eq:dcp}, $t\theta_g[L_i \otimes M_i \otimes R_i]_i\downarrow \equiv t\theta_g[R_i]_i\downarrow \otimes t\theta_g[M_i]_i\downarrow \otimes t\theta_g[L_i]_i\downarrow$, and $t\theta_g[R_i]_i\downarrow \otimes t\theta_g[L_i]_i\downarrow \equiv t\theta_g[L_i \otimes R_i]_i\downarrow \equiv t[\bot]_{i.p'}\theta_g\downarrow$.
  \item \emph{$(i, k) \in \DACP(f)$:} Applying Lemma~\ref{lem:acp-decomp}(1) twice,
  $t\theta_g[L_i \otimes (M_i \otimes R_i)]_i\downarrow \equiv t\theta_g[M_i \otimes R_i]_i[\bot]_k\downarrow \otimes t\theta_g[L_i]_i\downarrow \equiv t\theta_g[R_i]_i[\bot]_k\downarrow \otimes t\theta_g[M_i]_i[\bot]_k\downarrow \otimes t\theta_g[L_i]_i\downarrow$ (since $(t\theta_g[\bot]_k)/k \equiv \bot$ drops the trailing $\otimes \bot$), proving~(1). For~(2), Lemma~\ref{lem:acp-decomp}(1) gives $t\theta_g[R_i]_i[\bot]_k\downarrow \otimes t\theta_g[L_i]_i\downarrow \equiv t\theta_g[L_i \otimes R_i]_i\downarrow \equiv t[\bot]_{i.p'}\theta_g\downarrow$. The $\UACP$ case is symmetric via Lemma~\ref{lem:acp-decomp}(2). \qedhere
\end{itemize}
\end{proof}

\begin{theorem}[Bilateral Term Partition and Sound Generalization]
\label{thm:bilateral-main}
Let $s \doteqind t$ be a monomorphic equation with ground-inhabited variable sorts, $p \in \MPos(s)$, $q \in \MPos(t)$, and $x$ be a fresh variable.
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{(Bilateral Partition Reduction)}
  \begin{enumerate}[label=(\alph*)]
    \item If $\Rules \vdashind \lftf(s,p) \doteqind \lftf(t,q)$ and $\Rules \vdashind \midf(s,p) \doteqind \midf(t,q)$, then $\Rules \vdashind s \doteqind t \iff \Rules \vdashind \rgtf(s,p) \doteqind \rgtf(t,q)$.
    \item If $\Rules \vdashind \midf(s,p) \doteqind \midf(t,q)$ and $\Rules \vdashind \rgtf(s,p) \doteqind \rgtf(t,q)$, then $\Rules \vdashind s \doteqind t \iff \Rules \vdashind \lftf(s,p) \doteqind \lftf(t,q)$.
    \item If $\Rules \vdashind \lftf(s,p) \doteqind \lftf(t,q)$ and $\Rules \vdashind \rgtf(s,p) \doteqind \rgtf(t,q)$, then $\Rules \vdashind s \doteqind t \iff \Rules \vdashind \midf(s,p) \doteqind \midf(t,q)$.
  \end{enumerate}
  \item \emph{(Bilateral Sound Generalization)} Suppose $s/p \equiv t/q$, $\Rules \vdashind \Cctx_{s,p}[x] \doteqind \Cctx_{t,q}[x]$ (which holds syntactically whenever $\Cctx_{s,p}[x]\downarrow_{\Rules} \equiv \Cctx_{t,q}[x]\downarrow_{\Rules}$), and \textbf{either} $\Rules \vdashind \lftf(s,p) \doteqind \lftf(t,q)$ \textbf{or} $\Rules \vdashind \rgtf(s,p) \doteqind \rgtf(t,q)$ (decidably sufficient: $\lftf(s,p)\downarrow_{\Rules} \equiv \lftf(t,q)\downarrow_{\Rules}$ or $\rgtf(s,p)\downarrow_{\Rules} \equiv \rgtf(t,q)\downarrow_{\Rules}$). Then:
  \[
    \Rules \vdashind s \doteqind t \quad \Longleftrightarrow \quad \Rules \vdashind s[x]_p \doteqind t[x]_q.
  \]
\end{enumerate}
\end{theorem}
\begin{proof}
(1) For~(a), ($\Leftarrow$) holds for every ground substitution $\theta_g$ on $\Vars(s) \cup \Vars(t)$ by Theorem~\ref{thm:bilateral-factor}(1), since $\Vars(\lftf(s,p)), \Vars(\midf(s,p)), \Vars(\rgtf(s,p)) \subseteq \Vars(s)$ (and analogously for $t, q$). Conversely, for ($\Rightarrow$), any ground substitution $\theta'_g$ on $\Vars(\rgtf(s,p)) \cup \Vars(\rgtf(t,q))$ extends to a ground substitution $\theta_g$ on $\Vars(s) \cup \Vars(t)$ because every variable in $\Vars(s) \cup \Vars(t)$ has a ground-inhabited sort; applying Theorem~\ref{thm:bilateral-factor}(1) at $\theta_g$ and left-cancelling $\lftf$ and $\midf$ via Lemma~\ref{lem:join-props}(1) yields $\rgtf(s,p)\theta'_g\downarrow \equiv \rgtf(t,q)\theta'_g\downarrow$. Parts~(b) and~(c) follow symmetrically by right and two-sided cancellation.

(2) ($\Leftarrow$) Instantiate the fresh variable $x$ with $s/p$ ($\equiv t/q$). ($\Rightarrow$) Suppose $\Rules \vdashind s \doteqind t$ and $\Rules \vdashind \lftf(s,p) \doteqind \lftf(t,q)$ (the case $\Rules \vdashind \rgtf(s,p) \doteqind \rgtf(t,q)$ is symmetric via~(1b)). Since $s/p \equiv t/q$ and $\Rules \vdashind \Cctx_{s,p}[x] \doteqind \Cctx_{t,q}[x]$, instantiating $x := s/p$ gives $\Rules \vdashind \midf(s,p) \doteqind \midf(t,q)$. By ground-inhabitation of $\Vars(s) \cup \Vars(t)$ (indeed, ground-inhabitation of $\Vars(s/p)$ already suffices by extending any ground substitution on $\Vars(s[x]_p) \cup \Vars(t[x]_q)$ across $\Vars(s/p)$),~(1a) yields $\Rules \vdashind \rgtf(s,p) \doteqind \rgtf(t,q)$. Now let $s' \equiv s[x]_p$ and $t' \equiv t[x]_q$. Because $\lftf(s',p) \equiv \lftf(s,p)$, $\rgtf(s',p) \equiv \rgtf(s,p)$, and $\midf(s',p) \equiv \Cctx_{s,p}[x]$ (and analogously for $t'$), all three factors $\lftf$, $\midf$, and $\rgtf$ of $s'$ and $t'$ are inductively equal; Theorem~\ref{thm:bilateral-factor}(1) gives $\Rules \vdashind s' \doteqind t'$. (Ground-inhabitation cannot be omitted: if a sort $A$ has $\Terms(\Func)^A = \emptyset$ and $b : A \times \sfname{Nat} \to \sfname{Nat} \in \ConF$, then $\sfname{s}(b(y, 0)) \doteqind b(y, 0)$ holds vacuously in $\Rules = \emptyset$, whereas generalizing $b(y, 0) \mapsto x$ gives the false $\sfname{s}(x) \doteqind x$.)
\end{proof}

\begin{proposition}[Strict subsumption of top/bottom sound generalization]
\label{prop:subsumption}
On equations with ground-inhabited variable sorts, Proposition~20 of~\cite{Aoto08} (Theorem~37 of~\cite{UrsoKounalis04}) is a corollary of Theorem~\ref{thm:bilateral-main}(2).
\end{proposition}
\begin{proof}
By straightforward induction on $p \in \TPath(s)$ (resp.\ $q \in \BPath(s)$) comparing Definition~18 of~\cite{Aoto08} with Definition~\ref{def:bilateral}, we have $\topf(s,p)\theta_g\downarrow \equiv \lftf(s,p)\theta_g\downarrow \otimes \midf(s,p)\theta_g\downarrow$ and $\ntpf(s,p)\theta_g\downarrow \equiv \rgtf(s,p)\theta_g\downarrow$ (resp.\ $\botf(s,q)\theta_g\downarrow \equiv \midf(s,q)\theta_g\downarrow \otimes \rgtf(s,q)\theta_g\downarrow$ and $\nbtf(s,q)\theta_g\downarrow \equiv \lftf(s,q)\theta_g\downarrow$). Suppose $p \in \TPath(s)$, $q \in \TPath(t)$, $s/p \equiv t/q$, and $\topf(s,p) \equiv \topf(t,q)$. Because at most one argument of any symbol in a non-degenerate monomorphic sort can belong to $\{\RA, \UCP, \DCP\}$, the hole position of $\Ctop_{s,p}$ is uniquely determined by $\topf(s,p)$, so $\Ctop_{s,p}[\hole] \equiv \Ctop_{t,q}[\hole]$ (and in the degenerate 1-element sort case $u_g\downarrow \equiv \bot$ trivially). Substituting $\bot$ into $\Ctop_{s,p}[\hole] \equiv \Ctop_{t,q}[\hole]$ and applying Theorem~\ref{thm:bilateral-factor}(3) ($\Cctx[\bot]\theta_g\downarrow \equiv \bot$) gives $\lftf(s,p)\theta_g\downarrow \equiv \Ctop_{s,p}[\bot]\theta_g\downarrow \equiv \Ctop_{t,q}[\bot]\theta_g\downarrow \equiv \lftf(t,q)\theta_g\downarrow$, i.e.\ $\Rules \vdashind \lftf(s,p) \doteqind \lftf(t,q)$. Cancellation then yields $\Rules \vdashind \Cctx_{s,p}[x] \doteqind \Cctx_{t,q}[x]$, so Theorem~\ref{thm:bilateral-main}(2) applies. The $\BPath$ case is dual.
\end{proof}

\begin{example}[Generalization and partitioning inside tail-recursive $\sfname{rev2}$]
\label{ex:rev2-gen}
Consider $\sfname{List}$ with $\sfname{append}$, $\sfname{rev}$, and tail-recursive $\sfname{rev2}$ (Example~\ref{ex:accumulators}), and the conjecture
\[
  s \equiv \sfname{rev2}\big(\sfname{append}(xs, \sfname{rev}(zs)),\; ys\big) \;\doteqind\; \sfname{rev2}\big(\sfname{rev}(zs),\; \sfname{rev2}(xs, ys)\big) \equiv t.
\]
In~\cite{Aoto08,UrsoKounalis04}, $\TPath(s) = \{\varepsilon\}$ and $\BPath(s) = \{\varepsilon, 2\}$; argument~1 of $\sfname{rev2}$ cannot be entered. Using $(1, 2) \in \DACP(\sfname{rev2})$ and $2 = \DP(\sfname{append})$, we select $p = 1.2 \in \MPos(s)$ and $q = 1 \in \MPos(t)$:
\begin{align*}
  \lftf(s, 1.2) &\equiv \sfname{rev2}(\sfname{nil}, \sfname{nil}) \equiv \lftf(t, 1), \quad
  \midf(s, 1.2) \equiv \sfname{rev2}(\sfname{rev}(zs), \sfname{nil}) \equiv \midf(t, 1), \\
  \rgtf(s, 1.2) &\equiv \sfname{rev2}(\sfname{append}(xs, \sfname{nil}), ys), \quad
  \rgtf(t, 1) \equiv \sfname{rev2}(\sfname{nil}, \sfname{rev2}(xs, ys)).
\end{align*}
Since $\lftf$ and $\Cctx$ match identically, Theorem~\ref{thm:bilateral-main}(2) soundly generalizes $\sfname{rev}(zs) \mapsto w$, and Theorem~\ref{thm:bilateral-main}(1a) eliminates $\sfname{rev}(zs)$ altogether, reducing $s \doteqind t$ directly to $\sfname{rev2}(\sfname{append}(xs, \sfname{nil}), ys) \doteqind \sfname{rev2}(xs, ys)$.
\end{example}

\begin{example}[Middle-path generalization and necessity of $\lftf$/$\rgtf$ matching]
\label{ex:middle-list}
On $\sfname{List}$, consider the conjecture with compound subterm $w \equiv \sfname{append}(xs, xs)$:
\[
  s \equiv \sfname{append}\big(\sfname{rev}(\sfname{cons}(a, \sfname{nil})),\; \sfname{append}(w, u)\big) \;\doteqind\; \sfname{cons}\big(a,\; \sfname{append}(w, v)\big) \equiv t.
\]
Position $p = 2.1$ in $s$ traverses $\DP(\sfname{append})$ then $\UP(\sfname{append})$, so $p \notin \TPath(s) \cup \BPath(s)$. Yet $p \in \MPos(s)$ and $q = 2.1 \in \MPos(t)$ satisfy $\midf(s, p) \equiv w \equiv \midf(t, q)$ and $\lftf(s, p)\downarrow_{\Rules} \equiv \sfname{cons}(a, \sfname{nil}) \equiv \lftf(t, q)\downarrow_{\Rules}$, so Theorem~\ref{thm:bilateral-main}(2) soundly generalizes $w \mapsto z$.

Conversely, the side condition matching $\lftf$ or $\rgtf$ \emph{cannot} be dropped on non-commutative sorts: for $w_0 \equiv \sfname{cons}(0, \sfname{nil})$, the ground equation
\[
  \sfname{append}(w_0, \sfname{append}(w_0, \sfname{nil})) \;\doteqind\; \sfname{append}(\sfname{nil}, \sfname{append}(w_0, w_0))
\]
is valid ($[0, 0] \equiv [0, 0]$), with $\midf(s, 2.1) \equiv w_0 \equiv \midf(t, 2.1)$, yet generalizing position $2.1$ on both sides to $z$ yields $\sfname{append}(w_0, \sfname{append}(z, \sfname{nil})) \doteqind \sfname{append}(\sfname{nil}, \sfname{append}(z, w_0))$,
which fails at $z := \sfname{cons}(1, \sfname{nil})$ ($[0, 1] \not\equiv [1, 0]$).
\end{example}

\subsection{Internalizing \texorpdfstring{$\otimes$}{Join}: Syntactic Associativity, Self-Decomposition, and Distributivity}
\label{sec:internalize}

Up to this point, the join operator $\otimes^\tau$ has acted purely at the \emph{meta-level} on ground constructor normal forms. Whenever a defined symbol $f \in \DefF$ simultaneously admits upward and downward argument positions, however, $f$ internalizes $\otimes^\tau$ (up to a fixed middle constant $c_0$) directly into the object language $\Func$. Once argument-position classifications have been established (by inspecting the defining rules of each symbol), a constant number of classification lookups suffices to certify inductive associativity, object-level bilateral self-decomposition, and zero-search homomorphism and distributivity lemmas---while a Turing-machine reduction shows that relaxing the syntactic $\DP$ witness to semantic base-slice inspection is $\Pi_1^0$-undecidable.

\begin{theorem}[Syntactic associativity and affine $\otimes$-internalization]
\label{thm:syntactic-assoc}
Let $\tau$ be a monomorphic sort and $f : \tau \times \tau \to \tau$ be a defined symbol with $1 = \UP(f)$.
\begin{enumerate}[leftmargin=1.8em]
  \item Suppose there exists a fixed $c_0 \in \Terms(\ConF)^\tau$ such that $f(\bot^\tau, y_g)\downarrow \equiv c_0 \otimes^\tau y_g$ for all $y_g \in \Terms(\ConF)^\tau$ (equivalently, $\Rules \vdashind f(\bot^\tau, y) \doteqind C_0[y]$ where $C_0[\hole] \equiv c_0[\hole]_{\grp(c_0)}$ has its hole in $\RPos(C_0)$). Then for all $s_g, t_g \in \Terms(\Func)^\tau$,
  \[
    f(s_g, t_g)\downarrow \;\equiv\; s_g\downarrow \;\otimes^\tau\; c_0 \;\otimes^\tau\; t_g\downarrow,
  \]
  and consequently $f$ is inductively associative: $\Rules \vdashind f(f(x, y), z) \doteqind f(x, f(y, z))$.
  \item In particular, if $1 = \UP(f)$ and $2 = \DP(f)$ (or symmetrically $2 = \UP(f)$ and $1 = \DP(f)$), then~(1) holds automatically with $c_0 \equiv f(\bot^\tau, \bot^\tau)\downarrow \in \Terms(\ConF)^\tau$, certifying $\Rules \vdashind f(f(x, y), z) \doteqind f(x, f(y, z))$ from a constant number of lookups of established $\UP$/$\DP$ classifications without induction search.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) Let $s_g, t_g \in \Terms(\Func)^\tau$ and $y_g \equiv t_g\downarrow \in \Terms(\ConF)^\tau$. Applying Theorem~\ref{thm:up-decomp} at $1 \in \UPos(f(\bot^\tau, y_g))$ gives $f(s_g, t_g)\downarrow \equiv f(s_g, y_g)\downarrow \equiv s_g\downarrow \otimes^\tau f(\bot^\tau, y_g)\downarrow \equiv s_g\downarrow \otimes^\tau c_0 \otimes^\tau t_g\downarrow$. By associativity of $\otimes^\tau$ (Lemma~\ref{lem:join-props}(2)), for every ground substitution $\theta_g$,
\begin{align*}
  f(f(x, y), z)\theta_g\downarrow
  &\;\equiv\; (x\theta_g\downarrow \otimes c_0 \otimes y\theta_g\downarrow) \otimes c_0 \otimes z\theta_g\downarrow \\
  &\;\equiv\; x\theta_g\downarrow \otimes c_0 \otimes (y\theta_g\downarrow \otimes c_0 \otimes z\theta_g\downarrow) \;\equiv\; f(x, f(y, z))\theta_g\downarrow.
\end{align*}
(2) When $2 = \DP(f)$, downward decomposition at $2 \in \DPos(f(\bot^\tau, \bot^\tau))$ gives $f(\bot^\tau, y_g)\downarrow \equiv f(\bot^\tau, \bot^\tau)\downarrow \otimes^\tau y_g \equiv c_0 \otimes^\tau y_g$ for all $y_g \in \Terms(\ConF)^\tau$. (Notice that $c_0$ need not equal $\bot^\tau$: e.g.\ affine offset addition $f(0, y) \to \sfname{s}(y)$, $f(\sfname{s}(x), y) \to \sfname{s}(f(x, y))$ and delimiter concatenation $\sfname{sep\_app}(\sfname{nil}, ys) \to \sfname{cons}(a_0, ys)$, $\sfname{sep\_app}(\sfname{cons}(x, xs), ys) \to \sfname{cons}(x, \sfname{sep\_app}(xs, ys))$ have $c_0 \not\equiv \bot^\tau$ and are immediately certified associative once their $\UP$ and $\DP$ classifications are established.)
\end{proof}

\begin{remark}[Necessity of $\RPos(C_0)$]
In Theorem~\ref{thm:syntactic-assoc}(1), requiring the hole of $C_0[\hole]$ to lie in $\RPos(C_0)$ cannot be omitted: on binary trees (or lists over $\sfname{Nat}$ where $f(\sfname{nil}, ys) \to \sfname{cons}(\sfname{len}(ys), \sfname{nil})$ places $ys$ at a non-reflective position), $C_0[f(y, z)]$ no longer factors as $c_0 \otimes f(y, z)$.
\end{remark}

One might ask whether Theorem~\ref{thm:syntactic-assoc}(2) can be strengthened to \emph{decide} inductive associativity (or the base-slice condition $f(\bot^\tau, y_g)\downarrow \equiv c_0 \otimes^\tau y_g$) whenever $1 = \UP(f)$ holds. The next theorem shows that no such algorithm can exist.

\begin{theorem}[$\Pi_1^0$-undecidability under $1 = \UP(f)$]
\label{thm:up-undecidable}
Given a terminating, orthogonal (hence confluent), sufficiently complete constructor TRS $\Rules$ containing $\sfname{Nat}$ ($\ConF^{\sfname{Nat}} = \{0, \sfname{s}\}$) and a binary symbol $f : \sfname{Nat} \times \sfname{Nat} \to \sfname{Nat}$ satisfying $1 = \UP(f)$, the following three problems are all $\Pi_1^0$-complete (hence undecidable):
\begin{enumerate}[leftmargin=1.8em]
  \item deciding whether there exists $c_0 \in \Terms(\ConF)^{\sfname{Nat}}$ (or whether for $c_0 \equiv 0$) $\forall y_g \in \Terms(\ConF)^{\sfname{Nat}}.\; f(0, y_g)\downarrow \equiv c_0 \otimes y_g$;
  \item deciding whether $\Rules \vdashind f(f(x, y), z) \doteqind f(x, f(y, z))$;
  \item deciding whether $\Rules \vdashind f(x, y) \doteqind f(y, x)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Membership in $\Pi_1^0$ holds because $(\Rules, \emptyset)$ is convergent, so ground normal forms on $\Terms(\ConF)^{\sfname{Nat}}$ are computable and any counterexample tuple is refutable by normalization. For $\Pi_1^0$-hardness, we reduce the co-halting problem for a deterministic single-tape Turing machine $M$ starting on the blank tape, assuming w.l.o.g.\ that the initial state $q_0$ is distinct from the halting state $q_{\mathrm{halt}}$ (so $M$ cannot halt in $0$ steps). Since running $M$ for at most $k$ transitions from its initial blank configuration is primitive recursive, a standard finite-state/tape constructor TRS $\Rules_M$ (orthogonal, terminating by LPO, and sufficiently complete) defines $\sfname{sim}_M : \sfname{Nat} \to \sfname{Nat}$ such that for every $k \in \mathbb{N}$:
\[
  \sfname{sim}_M(\sfname{s}^k(0))\downarrow \;\equiv\;
  \begin{cases}
    \sfname{s}^{k+1}(0) & \text{if $M$ reaches $q_{\mathrm{halt}}$ within $\le k$ steps,} \\
    \sfname{s}^k(0) & \text{otherwise.}
  \end{cases}
\]
Extend $\Rules_M$ with the two fresh rules $f(0, y) \to \sfname{sim}_M(y)$ and $f(\sfname{s}(x), y) \to \sfname{s}(f(x, y))$. Because $f$ does not occur in $\Rules_M$, $\Rules$ remains orthogonal, terminating (setting $f$ greatest in the LPO precedence), and sufficiently complete, and $f$ syntactically satisfies $1 = \UP(f)$ (even without pass-through rules).
\begin{itemize}[leftmargin=1.8em]
  \item \emph{If $M$ never halts:} For every $k \in \mathbb{N}$, $f(0, \sfname{s}^k(0))\downarrow \equiv \sfname{s}^k(0) \equiv 0 \otimes \sfname{s}^k(0)$, so~(1) holds with $c_0 \equiv 0$. By Theorem~\ref{thm:syntactic-assoc}(1), $f(\sfname{s}^m(0), \sfname{s}^n(0))\downarrow \equiv \sfname{s}^{m+n}(0)$, so both~(2) and~(3) hold.
  \item \emph{If $M$ halts for the first time at step $k_0 \ge 1$:}
  \begin{itemize}[leftmargin=1.4em]
    \item For~(1), at $y_g \equiv 0$ ($0 < k_0$) we have $f(0, 0)\downarrow \equiv 0$, forcing $c_0 \equiv 0$; yet at $y_g \equiv \sfname{s}^{k_0}(0)$ we have $f(0, \sfname{s}^{k_0}(0))\downarrow \equiv \sfname{s}^{k_0 + 1}(0) \not\equiv 0 \otimes \sfname{s}^{k_0}(0)$, so~(1) fails.
    \item For~(3), $f(\sfname{s}^{k_0}(0), 0)\downarrow \equiv \sfname{s}^{k_0}(f(0, 0))\downarrow \equiv \sfname{s}^{k_0}(0) \not\equiv \sfname{s}^{k_0 + 1}(0) \equiv f(0, \sfname{s}^{k_0}(0))\downarrow$, refuting commutativity.
    \item For~(2), test $(x, y, z) = (0, \sfname{s}^{k_0 - 1}(0), \sfname{s}(0))$. If $k_0 = 1$, $f(f(0, 0), \sfname{s}(0))\downarrow \equiv f(0, \sfname{s}(0))\downarrow \equiv \sfname{s}^2(0)$ whereas $f(0, f(0, \sfname{s}(0)))\downarrow \equiv f(0, \sfname{s}^2(0))\downarrow \equiv \sfname{s}^3(0)$. If $k_0 \ge 2$, then $1 \le k_0 - 1 < k_0$, so $f(0, \sfname{s}(0))\downarrow \equiv \sfname{s}(0)$ and $f(0, \sfname{s}^{k_0-1}(0))\downarrow \equiv \sfname{s}^{k_0-1}(0)$; hence $f(\sfname{s}^{k_0-1}(0), \sfname{s}(0))\downarrow \equiv \sfname{s}^{k_0}(0)$, giving LHS $f(f(0, \sfname{s}^{k_0-1}(0)), \sfname{s}(0))\downarrow \equiv \sfname{s}^{k_0}(0)$ vs.\ RHS $f(0, \sfname{s}^{k_0}(0))\downarrow \equiv \sfname{s}^{k_0 + 1}(0)$, refuting associativity. \qedhere
  \end{itemize}
\end{itemize}
\end{proof}

\begin{definition}[$\otimes$-internalizing / coincide function]
\label{def:coincide}
Let $\tau$ be a monomorphic sort. A binary defined symbol $\oplus_\tau : \tau \times \tau \to \tau$ (written prefix or infix) \emph{internalizes $\otimes^\tau$} (or is a \emph{coincide function}) if $1 = \UP(\oplus_\tau)$, $2 = \DP(\oplus_\tau)$, and $(\bot^\tau \oplus_\tau \bot^\tau)\downarrow \equiv \bot^\tau$ (syntactically guaranteed whenever $\Rules$ contains at least one base rule $\bot^\tau \oplus_\tau l_2 \to r$---ruling out pure pass-through definitions such as $f(x, y) \to \sfname{plus}(x, \sfname{s}(y))$---and every such base rule satisfies $r \equiv l_2$, as in $\sfname{plus}$ and $\sfname{append}$; since $2 = \DP(\oplus_\tau)$ forces $l_2 \in \Vars$, this reduces $\bot^\tau \oplus_\tau \bot^\tau \rew \bot^\tau$). More generally, if an $n$-ary symbol $f$ has $i = \UP(f)$, $j = \DP(f)$ ($i \neq j$), and $f[\bot]_i[\bot]_j\downarrow \equiv \bot^\tau$, then $f(x_1, \dots, x_n)\theta_g\downarrow \equiv x_i\theta_g\downarrow \otimes^\tau x_j\theta_g\downarrow$, so $f$ is inductively equal to a binary coincide function on $(x_i, x_j)$.
\end{definition}

\begin{theorem}[Object-level self-decomposition and induction-free distributivity]
\label{thm:coincide-dist}
\leavevmode
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{(Exact internalization \& monoid laws)} If $\oplus_\tau$ internalizes $\otimes^\tau$, then $(s_g \oplus_\tau t_g)\downarrow \equiv s_g\downarrow \otimes^\tau t_g\downarrow$ for all $s_g, t_g \in \Terms(\Func)^\tau$, and $\Rules$ satisfies $\Rules \vdashind (x \oplus_\tau y) \oplus_\tau z \doteqind x \oplus_\tau (y \oplus_\tau z)$ and $\Rules \vdashind \bot^\tau \oplus_\tau x \doteqind x \doteqind x \oplus_\tau \bot^\tau$.
  \item \emph{(Object-level bilateral self-decomposition)} If $\oplus_\tau$ internalizes $\otimes^\tau$, then for every term $s \in \Terms(\Func, \Vars)^\tau$ and every prominent path $p \in \MPos(s)$:
  \[
    \Rules \vdashind s \;\doteqind\; \lftf(s, p) \oplus_\tau \big(\midf(s, p) \oplus_\tau \rgtf(s, p)\big)
    \quad\text{and}\quad
    \Rules \vdashind s[\bot^\tau]_p \;\doteqind\; \lftf(s, p) \oplus_\tau \rgtf(s, p).
  \]
  \item \emph{(Zero-search homomorphism and distributivity synthesis)} Let $h : \tau_1 \times \dots \times \tau_n \to \tau$ be any defined symbol such that $\oplus_{\tau_i}$ internalizes $\otimes^{\tau_i}$ and $\oplus_\tau$ internalizes $\otimes^\tau$, and abbreviate $\vec{x}[u]_i \equiv h(x_1, \dots, u, \dots, x_n)$. Then without induction search:
  \begin{enumerate}[label=(\alph*)]
    \item $i = \UCP(h) \implies \Rules \vdashind \vec{x}[x_i \oplus_{\tau_i} y_i]_i \doteqind \vec{x}[x_i]_i \oplus_\tau \vec{x}[y_i]_i$;
    \item $i = \DCP(h) \implies \Rules \vdashind \vec{x}[x_i \oplus_{\tau_i} y_i]_i \doteqind \vec{x}[y_i]_i \oplus_\tau \vec{x}[x_i]_i$;
    \item $(i, k) \in \DACP(h) \implies \Rules \vdashind \vec{x}[x_i \oplus_{\tau_i} y_i]_i \doteqind \vec{x}[y_i]_i[\bot^\tau]_k \oplus_\tau \vec{x}[x_i]_i$;
    \item $(i, k) \in \UACP(h) \implies \Rules \vdashind \vec{x}[x_i \oplus_{\tau_i} y_i]_i \doteqind \vec{x}[x_i]_i \oplus_\tau \vec{x}[y_i]_i[\bot^\tau]_k$.
  \end{enumerate}
\end{enumerate}
\end{theorem}
\begin{proof}
(1) Immediate from Theorem~\ref{thm:syntactic-assoc} with $c_0 \equiv \bot^\tau$ and Lemma~\ref{lem:join-props}(4).
(2) Combine~(1) with Theorem~\ref{thm:bilateral-factor}(1--2).
(3) For any ground substitution $\theta_g$, let $u_g \equiv x_i\theta_g\downarrow$ and $v_g \equiv y_i\theta_g\downarrow$. By~(1), $(x_i \oplus_{\tau_i} y_i)\theta_g\downarrow \equiv u_g \otimes^{\tau_i} v_g$. Applying~\eqref{eq:ucp}, \eqref{eq:dcp}, and Lemma~\ref{lem:acp-decomp}(1--2) respectively and translating $\otimes^\tau$ back into $\oplus_\tau$ via~(1) establishes~(a)--(d).
\end{proof}

\begin{example}[Free homomorphism and distributivity lemmas from classification lookups]
\label{ex:free-distributivity}
Because $\sfname{plus}$ internalizes $\otimes^{\sfname{Nat}}$ and $\sfname{append}$ internalizes $\otimes^{\sfname{List}}$, Theorem~\ref{thm:coincide-dist}(3) synthesizes classic auxiliary lemmas directly from rule classifications with zero proof search:
\begin{align*}
  1 = \UCP(\sfname{len}) &\;\Longrightarrow\; \sfname{len}(\sfname{append}(xs, ys)) \doteqind \sfname{plus}(\sfname{len}(xs), \sfname{len}(ys)), \\
  1 = \UCP(\sfname{mult}) &\;\Longrightarrow\; \sfname{mult}(\sfname{plus}(x, y), z) \doteqind \sfname{plus}(\sfname{mult}(x, z), \sfname{mult}(y, z)), \\
  1 = \DCP(\sfname{rev}) &\;\Longrightarrow\; \sfname{rev}(\sfname{append}(xs, ys)) \doteqind \sfname{append}(\sfname{rev}(ys), \sfname{rev}(xs)), \\
  (1, 2) \in \DACP(\sfname{rev2}) &\;\Longrightarrow\; \sfname{rev2}(\sfname{append}(xs, ys), zs) \doteqind \sfname{append}(\sfname{rev2}(ys, \sfname{nil}), \sfname{rev2}(xs, zs)).
\end{align*}
\end{example}

\section{Path and Term Partitioning Modulo \texorpdfstring{$AC$}{AC}}
\label{sec:modulo-ac}

Throughout this section, let $(\Rules, E)$ be an $E$-terminating, Church--Rosser modulo $E$, and sufficiently complete modulo $E$ equational TRS with separated, size-preserving axioms $E = E_{\ConF} \cup AC(F_{AC})$ ($F_{AC} \subseteq \DefF$). We require $E_{\ConF}$ to be \emph{reflective-compatible}: for every monomorphic sort $\tau$ and $s_g, t_g \in \Terms(\ConF)^\tau$, if $s_g =_{E_{\ConF}} s'_g$ and $t_g =_{E_{\ConF}} t'_g$, then $s_g \otimes^\tau t_g =_{E_{\ConF}} s'_g \otimes^\tau t'_g$, and $\otimes^\tau$ remains cancellative modulo $E_{\ConF}$ ($s_g \otimes t_g =_{E_{\ConF}} s_g \otimes u_g \implies t_g =_{E_{\ConF}} u_g$ and $s_g \otimes t_g =_{E_{\ConF}} u_g \otimes t_g \implies s_g =_{E_{\ConF}} u_g$).

\begin{definition}[Commutative-monomorphic sort modulo $E_{\ConF}$]
\label{def:comm-mono}
A monomorphic sort $\tau$ is \emph{commutative-monomorphic modulo $E_{\ConF}$} if $s_g \otimes^\tau t_g =_{E_{\ConF}} t_g \otimes^\tau s_g$ for all $s_g, t_g \in \Terms(\ConF)^\tau$ (equivalently, $(\Terms(\ConF)^\tau / {=_{E_{\ConF}}}, \otimes^\tau, \bot^\tau)$ is a commutative cancellative monoid with no non-trivial units).
\end{definition}

\begin{example}[Arithmetic and multiset sorts vs.\ idempotent sets]
\label{ex:comm-sorts}
\leavevmode
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{Unary monomorphic sorts ($E_{\ConF} = \emptyset$):} The sort $\sfname{Nat}$ with $\ConF^{\sfname{Nat}} = \{0, \sfname{s}\}$ is syntactically commutative-monomorphic, since $\sfname{s}^m(0) \otimes \sfname{s}^n(0) \equiv \sfname{s}^{m+n}(0) \equiv \sfname{s}^n(0) \otimes \sfname{s}^m(0)$.
  \item \emph{Finite multisets / bags ($E_{\ConF} = LC$):} Let $\sfname{MSet}$ have constructors $\sfname{empty} : \sfname{MSet}$ and $\sfname{ins} : \alpha \times \sfname{MSet} \to \sfname{MSet}$ ($\RA(\sfname{ins}) = 2$) with the left-commutativity axiom $E_{\ConF} = \{\sfname{ins}(a, \sfname{ins}(b, m)) \doteqind \sfname{ins}(b, \sfname{ins}(a, m))\}$. Then $E_{\ConF}$ is size-preserving and reflective-compatible, and $(\Terms(\ConF)^{\sfname{MSet}}/{=_{LC}}, \otimes, \sfname{empty})$ is the free commutative monoid over $\Terms(\ConF)^\alpha/{=_{E_{\ConF}}}$, hence commutative-monomorphic.
  \item \emph{Why idempotence ($ACI$) fails:} If one adds idempotence $\sfname{ins}(a, \sfname{ins}(a, m)) \doteqind \sfname{ins}(a, m)$ (finite sets), cancellativity fails: $\{0\} \cup \{0\} =_{ACI} \{0\} \cup \emptyset$, so the valid theorem $\{0\} \cup \{0\} \doteqind \{0\} \cup \emptyset$ generalizes unsoundly at argument~1 to $z \cup \{0\} \doteqind z \cup \emptyset$ (false at $z = \emptyset$).
\end{enumerate}
\end{example}

\subsection{Bootstrapping \texorpdfstring{$AC$}{AC} and Symmetry Transfer Without Induction}
\label{sec:bootstrap-ac}

Before studying rewriting with $F_{AC} \neq \emptyset$, we show how commutative-monomorphic sorts allow a prover starting from a \emph{plain} TRS ($F_{AC} = \emptyset$, e.g.\ $E = \emptyset$ on $\sfname{Nat}$ or $E = LC$ on $\sfname{MSet}$) to syntactically certify commutativity---hence full $AC(f)$---without induction search, and to transfer characteristic positions across arbitrary symmetric arguments.

\begin{theorem}[Commutativity characterization and syntactic $AC$ certification]
\label{thm:syntactic-comm}
Let $\tau$ be commutative-monomorphic modulo $E_{\ConF}$, let $f : \tau \times \tau \to \tau$ satisfy $1 = \UP(f)$ in $(\Rules, E)$, and let $c_0 \equiv f(\bot^\tau, \bot^\tau)\downarrow \in \Terms(\ConF)^\tau$.
\begin{enumerate}[leftmargin=1.8em]
  \item $\Rules/E \vdashind f(x, y) \doteqind f(y, x) \;\Longleftrightarrow\; \forall y_g \in \Terms(\ConF)^\tau,\; f(\bot^\tau, y_g)\downarrow =_{E_{\ConF}} c_0 \otimes^\tau y_g$.
  \item \emph{(Commutativity implies associativity under $\UP$)} Whenever $1 = \UP(f)$ and $\Rules/E \vdashind f(x, y) \doteqind f(y, x)$, $f$ is automatically inductively associative: $\Rules/E \vdashind f(f(x, y), z) \doteqind f(x, f(y, z))$.
  \item \emph{(Induction-free $AC$ certification from $\UP$/$\DP$ classifications)} If $1 = \UP(f)$ and $2 = \DP(f)$ (or vice versa) on a commutative-monomorphic sort $\tau$, then $\Rules/E \vdashind f(f(x,y),z) \doteqind f(x,f(y,z))$ and $\Rules/E \vdashind f(x,y) \doteqind f(y,x)$ are both certified by a constant number of lookups of established $\UP$/$\DP$ classifications, without induction search.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) ($\Rightarrow$) Instantiate $f(x, y) \doteqind f(y, x)$ with $\{x \mapsto y_g, y \mapsto \bot^\tau\}$ and apply upward decomposition at $1 = \UP(f)$ plus commutativity of $\otimes^\tau$:
$f(\bot^\tau, y_g)\downarrow =_{E_{\ConF}} f(y_g, \bot^\tau)\downarrow =_{E_{\ConF}} y_g \otimes^\tau f(\bot^\tau, \bot^\tau)\downarrow =_{E_{\ConF}} c_0 \otimes^\tau y_g$.
($\Leftarrow$) For all $x_g, y_g \in \Terms(\ConF)^\tau$, upward decomposition and commutativity/associativity of $\otimes^\tau$ give
$f(x_g, y_g)\downarrow =_{E_{\ConF}} x_g \otimes^\tau c_0 \otimes^\tau y_g =_{E_{\ConF}} y_g \otimes^\tau c_0 \otimes^\tau x_g =_{E_{\ConF}} f(y_g, x_g)\downarrow$.

(2) Combine~(1) ($\Rightarrow$) with Theorem~\ref{thm:syntactic-assoc}(1) modulo $E_{\ConF}$.
(3) When $2 = \DP(f)$, $f(\bot^\tau, y_g)\downarrow =_{E_{\ConF}} c_0 \otimes^\tau y_g$ holds for all $y_g$, so~(1) and~(2) apply (certifying $AC(\sfname{plus})$ on $\sfname{Nat}$ and $AC(\sfname{union})$ on $\sfname{MSet}$ modulo $LC$ directly from their established $\UP$ and $\DP$ classifications).
\end{proof}

Even when a prover operates in a plain syntactic TRS ($E = \emptyset$) without built-in $AC$ matching---or when an $n$-ary function $f : \tau_1 \times \dots \times \tau_n \to \tau_0$ is symmetric in two arguments $(i, j)$ with $\tau_i = \tau_j \neq \tau_0$ (or is non-associative) and therefore \emph{cannot} belong to $F_{AC}$---any proven inductive $(i, j)$-symmetry lemma transfers all characteristic decompositions from argument $j$ to argument $i$.

\begin{proposition}[Position transfer under inductive $(i, j)$-symmetry]
\label{prop:symmetry-transfer}
Let $f \in \DefF$ have sort $\tau_1 \times \dots \times \tau_n \to \tau_0$ ($n \ge 2$) and let $1 \le i \neq j \le n$ satisfy $\tau_i = \tau_j$ and
\[
  \Rules/E \vdashind f(x_1, \dots, x_i, \dots, x_j, \dots, x_n) \;\doteqind\; f(x_1, \dots, x_j, \dots, x_i, \dots, x_n).
\]
Whenever argument $j$ of $f$ satisfies the semantic decomposition law modulo $E_{\ConF}$ of $\DP$, $\UP$, $\UCP$, $\DCP$, $\DACP$ (with accumulator $k \notin \{i, j\}$), or $\UACP$ (with $k \notin \{i, j\}$), argument $i$ satisfies the \emph{exact same decomposition law} (with accumulator $k$ in the $\DACP$/$\UACP$ cases). Consequently, $\MPos(t)$ and $\MPos_{AC}(t)$ remain completely sound when extended to traverse position $i$ of $f$ using the Definition~\ref{def:bilateral} table row of position $j$ (in particular, reversing $\lftf$ and $\rgtf$ when $j$ is $\DCP$ or $\DACP$).
\end{proposition}
\begin{proof}
For any ground term $t_g \equiv f(s_1, \dots, s_n)$, let $\tilde{t}_g$ swap arguments $i$ and $j$. By inductive $(i, j)$-symmetry, $t_g[w]_i\downarrow =_{E_{\ConF}} \tilde{t}_g[w]_j\downarrow$ for every ground term $w$ of sort $\tau_i$ (and $t_g[w]_i[\bot]_k\downarrow =_{E_{\ConF}} \tilde{t}_g[w]_j[\bot]_k\downarrow$ when $k \notin \{i, j\}$). Applying the decomposition identity of position $j$ to $\tilde{t}_g$ and translating back to $t_g$ establishes the identical identity at position $i$: e.g.\ if $j = \DCP(f)$, then $t_g[\bot]_i\downarrow =_{E_{\ConF}} \tilde{t}_g[\bot]_j\downarrow =_{E_{\ConF}} \bot^{\tau_0}$ and $t_g[u_g \otimes v_g]_i\downarrow =_{E_{\ConF}} \tilde{t}_g[u_g \otimes v_g]_j\downarrow =_{E_{\ConF}} \tilde{t}_g[v_g]_j\downarrow \otimes \tilde{t}_g[u_g]_j\downarrow =_{E_{\ConF}} t_g[v_g]_i\downarrow \otimes t_g[u_g]_i\downarrow$.
\end{proof}

\begin{example}[Cross-sort and plain-TRS symmetry transfer]
\label{ex:symmetry-transfer}
In a plain TRS ($E = \emptyset$), standard $\sfname{mult}$ has $1 = \UCP(\sfname{mult})$ but $2 \notin \UCP(\sfname{mult})$; once $\Rules \vdashind \sfname{mult}(x, y) \doteqind \sfname{mult}(y, x)$ is in the lemma store, Proposition~\ref{prop:symmetry-transfer} unlocks $2 = \UCP_{\mathrm{sym}}(\sfname{mult})$ without $AC$-matching. Likewise, for the cross-sort function $\sfname{prod\_len} : \sfname{List} \times \sfname{List} \to \sfname{Nat}$ defined by $\sfname{prod\_len}(\sfname{nil}, ys) \to 0$, $\sfname{prod\_len}(\sfname{cons}(a, xs), ys) \to \sfname{plus}(\sfname{len}(ys), \sfname{prod\_len}(xs, ys))$ (which cannot lie in $F_{AC}$ since $\sfname{List} \neq \sfname{Nat}$), $1 = \UCP(\sfname{prod\_len})$ and $(1, 2)$-symmetry immediately yield $2 = \UCP_{\mathrm{sym}}(\sfname{prod\_len})$ and the zero-search homomorphism $\sfname{prod\_len}(xs, \sfname{append}(ys, zs)) \doteqind \sfname{plus}(\sfname{prod\_len}(xs, ys), \sfname{prod\_len}(xs, zs))$.
\end{example}

\subsection{An Unsoundness Counterexample Modulo \texorpdfstring{$AC$}{AC} and Its Resolution}

When $f \in F_{AC}$, root $AC$-commutation $f(t_1, t_2) =_{AC} f(t_2, t_1)$ interacts dangerously with syntactic rule conditions that only inspect one argument position.

\begin{example}[Counterexample: naive $\UCP$ is unsound for $AC$ symbols]
\label{ex:ac-ucp-counterexample}
Let $\Sorts = \{\sfname{Nat}\}$, $\ConF = \{0, \sfname{s}\}$, $\DefF = \{\sfname{plus}, \sfname{dbl}, \sfname{p2}, H\}$ with $F_{AC} = \{H\}$, where $\sfname{plus}$ and $\sfname{dbl}$ have their standard rules ($2 = \DP(\sfname{plus})$, $1 = \UCP(\sfname{dbl})$), $\sfname{p2}(0) \to 0$, $\sfname{p2}(\sfname{s}(0)) \to \sfname{s}(\sfname{s}(0))$, $\sfname{p2}(\sfname{s}(\sfname{s}(y))) \to \sfname{p2}(y)$, and $H$ is defined by:
\[
  \Rules_H =
  \begin{cases}
    H(0, y) \to 0, \\
    H(\sfname{s}(x), \sfname{s}(0)) \to \sfname{s}(H(x, \sfname{s}(0))), \\
    H(\sfname{s}(\sfname{s}(x)), \sfname{s}(\sfname{s}(y))) \to \sfname{plus}\big(\sfname{p2}(\sfname{s}(\sfname{s}(y))),\; H(x, \sfname{s}(\sfname{s}(y)))\big).
  \end{cases}
\]
$(\Rules, AC(H))$ is $AC$-terminating (by AC-RPO~\cite{Rubio02} with precedence $H > \sfname{plus} > \sfname{p2} > \sfname{s} > 0$). On ground constructor terms $\sfname{s}^m(0), \sfname{s}^n(0)$ with $m = 2q + r$ and $n = 2q' + r'$ ($r, r' \in \{0, 1\}$), every reduction modulo $AC(H)$ terminates at $\sfname{s}^{h(m,n)}(0)$ where $h(2q+r, 2q'+r') = 2qr' + 2q'r + rr'$. Direct case analysis on $(r_1, r_2, r_3) \in \{0,1\}^3$ confirms $h(m,n) = h(n,m)$ and $h(h(m,n), k) = h(m, h(n,k))$, so $(\Rules, AC(H))$ is Church--Rosser modulo $AC(H)$ and sufficiently complete.

Inspecting $\Rules_H$, \emph{every rule syntactically satisfies Aoto's Definition~13(2)~\cite{Aoto08} for $1 = \UCP(H)$}: in rule~1, $l_1 \equiv 0$ and $r \equiv 0$; in rule~2, $l_1 \equiv \sfname{s}(x)$ and $r/1 \equiv H(x, \sfname{s}(0))$; in rule~3, $l_1 \equiv \sfname{s}(\sfname{s}(x))$ and $r/2 \equiv H(x, \sfname{s}(\sfname{s}(y)))$ with $2 \in \DPos(r)$. Yet homomorphic decomposition fails:
\[
  H(\sfname{s}(0) \otimes \sfname{s}(0), \sfname{s}^2(0))\downarrow \equiv H(\sfname{s}^2(0), \sfname{s}^2(0))\downarrow \equiv 0 \not\equiv \sfname{s}^4(0) \equiv H(\sfname{s}(0), \sfname{s}^2(0))\downarrow \otimes H(\sfname{s}(0), \sfname{s}^2(0))\downarrow.
\]
Consequently, consider the conjecture $s \doteqind t$ given by
\[
  \sfname{plus}\Big(\sfname{s}^2(0),\; H\big(\sfname{s}(\sfname{s}(\sfname{dbl}(x))),\; \sfname{s}^2(0)\big)\Big)
  \;\doteqind\;
  H\big(\sfname{s}(\sfname{dbl}(x)),\; \sfname{s}^2(0)\big).
\]
For every $x \in \mathbb{N}$, $w = 2x + 1$ is odd, so $h(w + 1, 2) = h(2(x+1), 2) = 0$ and $h(w, 2) = 2$; hence both sides evaluate to $\sfname{s}^2(0)$ and $\Rules/AC(H) \vdashind s \doteqind t$. If $1 = \UCP(H)$ were admitted, then $p = 2.1.1 \in \BPath(s)$ and $q = 1 \in \BPath(t)$ would satisfy $s/p \equiv \sfname{s}(\sfname{dbl}(x)) \equiv t/q$ and $\botf(s, p) \equiv H(\sfname{s}(\sfname{dbl}(x)), \sfname{s}^2(0)) \equiv \botf(t, q)$. Generalizing $\sfname{s}(\sfname{dbl}(x)) \mapsto z$ yields $\sfname{plus}(\sfname{s}^2(0), H(\sfname{s}(z), \sfname{s}^2(0))) \doteqind H(z, \sfname{s}^2(0))$, which \textbf{fails at $z := 0$} (LHS reduces to $\sfname{s}^4(0)$, RHS to $0$).
\end{example}

The culprit in Example~\ref{ex:ac-ucp-counterexample} is that $H(\sfname{s}(0), \sfname{s}^2(0))$ matches \emph{no} rule of $\Rules_H$ directly; it reduces only after commuting at the root to $H(\sfname{s}^2(0), \sfname{s}(0))$. Requiring \emph{direct-match completeness} on constructor arguments eliminates this interference completely.

\begin{definition}[Direct-match completeness and $AC$-compatible maps]
\label{def:ac-compat}
A binary symbol $f \in F_{AC}$ ($f : \tau \times \tau \to \tau'$) is \emph{left-direct-match complete} if for all $c_1, c_2 \in \Terms(\ConF)^\tau$, there exist $f(l_1, l_2) \to r \in \Rules$ and $\sigma$ such that $c_1 =_{E_{\ConF}} l_1\sigma$ and $c_2 =_{E_{\ConF}} l_2\sigma$ (without commuting $f$ at the root); \emph{right-direct-match completeness} is symmetric. (Note: if $l_2 \in \Vars$ is linear in $f(l_1, l_2)$ in every rule of $f$---as in standard $\sfname{plus}$ and $\sfname{mult}$---sufficient completeness modulo $E$ implies left-direct-match completeness whenever $l_1$ covers $\Terms(\ConF)^\tau$.)
\begin{enumerate}[leftmargin=1.8em]
  \item For $(\Rules, E)$, we define $\DPos_{AC}(t)$ and $\UPos_{AC}(t)$ as in Definitions~\ref{def:dp} and~\ref{def:up-ext}, except that for $f \in F_{AC} \cap \mathrm{dom}(\DP)$ (resp.\ $f \in F_{AC} \cap \mathrm{dom}(\UP)$), \emph{both} positions $1$ and $2$ propagate $\DPos_{AC}$ (resp.\ $\UPos_{AC}$).
  \item $\DP$ (resp.\ $\UP$) is \emph{$E$-compatible with $\Rules$} if it satisfies Definition~\ref{def:dp} using $\DPos_{AC}$ (resp.\ Definition~\ref{def:up-ext} using $\UPos_{AC}$), and every $f \in F_{AC} \cap \mathrm{dom}(\DP)$ at $i = \DP(f)$ (resp.\ $f \in F_{AC} \cap \mathrm{dom}(\UP)$ at $i = \UP(f)$) is direct-match complete with $l_i$ on the non-commuted side (i.e.\ right-direct-match complete if $i = 2$, left-direct-match complete if $i = 1$).
  \item For $f \in \DefF$, $i = \UCP(f)$ (resp.\ $i = \DCP(f)$) is \emph{$E$-compatible} if it satisfies Definition~13 of~\cite{Aoto08} using $\DPos_{AC}$ (resp.\ $\UPos_{AC}$), and if $f \in F_{AC}$, $f$ is left-direct-match complete when $i = 1$ (right-direct-match complete when $i = 2$).
\end{enumerate}
\end{definition}

\begin{theorem}[Characterization lemmas modulo $E$]
\label{thm:ac-positions}
Let $\DP$ and $\UP$ be $E$-compatible with $(\Rules, E)$.
\begin{enumerate}[leftmargin=1.8em]
  \item For all monomorphic $t_g, u_g \in \Terms(\Func)$: $p \in \DPos_{AC}(t_g) \implies t_g[u_g]_p\downarrow =_{E_{\ConF}} t_g[\bot]_p\downarrow \otimes u_g\downarrow$, and $q \in \UPos_{AC}(t_g) \implies t_g[u_g]_q\downarrow =_{E_{\ConF}} u_g\downarrow \otimes t_g[\bot]_q\downarrow$.
  \item If $f \in F_{AC}$ belongs to $\mathrm{dom}(\DP) \cup \mathrm{dom}(\UP)$, then $\tau = \mathrm{sort}(f)$ is necessarily commutative-monomorphic modulo $E_{\ConF}$, and \emph{both} $1$ and $2$ satisfy both upward and downward decomposition for $f$.
  \item Every $E$-compatible $\UCP$, $\DCP$, $\DACP$, and $\UACP$ position satisfies~\eqref{eq:dcp}, \eqref{eq:ucp}, and Lemma~\ref{lem:acp-decomp} up to $=_{E_{\ConF}}$ (and for $f \in F_{AC}$, if $i \in \{1, 2\}$ is $E$-compatible $\UCP$/$\DCP$, so is $3 - i$).
\end{enumerate}
\end{theorem}
\begin{proof}
(1) We prove the $\DPos_{AC}$ claim; the $\UPos_{AC}$ claim follows by the exact same adaptation of Theorem~\ref{thm:up-decomp}. It suffices to show $s_g[w]_p\downarrow =_{E_{\ConF}} s_g[\bot]_p\downarrow \otimes w$ for all $s_g \in \Terms(\Func)$, $p \in \DPos_{AC}(s_g)$, and $w \in \Terms(\ConF)$ by well-founded induction on $s_g[\bot]_p$ w.r.t.\ ${\succ_E} = (\rewE \cup \triangleright_E)^+$ (Lemma~\ref{lem:wf-subterm-E}). Note that $u =_E v$ implies neither $u \succ_E v$ nor $v \succ_E u$, and $u =_E u' \succ_E v$ implies $u \succ_E v$.
\begin{itemize}[leftmargin=1.8em]
  \item $p = \varepsilon$ and $p = i.p'$ with $s_g(\varepsilon) \in \ConF$ ($i = \RA(s_g(\varepsilon))$) hold by reflective-compatibility of $E_{\ConF}$.
  \item $p = i.p'$ with $p' \neq \varepsilon$ and $s_g \equiv f(s_1, \dots, s_n)$, $f \in \DefF$: Since $s_g[\bot]_{i.p'} \triangleright s_i[\bot]_{p'}$, the IH gives $s_i[w]_{p'}\downarrow =_{E_{\ConF}} c_i \otimes w$ where $c_i \equiv s_i[\bot]_{p'}\downarrow \in \Terms(\ConF)$. Let $c_j \equiv s_j\downarrow \in \Terms(\ConF)$ ($j \neq i$) and $s'_g \equiv f(c_1, \dots, \bot, \dots, c_n)$. If $s_i[\bot]_{p'} \notin \Terms(\ConF)$, then $s_i[\bot]_{p'} \rewEp c_i$ (as every term in $\Terms(\ConF)$ is $\rewE$-normal and $E$-closed), so $s_g[\bot]_{i.p'} \rewEp f(c_1, \dots, c_i, \dots, c_n) \triangleright^* s'_g[\bot]_i$. If instead $s_i[\bot]_{p'} \in \Terms(\ConF)$, then because $p' \neq \varepsilon$ and $\Pos(\bot) = \{\varepsilon\}$, $s_i[\bot]_{p'} \not\equiv \bot$ has $\bot$ as a proper subterm, so $s_g[\bot]_{i.p'} \rewEs f(c_1, \dots, s_i[\bot]_{p'}, \dots, c_n) \triangleright^+ s'_g[\bot]_i$. In both cases $s_g[\bot]_{i.p'} \succ_E s'_g[\bot]_i$. Applying the IH to $(s'_g, i, c_i \otimes w)$ and $(s'_g, i, c_i)$ gives $s_g[w]_{i.p'}\downarrow =_{E_{\ConF}} s'_g[\bot]_i\downarrow \otimes (c_i \otimes w) =_{E_{\ConF}} (s'_g[\bot]_i\downarrow \otimes c_i) \otimes w =_{E_{\ConF}} s'_g[c_i]_i\downarrow \otimes w =_{E_{\ConF}} s_g[\bot]_{i.p'}\downarrow \otimes w$.
  \item $p = i$ with $s_g \equiv f(s_1, \dots, s_n)$, $f \in \DefF$: Reducing any $s_j \notin \Terms(\ConF)$ ($j \neq i$) strictly decreases $s_g[\bot]_i$ in $\rewEp$, so assume $s_j \equiv c_j \in \Terms(\ConF)$ for $j \neq i$.
  If $f \notin F_{AC}$ (so $i = \DP(f)$), sufficient completeness implies $s_g[\bot]_i$ reduces at $\varepsilon$ modulo $E$; because $f \notin F_{AC}$ and all arguments lie in $\Terms(\ConF)$ (which contains no $F_{AC}$ symbols), matching modulo $E$ reduces to $c_j =_{E_{\ConF}} l_j\sigma_0$ ($j \neq i$) and $\sigma_0(x) = \bot$ for $l_i \equiv x \in \Vars$. Letting $\sigma = \sigma_0[x := w]$ and $r/q_r \equiv x$ ($q_r \in \DPos_{AC}(r)$), linearity of $x$ gives $s_g[\bot]_i \rewE (r\sigma_0)[\bot]_{q_r}$ and $s_g[w]_i \rewE (r\sigma_0)[w]_{q_r}$, so the IH on $(r\sigma_0, q_r, w)$ finishes the step.
  If $f \in F_{AC}$ with (say) $\DP(f) = 2$, right-direct-match completeness gives an unswapped match for $f(c_1, \bot)$ when $i = 2$, proceeding identically; when $i = 1$, $f(\bot, c_2) =_{AC} f(c_2, \bot) \rewE (r\sigma_0)[\bot]_{q_r}$ and $f(w, c_2) =_{AC} f(c_2, w) \rewE (r\sigma_0)[w]_{q_r}$ (where $r\sigma_0$ comes from the unswapped match of $f(c_2, \bot)$), so $f(\bot, c_2) \succ_E (r\sigma_0)[\bot]_{q_r}$ and the IH yields $f(w, c_2)\downarrow =_{E_{\ConF}} f(c_2, \bot)\downarrow \otimes w =_{E_{\ConF}} f(\bot, c_2)\downarrow \otimes w$.
\end{itemize}

(2) If $f \in F_{AC}$ satisfies~(1), then for all $u, v \in \Terms(\ConF)^\tau$, $f(u, v)\downarrow =_{E_{\ConF}} f(u, \bot)\downarrow \otimes v =_{E_{\ConF}} (f(\bot, \bot)\downarrow \otimes u) \otimes v$. By $AC(f)$ and $E$-confluence, $f(\bot, \bot)\downarrow \otimes u \otimes v =_{E_{\ConF}} f(\bot, \bot)\downarrow \otimes v \otimes u$; left-cancelling $f(\bot, \bot)\downarrow$ gives $u \otimes v =_{E_{\ConF}} v \otimes u$, from which upward and downward decompositions coincide.

(3) Because $E_{\ConF}$ preserves constructor size $|u_g|$ and direct-match completeness avoids root commutation for $f \in F_{AC}$, the proofs of~\eqref{eq:dcp}, \eqref{eq:ucp}, and Lemma~\ref{lem:acp-decomp} carry over verbatim modulo $=_{E_{\ConF}}$; for $f \in F_{AC}$, $f(t_1, t_2) =_{AC} f(t_2, t_1)$ transfers $\UCP$/$\DCP$ from $i$ to $3 - i$.
\end{proof}

\subsection{New Partitioning and Generalization Theorems Modulo \texorpdfstring{$AC$}{AC}}

Let $\MPos_{AC}(t)$ extend $\MPos(t)$ by using $E$-compatible maps and admitting \emph{both} argument positions $\{1, 2\}$ whenever $f \in F_{AC}$ satisfies Theorem~\ref{thm:ac-positions}(2) or~(3). Theorem~\ref{thm:bilateral-factor} and Theorem~\ref{thm:bilateral-main} immediately hold up to $=_{E_{\ConF}}$ on all monomorphic sorts. When the \emph{root sort} of the conjecture is commutative-monomorphic, four much stronger theorems emerge.

\begin{theorem}[Direction-agnostic commutative partition and cross-sort generalization]
\label{thm:comm-partition}
Suppose $\tau_0 = \mathrm{sort}(s)$ is commutative-monomorphic modulo $E_{\ConF}$.
\begin{enumerate}[leftmargin=1.8em]
  \item For \emph{every} $p \in \MPos_{AC}(t)$ (even if $p$ passes through intermediate \emph{non-commutative} monomorphic sorts such as $\sfname{List}$ before mapping into $\tau_0$), $\langle \midf(t, p), t[\bot]_p \rangle$ is an $E$-term partition of $t$:
  \[
    t\theta_g\downarrow \;=_{E_{\ConF}}\; \midf(t, p)\theta_g\downarrow \;\otimes^{\tau_0}\; t[\bot]_p\theta_g\downarrow.
  \]
  \item Assuming $s \doteqind t$ has ground-inhabited variable sorts, for \emph{any} $p \in \MPos_{AC}(s)$ and $q \in \MPos_{AC}(t)$ with $s/p =_E t/q$ and $\Rules/E \vdashind \Cctx_{s,p}[x] \doteqind \Cctx_{t,q}[x]$ ($x$ fresh), \textbf{without any condition on $\lftf$ or $\rgtf$}:
  \[
    \Rules/E \vdashind s \doteqind t \;\Longleftrightarrow\; \Rules/E \vdashind s[\bot]_p \doteqind t[\bot]_q \;\Longleftrightarrow\; \Rules/E \vdashind s[x]_p \doteqind t[x]_q.
  \]
\end{enumerate}
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:bilateral-factor}(1--2) modulo $E_{\ConF}$ and commutativity of $\otimes^{\tau_0}$,
$t\theta_g\downarrow =_{E_{\ConF}} \lftf(t,p)\theta_g\downarrow \otimes^{\tau_0} \midf(t,p)\theta_g\downarrow \otimes^{\tau_0} \rgtf(t,p)\theta_g\downarrow =_{E_{\ConF}} \midf(t,p)\theta_g\downarrow \otimes^{\tau_0} (\lftf(t,p)\theta_g\downarrow \otimes^{\tau_0} \rgtf(t,p)\theta_g\downarrow) =_{E_{\ConF}} \midf(t,p)\theta_g\downarrow \otimes^{\tau_0} t[\bot]_p\theta_g\downarrow$, giving~(1). Part~(2) follows by extending ground substitutions across any eliminated variables of $\Vars(s/p) \cup \Vars(t/q)$ (via ground-inhabitation) and cancelling $\midf\theta_g\downarrow$ in $\Terms(\ConF)^{\tau_0}/{=_{E_{\ConF}}}$.
\end{proof}

\begin{example}
In $s \equiv \sfname{len}(\sfname{cons}(a, \sfname{append}(w, xs))) \doteqind \sfname{plus}(y, \sfname{len}(\sfname{append}(xs, w))) \equiv t$, path $p = 1.2.1$ in $s$ ($\UCP \cdot \RA \cdot \UP$ through non-commutative $\sfname{List}$) is a top path with $\topf(s,p) \equiv \sfname{len}(\sfname{cons}(a, w))$, whereas $q = 2.1.2$ in $t$ ($\DP \cdot \UCP \cdot \DP$) is a bottom path with $\botf(t,q) \equiv \sfname{len}(w)$. Proposition~20 of~\cite{Aoto08} fails on both path polarity and head/tail mismatch. Since $\mathrm{sort}(s) = \sfname{Nat}$ is commutative-monomorphic and $\midf(s,p) \equiv \sfname{len}(w) \equiv \midf(t,q)$, Theorem~\ref{thm:comm-partition}(2) generalizes $w \mapsto z$ immediately.
\end{example}

\begin{definition}[Additively separated paths]
\label{def:add-sep}
A finite set $P = \{p_1, \dots, p_k\} \subseteq \MPos_{AC}(t)$ of pairwise disjoint paths ($p_a \mid p_b$ for $a \neq b$) is \emph{additively separated} if for every $a \neq b$, at the longest common prefix $r$ of $p_a$ and $p_b$ (so $p_a = r.i_a.p'_a$ and $p_b = r.i_b.p'_b$ with $i_a \neq i_b$ and $f = t(r)$), both $i_a$ and $i_b$ enter $f$ via translation positions---namely $\{i_a, i_b\} = \{\DP(f), \UP(f)\}$ or $f \in F_{AC} \cap (\mathrm{dom}(\DP) \cup \mathrm{dom}(\UP))$.
\end{definition}

\begin{lemma}[Disjoint-path context independence]
\label{lem:disjoint-ctx}
If $\{p_1, p_2\} \subseteq \MPos_{AC}(t)$ is additively separated, then $\Cctx_{t[u]_{p_1},\, p_2} \equiv \Cctx_{t, p_2}$ for every term $u$ of sort $\mathrm{sort}(t/p_1)$.
\end{lemma}
\begin{proof}
Let $r$ be the longest common prefix of $p_1$ and $p_2$, with $p_1 = r.i_1.p'_1$, $p_2 = r.i_2.p'_2$ ($i_1 \neq i_2$), and $t/r \equiv f(v_1, \dots, v_n)$. Above $r$, $p_1$ lies inside the active hole branch of $\Cctx_{t, p_2}$. At $r$, since $i_2$ is a translation position ($\DP$, $\UP$, or $f \in F_{AC} \cap (\mathrm{dom}(\DP) \cup \mathrm{dom}(\UP))$), Definition~\ref{def:bilateral} strips $f$ and sets $\Cctx_{t/r,\, i_2.p'_2} \equiv \Cctx_{v_{i_2},\, p'_2}$, discarding the sibling subterm $v_{i_1}$ containing $p_1$. Hence replacing $t/p_1$ by $u$ leaves $\Cctx_{t, p_2}$ unchanged.
\end{proof}

\begin{theorem}[Diagonal / non-right-linear $\UCP$ rules]
\label{thm:diagonal-ucp}
Let $f : \tau_1 \times \dots \times \tau_n \to \tau$ have commutative-monomorphic target sort $\tau$ (while $\tau_i$ need only be monomorphic), and suppose every rule $l \equiv f(l_1, \dots, l_n) \to r \in \Rules$ satisfies $l_i \equiv x \in \Vars$ linearly in $l$, where all occurrences of $x$ in $r$ form an additively separated set $Q_x = \{q_1, \dots, q_m\} \subseteq \MPos_{AC}(r)$ ($m \ge 0$) with $r[\bot]_{Q_x}\downarrow_{\Rules/E} =_E \bot^\tau$. Then $i$ satisfies the $\UCP$ decomposition laws: $t_g[\bot]_i\downarrow =_{E_{\ConF}} \bot^\tau$ and $t_g[u_g \otimes^{\tau_i} v_g]_i\downarrow =_{E_{\ConF}} t_g[u_g]_i\downarrow \otimes^\tau t_g[v_g]_i\downarrow$.
\end{theorem}
\begin{proof}
Normalize $c_j \equiv (t_g/j)\downarrow \in \Terms(\ConF)$ ($j \neq i$). For any $w \in \Terms(\ConF)^{\tau_i}$, $f(c_1, \dots, w, \dots, c_n)$ reduces at $\varepsilon$ modulo $E_{\ConF}$ via some rule $l \to r$ and $\sigma_0$ (with $\sigma_0(x) = \bot$), giving $r\sigma_0[x := w]$. Applying Theorem~\ref{thm:comm-partition}(1) iteratively across the additively separated positions $Q_x = \{q_1, \dots, q_m\}$ yields
\[
  r\sigma_0[x := w]\downarrow \;=_{E_{\ConF}}\; \Big(\bigotimes_{a=1}^m \Cctx_{r\sigma_0, q_a}[w]\downarrow\Big) \;\otimes^\tau\; \underbrace{(r\sigma_0[\bot]_{Q_x})\downarrow}_{=_{E_{\ConF}}\, \bot^\tau} \;=_{E_{\ConF}}\; \bigotimes_{a=1}^m \Cctx_{r\sigma_0, q_a}[w]\downarrow.
\]
Setting $w \equiv \bot^{\tau_i}$ gives $\bot^\tau$ by Theorem~\ref{thm:bilateral-factor}(3). Setting $w \equiv u_g \otimes^{\tau_i} v_g$, each pure contextual tower $\Cctx_{r\sigma_0, q_a}$ expands into $\Cctx_{r\sigma_0, q_a}[u_g]\downarrow \otimes^\tau \Cctx_{r\sigma_0, q_a}[v_g]\downarrow$ (using commutativity of $\otimes^\tau$ if $\DCP$ occurs); regrouping the $2m$ factors via associativity and commutativity of $\otimes^\tau$ yields $t_g[u_g]_i\downarrow \otimes^\tau t_g[v_g]_i\downarrow$.
\end{proof}

\begin{example}
Theorem~\ref{thm:diagonal-ucp} classifies $1 = \UCP(\sfname{dbl})$ for the non-right-linear rule $\sfname{dbl}(x) \to \sfname{plus}(x, x)$, $1 = \UCP(\sfname{dup})$ for multiset duplication $\sfname{dup}(m) \to \sfname{union}(m, m)$, and $1 = \UCP(\sfname{weight})$ for the cross-sort rule $\sfname{weight}(xs) \to \sfname{plus}(\sfname{len}(xs), \sfname{sum}(xs))$ ($\sfname{List} \to \sfname{Nat}$, even though $\sfname{List}$ is non-commutative!).
\end{example}

\begin{theorem}[Simultaneous multi-path sound generalization]
\label{thm:multipath}
Let $s \doteqind t$ have commutative-monomorphic sort $\tau_0$ and ground-inhabited variable sorts. Let $P = \{p_1, \dots, p_k\} \subseteq \MPos_{AC}(s)$ and $Q = \{q_1, \dots, q_m\} \subseteq \MPos_{AC}(t)$ ($k, m \ge 1$) be additively separated path sets such that $s/p_a =_E w =_E t/q_b$ for all $a, b$ (taking $w \equiv s/p_1$, or any $w$ with ground-inhabited variable sorts). Suppose that for a fresh variable $x$ and every ground substitution $\theta_g$,
\begin{equation}
\label{eq:multipath-ctx}
  \bigotimes_{a=1}^k \Cctx_{s, p_a}\theta_g[x\theta_g]\downarrow \;=_{E_{\ConF}}\; \bigotimes_{b=1}^m \Cctx_{t, q_b}\theta_g[x\theta_g]\downarrow
\end{equation}
(in particular, if $\oplus$ satisfies $(u \oplus v)\downarrow =_{E_{\ConF}} u\downarrow \otimes^{\tau_0} v\downarrow$,~\eqref{eq:multipath-ctx} holds iff $\Rules/E \vdashind \bigoplus_{a=1}^k \Cctx_{s, p_a}[x] \doteqind \bigoplus_{b=1}^m \Cctx_{t, q_b}[x]$). Then:
\[
  \Rules/E \vdashind s \doteqind t \;\Longleftrightarrow\; \Rules/E \vdashind s[\bot]_P \doteqind t[\bot]_Q \;\Longleftrightarrow\; \Rules/E \vdashind s[x]_P \doteqind t[x]_Q.
\]
\end{theorem}
\begin{proof}
Iterating Theorem~\ref{thm:comm-partition}(1) across the additively separated sets $P$ and $Q$ gives
$s[u]_P\theta_g\downarrow =_{E_{\ConF}} \big(\bigotimes_{a=1}^k \Cctx_{s, p_a}\theta_g[u\theta_g]\downarrow\big) \otimes^{\tau_0} s[\bot]_P\theta_g\downarrow$ for any $u$ (and similarly for $t[u]_Q$). Setting $u \equiv w$, extending ground substitutions of $s[\bot]_P \doteqind t[\bot]_Q$ across $\Vars(s) \cup \Vars(t) \cup \Vars(w)$ via ground-inhabitation, and applying~\eqref{eq:multipath-ctx} (instantiated with $x := w$) and cancellation in $\Terms(\ConF)^{\tau_0}/{=_{E_{\ConF}}}$ yield $\Rules/E \vdashind s \doteqind t \iff \Rules/E \vdashind s[\bot]_P \doteqind t[\bot]_Q$; multiplying back with $u \equiv x$ yields equivalence with $\Rules/E \vdashind s[x]_P \doteqind t[x]_Q$.
\end{proof}

\begin{example}
Given the elementary lemma $\Rules \vdashind \sfname{dbl}(x) \doteqind \sfname{plus}(x, x)$, consider the conjecture (with $w \equiv \sfname{len}(xs)$):
\[
  \sfname{dbl}(\sfname{plus}(w, a)) \;\doteqind\; \sfname{plus}(w, \sfname{plus}(b, w)).
\]
No single-path rule can generalize $w$ because $|P| = 1 \neq 2 = |Q|$ ($\Cctx_{s, 1.1}[x] \equiv \sfname{dbl}(x)$ vs.\ $\Cctx_{t, 1}[x] \equiv x$ and $\Cctx_{t, 2.2}[x] \equiv x$). Theorem~\ref{thm:multipath} with $P = \{1.1\}$ and $Q = \{1, 2.2\}$ soundly generalizes all three occurrences of $w$ to $x$ (or reduces the goal directly to $\sfname{dbl}(a) \doteqind b$).
\end{example}

\begin{theorem}[Flattened $AC$-submultiset sound generalization]
\label{thm:ac-submultiset}
Let $\oplus \in F_{AC}$ satisfy Theorem~\ref{thm:ac-positions}(2) with $(\bot \oplus \bot)\downarrow =_{E_{\ConF}} \bot$ (so $(u \oplus v)\downarrow =_{E_{\ConF}} u\downarrow \otimes v\downarrow$, e.g.\ $\sfname{plus}$ on $\sfname{Nat}$ or $\sfname{union}$ on $\sfname{MSet}$). Let $s \doteqind t$ have commutative-monomorphic sort $\tau_0$ and ground-inhabited variable sorts, $p \in \MPos_{AC}(s)$, $q \in \MPos_{AC}(t)$, and $\Rules/E \vdashind \Cctx_{s,p}[z] \doteqind \Cctx_{t,q}[z]$ ($z$ fresh). Suppose $s/p$ and $t/q$ share a common non-empty $\oplus$-submultiset $\{u_1, \dots, u_k\}$ ($k \ge 1$):
\[
  s/p \;=_{AC}\; (u_1 \oplus \dots \oplus u_k) \oplus R_s, \qquad t/q \;=_{AC}\; (u_1 \oplus \dots \oplus u_k) \oplus R_t
\]
(where $\oplus R_s$ or $\oplus R_t$ may be absent). Let $s' \equiv s[z \oplus R_s]_p$ (or $s[z]_p$ if $R_s$ is absent) and $t' \equiv t[z \oplus R_t]_q$ (or $t[z]_q$ if $R_t$ is absent). Then $\Rules/E \vdashind s \doteqind t \iff \Rules/E \vdashind s' \doteqind t'$.
\end{theorem}
\begin{proof}
Let $u^* \equiv u_1 \oplus \dots \oplus u_k$, $\tilde{s} \equiv s[u^* \oplus R_s]_p$ (or $s[u^*]_p$), and $\tilde{t} \equiv t[u^* \oplus R_t]_q$ (or $t[u^*]_q$). Since $s =_{AC} \tilde{s}$ and $t =_{AC} \tilde{t}$, $\Rules/E \vdashind s \doteqind t \iff \Rules/E \vdashind \tilde{s} \doteqind \tilde{t}$. In $\tilde{s}$ and $\tilde{t}$, $u^*$ occurs at $p' = p.1 \in \MPos_{AC}(\tilde{s})$ (or $p$) and $q' = q.1 \in \MPos_{AC}(\tilde{t})$ (or $q$). Since $\oplus \in \mathrm{dom}(\DP) \cup \mathrm{dom}(\UP)$ is stripped in Definition~\ref{def:bilateral}, $\Cctx_{\tilde{s}, p'}[z] \equiv \Cctx_{s, p}[z]$ and $\Cctx_{\tilde{t}, q'}[z] \equiv \Cctx_{t, q}[z]$. Applying Theorem~\ref{thm:comm-partition}(2) to $\tilde{s} \doteqind \tilde{t}$ at $(p', q')$ yields $\Rules/E \vdashind \tilde{s} \doteqind \tilde{t} \iff \Rules/E \vdashind s' \doteqind t'$.
\end{proof}

\begin{example}
Consider the conjecture with $\sfname{plus} \in F_{AC}$:
\[
  \sfname{dbl}\big(\sfname{plus}(x, \sfname{plus}(a, \sfname{len}(ys)))\big) \;\doteqind\; \sfname{plus}\big(b, \sfname{dbl}(\sfname{plus}(\sfname{len}(ys), \sfname{plus}(c, x)))\big).
\]
Here $\sfname{plus}(x, \sfname{len}(ys))$ is not a syntactic subterm of either side. At $p = 1$ and $q = 2.1$ ($\Cctx_{s,1}[z] \equiv \sfname{dbl}(z) \equiv \Cctx_{t,2.1}[z]$), Theorem~\ref{thm:ac-submultiset} extracts the non-contiguous submultiset $\{x, \sfname{len}(ys)\}$ into a single fresh variable $z$, yielding the simpler equi-valid conjecture $\sfname{dbl}(\sfname{plus}(z, a)) \doteqind \sfname{plus}(b, \sfname{dbl}(\sfname{plus}(z, c)))$.
\end{example}

\section{Comparative Functions, Branched Partitioning, and Non-Monomorphic Predicates}
\label{sec:comparative}

Even on $\sfname{Nat}$, ubiquitous multi-argument functions that compare or cancel constructors simultaneously across all arguments---such as $\sfname{max}$, $\sfname{min}$, truncated subtraction $\sfname{sub}$, symmetric difference $\sfname{diff}$, and comparison predicates $\sfname{leq}, \sfname{eq} : \sfname{Nat} \times \sfname{Nat} \to \sfname{Bool}$---possess \emph{no} $\UP$, $\DP$, $\UCP$, $\DCP$, or $\DACP$ positions (indeed, Urso and Kounalis~\cite{UrsoKounalis04} explicitly weakened downward positions to exclude multi-argument constructor-peeling rules because single-branch partitioning is unsound for them). We now show that on unary-monomorphic sorts, a \emph{single left-linear peel rule} suffices---by $E$-confluence alone, regardless of how the remaining base rules are defined---to obtain \emph{branched prominent paths} through $\sfname{max}$/$\sfname{min}$, one-sided cancellation and sound generalization inside \emph{non-monomorphic} equations (e.g.\ over $\sfname{Bool}$), and zero-search distributivity of $\UCP$/$\DCP$ functions over comparative operations.

\begin{definition}[Unary-monomorphic sort and comparative functions]
\label{def:comparative}
A sort $\tau \in \Sorts$ is \emph{unary-monomorphic} in $(\Rules, E)$ if its constructors of target sort $\tau$ consist solely of a constant $\bot^\tau : \tau$ and a unary constructor $c : \tau \to \tau$, and $E_{\ConF}$ acts trivially on $\Terms(\ConF)^\tau$ ($u =_{E_{\ConF}} v \iff u \equiv v$). Every $w \in \Terms(\ConF)^\tau$ has the form $c^k(\bot^\tau)$ ($k \ge 0$), and $c^k(\bot^\tau) \otimes^\tau c^m(\bot^\tau) \equiv c^{k+m}(\bot^\tau)$, so $\tau$ is syntactically commutative-monomorphic.

Let $\tau$ be unary-monomorphic and $f \in \DefF$ have sort $\tau^n \to \tau_0$ ($n \ge 2$).
\begin{enumerate}[leftmargin=1.8em]
  \item $f$ is \emph{Type-1 comparative} (\emph{shift-equivariant}) if $\tau_0 = \tau$ and $\Rules$ contains a left-linear peel rule
  \[
    f(c(x_1), \dots, c(x_n)) \;\to\; c(f(x_1, \dots, x_n))
  \]
  where $x_1, \dots, x_n \in \Vars^\tau$ are pairwise distinct variables.
  \item $f$ is \emph{Type-2 comparative} (\emph{shift-invariant}) if $\tau_0 \in \Sorts$ is \emph{any} sort (not necessarily monomorphic!) and $\Rules$ contains a left-linear peel rule
  \[
    f(c(x_1), \dots, c(x_n)) \;\to\; f(x_1, \dots, x_n)
  \]
  where $x_1, \dots, x_n \in \Vars^\tau$ are pairwise distinct variables.
\end{enumerate}
\end{definition}

\begin{example}
\label{ex:comparative-defs}
Over $\sfname{Nat}$ ($\ConF^{\sfname{Nat}} = \{0, \sfname{s}\}$), $\sfname{Bool}$ ($\ConF^{\sfname{Bool}} = \{\sfname{true}, \sfname{false}\}$), and 3-way ordering $\sfname{Ord}$ ($\ConF^{\sfname{Ord}} = \{\sfname{LT}, \sfname{EQ}, \sfname{GT}\}$), standard orthogonal definitions are comparative:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Type~1:} $\sfname{max}(0, y) \to y$, $\sfname{max}(\sfname{s}(x), 0) \to \sfname{s}(x)$, $\sfname{max}(\sfname{s}(x), \sfname{s}(y)) \to \sfname{s}(\sfname{max}(x, y))$, and $\sfname{min}(0, y) \to 0$, $\sfname{min}(\sfname{s}(x), 0) \to 0$, $\sfname{min}(\sfname{s}(x), \sfname{s}(y)) \to \sfname{s}(\sfname{min}(x, y))$ (as well as $n$-ary $\sfname{max}_n, \sfname{min}_n$, even if $\sfname{max}, \sfname{min} \in F_{AC}$).
  \item \emph{Type~2:} truncated subtraction $\sfname{sub}(x, 0) \to x$, $\sfname{sub}(0, \sfname{s}(y)) \to 0$, $\sfname{sub}(\sfname{s}(x), \sfname{s}(y)) \to \sfname{sub}(x, y)$; symmetric difference $\sfname{diff}(x, 0) \to x$, $\sfname{diff}(0, \sfname{s}(y)) \to \sfname{s}(y)$, $\sfname{diff}(\sfname{s}(x), \sfname{s}(y)) \to \sfname{diff}(x, y)$; and non-monomorphic predicates $\sfname{leq}(0, y) \to \sfname{true}$, $\sfname{leq}(\sfname{s}(x), 0) \to \sfname{false}$, $\sfname{leq}(\sfname{s}(x), \sfname{s}(y)) \to \sfname{leq}(x, y)$, $\sfname{eq}$, and $\sfname{cmp} : \sfname{Nat} \times \sfname{Nat} \to \sfname{Ord}$.
\end{itemize}
Left-linearity of the peel rule is essential: if $f$ instead only had the non-left-linear rule $f(\sfname{s}(x), \sfname{s}(x)) \to 0$ alongside $f(\sfname{s}(x), \sfname{s}(\sfname{s}(x))) \to \sfname{s}^2(0)$, peeling fails whenever $a_1 \not\equiv a_2$.
\end{example}

\begin{lemma}[Shift laws and simultaneous branched partitioning]
\label{lem:comp-shift}
Let $f : \tau^n \to \tau_0$ be comparative on unary-monomorphic $\tau$.
\begin{enumerate}[leftmargin=1.8em]
  \item For all $w, a_1, \dots, a_n \in \Terms(\ConF)^\tau$:
  \begin{align*}
    \text{(Type~1)} &\quad f(w \otimes^\tau a_1, \dots, w \otimes^\tau a_n)\downarrow \;\equiv\; w \;\otimes^\tau\; f(a_1, \dots, a_n)\downarrow, \\
    \text{(Type~2)} &\quad f(w \otimes^\tau a_1, \dots, w \otimes^\tau a_n)\downarrow \;=_{E_{\ConF}}\; f(a_1, \dots, a_n)\downarrow.
  \end{align*}
  \item Let $u \equiv f(s_1, \dots, s_n)$ and $p_i \in \MPos_{AC}(s_i)$ ($1 \le i \le n$) satisfy $\Rules/E \vdashind \midf(s_1, p_1) \doteqind \midf(s_i, p_i)$ for all $i$. Setting $u_\bot \equiv f(s_1[\bot^\tau]_{p_1}, \dots, s_n[\bot^\tau]_{p_n})$, every ground substitution $\theta_g$ satisfies $u\theta_g\downarrow \equiv \midf(s_1, p_1)\theta_g\downarrow \otimes^\tau u_\bot\theta_g\downarrow$ if $f$ is Type~1, and $u\theta_g\downarrow =_{E_{\ConF}} u_\bot\theta_g\downarrow$ (i.e.\ $\Rules/E \vdashind u \doteqind u_\bot$) if $f$ is Type~2.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Write $w \equiv c^k(\bot^\tau)$, so $w \otimes^\tau a_i \equiv c^k(a_i)$. By left-linearity of the peel rule, $k$ root applications give $f(c^k(a_1), \dots, c^k(a_n)) \rews c^k(f(a_1, \dots, a_n)) \rewEs c^k(f(a_1, \dots, a_n)\downarrow) \equiv w \otimes^\tau f(a_1, \dots, a_n)\downarrow$ for Type~1, and $f(c^k(a_1), \dots, c^k(a_n)) \rews f(a_1, \dots, a_n) \rewEs f(a_1, \dots, a_n)\downarrow$ for Type~2. Uniqueness of constructor normal forms modulo $E_{\ConF}$ (by $E$-confluence, even if $f \in F_{AC}$) yields both identities.

(2) By Theorem~\ref{thm:comm-partition}(1) on unary-monomorphic $\tau$, each $s_i\theta_g\downarrow \equiv \midf(s_i, p_i)\theta_g\downarrow \otimes^\tau s_i[\bot^\tau]_{p_i}\theta_g\downarrow$. Since $\Rules/E \vdashind \midf(s_1, p_1) \doteqind \midf(s_i, p_i)$ and $E_{\ConF}$ is trivial on $\tau$, every $\midf(s_i, p_i)\theta_g\downarrow$ is syntactically identical to $w \equiv \midf(s_1, p_1)\theta_g\downarrow$. Applying~(1) with $a_i \equiv s_i[\bot^\tau]_{p_i}\theta_g\downarrow$ completes the proof.
\end{proof}

\begin{theorem}[Branched sound generalization and non-monomorphic context cancellation]
\label{thm:comp-generalization}
Let $\tau$ be unary-monomorphic and $z \in \Vars$ be a fresh variable.
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{(Arbitrary-context Type-2 cancellation \& sound generalization on any sort)} Let $C[\hole]$ be a context of \emph{arbitrary} root sort $\tau^* \in \Sorts$ (e.g.\ $\sfname{Bool}$, $\sfname{Ord}$, or $\sfname{Tree}$), $t \in \Terms(\Func, \Vars)^{\tau^*}$, and $f(s_1, \dots, s_n)$ be Type-2 comparative with $p_i \in \MPos_{AC}(s_i)$ ($1 \le i \le n$) such that $C[f(s_1, \dots, s_n)] \doteqind t$ has ground-inhabited variable sorts, $s_1/p_1 =_E \dots =_E s_n/p_n$, and $\Rules/E \vdashind \Cctx_{s_1, p_1}[z] \doteqind \Cctx_{s_i, p_i}[z]$ for all $i$. Then:
  \begin{align*}
    \Rules/E \vdashind C\big[f(s_1, \dots, s_n)\big] \doteqind t
    &\;\Longleftrightarrow\;
    \Rules/E \vdashind C\big[f(s_1[\bot^\tau]_{p_1}, \dots, s_n[\bot^\tau]_{p_n})\big] \doteqind t \\
    &\;\Longleftrightarrow\;
    \Rules/E \vdashind C\big[f(s_1[z]_{p_1}, \dots, s_n[z]_{p_n})\big] \doteqind t.
  \end{align*}
  \item \emph{(Composed branched prominent paths through Type-1 comparative functions)} Let $s \doteqind t$ have commutative-monomorphic sort $\tau_0$ and ground-inhabited variable sorts, let $p \in \MPos_{AC}(s)$ satisfy $s/p \equiv f(s_1, \dots, s_n)$ for a Type-1 comparative $f : \tau^n \to \tau$ with $p_i \in \MPos_{AC}(s_i)$ ($1 \le i \le n$), and let $q \in \MPos_{AC}(t)$ (or symmetrically another Type-1 branched path on $t$). Suppose $s_1/p_1 =_E \dots =_E s_n/p_n =_E t/q$, $\Rules/E \vdashind \Cctx_{s_1, p_1}[z] \doteqind \Cctx_{s_i, p_i}[z]$ for all $1 \le i \le n$, and $\Rules/E \vdashind \Cctx_{s,p}\big[\Cctx_{s_1, p_1}[z]\big] \doteqind \Cctx_{t,q}[z]$. Writing $s_\bot \equiv s\big[f(s_1[\bot^\tau]_{p_1}, \dots, s_n[\bot^\tau]_{p_n})\big]_p$ and $s_z \equiv s\big[f(s_1[z]_{p_1}, \dots, s_n[z]_{p_n})\big]_p$, we have:
  \[
    \Rules/E \vdashind s \doteqind t
    \;\Longleftrightarrow\;
    \Rules/E \vdashind s_\bot \doteqind t[\bot]_q
    \;\Longleftrightarrow\;
    \Rules/E \vdashind s_z \doteqind t[z]_q.
  \]
\end{enumerate}
\end{theorem}
\begin{proof}
(1) Instantiating $\Cctx_{s_1, p_1}[z] \doteqind \Cctx_{s_i, p_i}[z]$ with $z := s_1/p_1$ ($=_E s_i/p_i$) gives $\Rules/E \vdashind \midf(s_1, p_1) \doteqind \midf(s_i, p_i)$, so Lemma~\ref{lem:comp-shift}(2) yields $\Rules/E \vdashind f(s_1, \dots, s_n) \doteqind u_\bot$ where $u_\bot \equiv f(s_1[\bot^\tau]_{p_1}, \dots, s_n[\bot^\tau]_{p_n})$. Likewise, since $\Cctx_{s_i[z]_{p_i}, p_i} \equiv \Cctx_{s_i, p_i}$ and $(s_i[z]_{p_i})[\bot^\tau]_{p_i} \equiv s_i[\bot^\tau]_{p_i}$, applying Lemma~\ref{lem:comp-shift}(2) to $u_z \equiv f(s_1[z]_{p_1}, \dots, s_n[z]_{p_n})$ yields $\Rules/E \vdashind u_z \doteqind u_\bot$. Extending any ground substitution on $C[u_\bot] \doteqind t$ across $\bigcup_{i=1}^n \Vars(s_i/p_i)$ via ground-inhabitation, congruence of $\convE$ under any ground context $C\theta_g[\hole]$ establishes both equivalences.

(2) Let $u_\bot \equiv f(s_1[\bot^\tau]_{p_1}, \dots, s_n[\bot^\tau]_{p_n})$ and let $w$ denote either $s_1/p_1$ or $z$. Write $s_w \equiv s\big[f(s_1[w]_{p_1}, \dots, s_n[w]_{p_n})\big]_p$ and $t_w \equiv t[w]_q$ (so $(s_w, t_w) = (s, t)$ when $w \equiv s_1/p_1$ modulo $=_E$, and $(s_w, t_w) = (s_z, t[z]_q)$ when $w \equiv z$). For every ground substitution $\theta_g$, Lemma~\ref{lem:comp-shift}(2) gives $(s_w/p)\theta_g\downarrow \equiv \Cctx_{s_1, p_1}[w]\theta_g\downarrow \otimes^\tau u_\bot\theta_g\downarrow$. Since $\Cctx_{s,p}[\hole]$ is a tower of $\UCP$/$\DCP$/$\DACP$/$\UACP$ contexts mapping $(\tau, \otimes^\tau)$ homomorphically into commutative-monomorphic $(\tau_0, \otimes^{\tau_0})$, Theorem~\ref{thm:comm-partition}(1) at $p \in \MPos_{AC}(s_w)$ and at $p \in \MPos_{AC}(s_\bot)$ yields
\begin{align*}
  s_w\theta_g\downarrow
  &\;=_{E_{\ConF}}\; \Cctx_{s,p}[s_w/p]\theta_g\downarrow \;\otimes^{\tau_0}\; s[\bot^\tau]_p\theta_g\downarrow \\
  &\;=_{E_{\ConF}}\; \Cctx_{s,p}\big[\Cctx_{s_1, p_1}[w]\big]\theta_g\downarrow \;\otimes^{\tau_0}\; \big(\Cctx_{s,p}[u_\bot]\theta_g\downarrow \otimes^{\tau_0} s[\bot^\tau]_p\theta_g\downarrow\big) \\
  &\;=_{E_{\ConF}}\; \Cctx_{s,p}\big[\Cctx_{s_1, p_1}[w]\big]\theta_g\downarrow \;\otimes^{\tau_0}\; s_\bot\theta_g\downarrow,
\end{align*}
while $t_w\theta_g\downarrow =_{E_{\ConF}} \Cctx_{t,q}[w]\theta_g\downarrow \otimes^{\tau_0} t[\bot]_q\theta_g\downarrow$. Since $\Cctx_{s,p}[\Cctx_{s_1, p_1}[w]]\theta_g\downarrow \allowbreak =_{E_{\ConF}} \allowbreak \Cctx_{t,q}[w]\theta_g\downarrow$, extending ground substitutions via ground-inhabitation and cancelling this shared factor in $\Terms(\ConF)^{\tau_0}/{=_{E_{\ConF}}}$ gives $\Rules/E \vdashind s_w \doteqind t_w \iff \Rules/E \vdashind s_\bot \doteqind t[\bot]_q$ for both $w \equiv s_1/p_1$ and $w \equiv z$.
\end{proof}

\begin{example}[Branched generalization through $\sfname{max}$ and cancellation inside $\sfname{Bool}$]
\label{ex:comp-gen}
\leavevmode
\begin{enumerate}[leftmargin=1.8em]
  \item In the non-monomorphic $\sfname{Bool}$ conjecture
  \[
    \sfname{leq}\big(\sfname{plus}(a, \sfname{mult}(x, y)),\; \sfname{plus}(\sfname{mult}(x, y), b)\big) \;\doteqind\; \sfname{leq}(a, b),
  \]
  Theorem~\ref{thm:comp-generalization}(1) at $p_1 = 2$ and $p_2 = 1$ inside Type-2 comparative $\sfname{leq}$ soundly generalizes $\sfname{mult}(x, y) \mapsto z$ ($\iff$) and cancels it to $0$, discharging the conjecture immediately. Note that safe generalization via the no-theory condition~\cite{GieslKapur03} cannot cancel a constructor shift such as $\sfname{s}(x)$ (which violates the no-theory condition) nor invoke Presburger arithmetic on nonlinear $\sfname{mult}(x, y)$.
  \item In the conjecture
  \[
    \sfname{dbl}\big(\sfname{max}(\sfname{plus}(a, \sfname{len}(xs)),\; \sfname{plus}(\sfname{len}(xs), b))\big)
    \;\doteqind\;
    \sfname{plus}\big(\sfname{dbl}(\sfname{len}(xs)),\; \sfname{dbl}(\sfname{max}(a, b))\big),
  \]
  Theorem~\ref{thm:comp-generalization}(2) with outer path $p = 1$ ($1 = \UCP(\sfname{dbl})$), inner paths $(p_1, p_2) = (2, 1)$ across Type-1 $\sfname{max}$, and RHS path $q = 1.1$ ($\Cctx[z] \equiv \sfname{dbl}(z)$) soundly generalizes all three occurrences of $\sfname{len}(xs) \mapsto z$ and reduces the equation via $z := 0$ to an identity.
\end{enumerate}
\end{example}

Finally, we investigate when a $\UCP$/$\DCP$ function $g$ distributes over a comparative function $f$ without induction search. Unlike Theorem~\ref{thm:coincide-dist}(3), comparative peel rules alone do \emph{not} imply distributivity if the $\bot$-base rules of $f$ introduce non-homogeneous constants.

\begin{example}[Counterexample: non-homogeneous base rules break comparative distributivity]
\label{ex:comp-counterexample}
Define $\sfname{leq\_ind} : \sfname{Nat} \times \sfname{Nat} \to \sfname{Nat}$ by the orthogonal, terminating, sufficiently complete rules $\sfname{leq\_ind}(0, y) \to \sfname{s}(0)$, $\sfname{leq\_ind}(\sfname{s}(x), 0) \to 0$, and $\sfname{leq\_ind}(\sfname{s}(x), \sfname{s}(y)) \to \sfname{leq\_ind}(x, y)$. Then $\sfname{leq\_ind}$ is Type-2 comparative (so Theorem~\ref{thm:comp-generalization}(1) holds for $\sfname{leq\_ind}$!), and $1 = \UCP(\sfname{dbl})$. Yet $\sfname{dbl}$ does \emph{not} distribute over $\sfname{leq\_ind}$: at $x = y = 0$, $\sfname{dbl}(\sfname{leq\_ind}(0, 0))\downarrow \equiv \sfname{dbl}(\sfname{s}(0))\downarrow \equiv \sfname{s}^2(0) \not\equiv \sfname{s}(0) \equiv \sfname{leq\_ind}(\sfname{dbl}(0), \sfname{dbl}(0))\downarrow$.
\end{example}

\begin{theorem}[Characterization and induction-free certification of comparative distributivity]
\label{thm:comp-dist}
Let $f : \tau \times \tau \to \tau$ be a binary Type-1 or Type-2 comparative function on unary-monomorphic $\tau$ ($\ConF^\tau = \{\bot^\tau, c\}$), let $g : \tau_1 \times \dots \times \tau_m \to \tau$ satisfy $i \in \UCP(g) \cup \DCP(g)$ with $\tau_i = \tau$, and abbreviate $g_i(u) \equiv g(z_1, \dots, u, \dots, z_m)$.
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{(Exact base-slice characterization)}
  \[
    \Rules/E \vdashind g_i(f(x, y)) \doteqind f(g_i(x), g_i(y))
    \iff
    \begin{cases}
      \Rules/E \vdashind g_i(f(x, \bot^\tau)) \doteqind f(g_i(x), \bot^\tau) \;\;\text{and} \\
      \Rules/E \vdashind g_i(f(\bot^\tau, y)) \doteqind f(\bot^\tau, g_i(y)).
    \end{cases}
  \]
  \item \emph{(3-term $\bot$-projectivity test)} Suppose $f(\bot^\tau, \bot^\tau) \rewEs \bot^\tau$, $f(c(x), \bot^\tau) \rewEs r_1 \in \{\bot^\tau, c(x)\}$, and $f(\bot^\tau, c(y)) \rewEs r_2 \in \{\bot^\tau, c(y)\}$ (which holds in one rewrite step for $\sfname{max}$, $\sfname{min}$, $\sfname{sub}$, and $\sfname{diff}$, and rejects $\sfname{leq\_ind}$ at $f(0, 0) \rew \sfname{s}(0)$). Once this three-term reduction check and the comparative classification of $f$ are established, $\Rules/E \vdashind g_i(f(x, y)) \doteqind f(g_i(x), g_i(y))$ is certified for \emph{every} $g$ with $i \in \UCP(g) \cup \DCP(g)$ by a constant number of classification lookups, without induction search.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) ($\Rightarrow$) Instantiate $y := \bot^\tau$ and $x := \bot^\tau$, using $g_i(\bot^\tau)\theta_g\downarrow \equiv \bot^\tau$.
($\Leftarrow$) Let $\theta_g$ be any ground substitution with $x\theta_g\downarrow \equiv c^a(\bot^\tau)$ and $y\theta_g\downarrow \equiv c^b(\bot^\tau)$. By symmetry between the two $\bot$-slices, assume $a \ge b$ (the case $b \ge a$ is identical using the second slice), so $x\theta_g\downarrow \equiv w \otimes^\tau d$ and $y\theta_g\downarrow \equiv w \otimes^\tau \bot^\tau$ where $w \equiv c^b(\bot^\tau)$ and $d \equiv c^{a-b}(\bot^\tau)$. Because $\otimes^\tau$ is commutative and $i \in \UCP(g) \cup \DCP(g)$, $g_i\theta_g(w \otimes^\tau d)\downarrow \equiv g_i\theta_g(w)\downarrow \otimes^\tau g_i\theta_g(d)\downarrow$ and $g_i\theta_g(w)\downarrow \equiv g_i\theta_g(w)\downarrow \otimes^\tau \bot^\tau$. Applying Lemma~\ref{lem:comp-shift}(1) with prefix $w$ on the left and prefix $w' \equiv g_i\theta_g(w)\downarrow$ on the right:
\begin{itemize}[leftmargin=1.8em]
  \item If $f$ is Type~1, $g_i\theta_g(f(w \otimes d, w \otimes \bot))\downarrow \equiv g_i\theta_g(w \otimes f(d, \bot)\downarrow)\downarrow \equiv w' \otimes g_i\theta_g(f(d, \bot))\downarrow$, while $f(w' \otimes g_i\theta_g(d)\downarrow, w' \otimes \bot)\downarrow \equiv w' \otimes f(g_i\theta_g(d), \bot)\downarrow$, which match by the first base-slice equation at $x := d$.
  \item If $f$ is Type~2, $g_i\theta_g(f(w \otimes d, w \otimes \bot))\downarrow \equiv g_i\theta_g(f(d, \bot))\downarrow$ and $f(w' \otimes g_i\theta_g(d)\downarrow, w' \otimes \bot)\downarrow \equiv f(g_i\theta_g(d), \bot)\downarrow$, again matching by the first base-slice equation at $x := d$.
\end{itemize}
(2) For any $d \in \Terms(\ConF)^\tau$ (either $d \equiv \bot^\tau$ or $d \equiv c(d')$), if $r_1 \equiv \bot^\tau$ then $f(d, \bot^\tau)\downarrow \equiv \bot^\tau$ for all $d$, so $g_i\theta_g(f(d, \bot^\tau))\downarrow \equiv g_i\theta_g(\bot^\tau)\downarrow \equiv \bot^\tau \equiv f(g_i\theta_g(d)\downarrow, \bot^\tau)\downarrow$; if $r_1 \equiv c(x)$ then (combining with $f(\bot^\tau, \bot^\tau)\downarrow \equiv \bot^\tau$) $f(d, \bot^\tau)\downarrow \equiv d$ for all $d$, so $g_i\theta_g(f(d, \bot^\tau))\downarrow \equiv g_i\theta_g(d)\downarrow \equiv f(g_i\theta_g(d)\downarrow, \bot^\tau)\downarrow$. The second slice is symmetric via $r_2$, so~(1) applies.
\end{proof}

\begin{example}
By Theorem~\ref{thm:comp-dist}(2) and $1 = \UCP(\sfname{mult})$, a prover immediately obtains right-distributivity laws over all four non-monotone/comparative operations with zero induction search:
\[
  \sfname{mult}(f(x, y), z) \;\doteqind\; f\big(\sfname{mult}(x, z),\; \sfname{mult}(y, z)\big)
  \qquad \text{for every } f \in \{\sfname{sub}, \sfname{diff}, \sfname{max}, \sfname{min}\},
\]
and left-distributivity $\sfname{mult}(z, f(x, y)) \doteqind f(\sfname{mult}(z, x), \sfname{mult}(z, y))$ as well whenever $\sfname{mult} \in F_{AC}$ or via $2 = \UCP_{\mathrm{sym}}(\sfname{mult})$ (Proposition~\ref{prop:symmetry-transfer}).
\end{example}

\section{Poly-Reflective Sorts for Non-Monomorphic Data Types}
\label{sec:trees}

Whereas Section~\ref{sec:comparative} handled non-monomorphic \emph{predicates} over unary sorts, we now address the complementary open problem from Section~5 of~\cite{Aoto08}: extending sound generalization directly to non-monomorphic \emph{recursive data types} such as binary trees. A non-constant constructor $g$ of $\sfname{Tree}$ ($\sfname{node} : \sfname{Tree} \times \alpha \times \sfname{Tree} \to \sfname{Tree}$) violates Definition~\ref{def:monomorphic} because it has \emph{two} arguments of sort $\sfname{Tree}$. Our key observation is that as long as $\bot^\tau$ is the unique constructor of sort $\tau$ with \emph{zero} recursive arguments, \emph{every} directional choice of one recursive branch per constructor equips $\Terms(\ConF)^\tau$ with a cancellative monoid structure, and tree functions act as spine-preserving or spine-switching homomorphisms across this family of monoids.

\begin{definition}[Poly-reflective sort and spine selector]
\label{def:poly-reflective}
\begin{enumerate}[leftmargin=1.8em]
  \item A sort $\tau \in \Sorts$ is \emph{poly-reflective} if (i)~there is a unique constructor of target sort $\tau$ having zero arguments of sort $\tau$, namely a constant $\bot^\tau \in \ConF$, and (ii)~every other constructor $g \in \ConF$ of sort $\tau_1 \times \dots \times \tau_n \to \tau$ has a non-empty set of reflective arguments $\RA(g) = \{1 \le i \le n \mid \tau_i = \tau\} \neq \emptyset$.
  \item A \emph{spine selector} $\delta$ on a poly-reflective sort $\tau$ assigns to each non-constant constructor $g \in \ConF$ of target sort $\tau$ an index $\delta(g) \in \RA(g)$.
  \item Given $(\tau, \delta)$, the set $\RPos_\delta(t)$ is defined by $\varepsilon \in \RPos_\delta(t)$ and $\delta(g).p \in \RPos_\delta(g(t_1, \dots, t_n))$ for $p \in \RPos_\delta(t_{\delta(g)})$. Let $\grp_\delta(t)$ be the maximum of $\RPos_\delta(t)$ w.r.t.\ $\le$, and define the \emph{$\delta$-spine join} on $\Terms(\ConF)^\tau$ by $s_g \otimes_\delta t_g \equiv s_g[t_g]_{\grp_\delta(s_g)}$.
\end{enumerate}
\end{definition}

Every monomorphic sort is poly-reflective with a unique spine selector. On $\sfname{Tree}$ ($\ConF^{\sfname{Tree}} = \{\sfname{empty}, \sfname{node}\}$ with $\RA(\sfname{node}) = \{1, 3\}$), there are two spine selectors: the \emph{left spine} $L(\sfname{node}) = 1$ (grafting at the leftmost $\sfname{empty}$ leaf) and the \emph{right spine} $R(\sfname{node}) = 3$ (grafting at the rightmost $\sfname{empty}$ leaf).

\begin{lemma}[Cancellative monoid structure of every spine]
\label{lem:spine-monoid}
For every poly-reflective sort $\tau$ and spine selector $\delta$ on $\tau$, $(\Terms(\ConF)^\tau, \otimes_\delta, \bot^\tau)$ satisfies \emph{all properties of Lemma~\ref{lem:join-props}}: associativity, two-sided unit $\bot^\tau$, no non-trivial units, $p \in \RPos_\delta(u_g) \implies u_g[s_g \otimes_\delta t_g]_p \equiv u_g[s_g]_p \otimes_\delta t_g$, left and right cancellation, and $t_g[u_g]_p\downarrow \equiv t_g[\bot^\tau]_p\downarrow \otimes_\delta u_g\downarrow$ for $p \in \RPos_\delta(t_g)$.
\end{lemma}
\begin{proof}
Because $\bot^\tau$ is the \emph{only} constructor of target sort $\tau$ with $\RA = \emptyset$, following $\delta$ from the root of any finite term $s_g \in \Terms(\ConF)^\tau$ must terminate at $\bot^\tau$, i.e.\ $s_g/\grp_\delta(s_g) \equiv \bot^\tau$. Hence $s_g \otimes_\delta \bot^\tau \equiv s_g[\bot^\tau]_{\grp_\delta(s_g)} \equiv s_g$ and $\bot^\tau \otimes_\delta t_g \equiv t_g$. Furthermore, $\grp_\delta(s_g \otimes_\delta t_g) = \grp_\delta(s_g) . \grp_\delta(t_g)$, which immediately yields associativity, no non-trivial units, and $u_g[s_g \otimes_\delta t_g]_p \equiv u_g[s_g]_p \otimes_\delta t_g$ for $p \in \RPos_\delta(u_g)$.

For \emph{left cancellation}, if $s_g \otimes_\delta t_g \equiv s_g \otimes_\delta u_g$, taking subterms at $p = \grp_\delta(s_g)$ yields $t_g \equiv (s_g[t_g]_p)/p \equiv (s_g[u_g]_p)/p \equiv u_g$.
For \emph{right cancellation}, suppose $s_g \otimes_\delta t_g \equiv u_g \otimes_\delta t_g$. Taking $\grp_\delta$ of both identical terms gives $\grp_\delta(s_g).\grp_\delta(t_g) = \grp_\delta(u_g).\grp_\delta(t_g)$. Cancelling the common sequence suffix $\grp_\delta(t_g)$ yields $\grp_\delta(s_g) = \grp_\delta(u_g) =: p$. Replacing the subterm at $p$ with $\bot^\tau$ on both sides of $s_g[t_g]_p \equiv u_g[t_g]_p$ yields $s_g \equiv s_g[\bot^\tau]_p \equiv u_g[\bot^\tau]_p \equiv u_g$. Decomposition at $p \in \RPos_\delta(t_g)$ follows by the same induction on $p$ as Lemma~6 of~\cite{Aoto08}.
\end{proof}

\begin{remark}[Why uniqueness of $\bot^\tau$ is sharp]
If a sort had two constants $\bot_1 \not\equiv \bot_2$, replacing whichever constant lies at $\grp_\delta(s_g)$ would give $\bot_1 \otimes_\delta t_g \equiv t_g \equiv \bot_2 \otimes_\delta t_g$, violating right cancellation. Thus requiring a unique base constant $\bot^\tau$ while relaxing $|\RA(g)| = 1$ to $|\RA(g)| \ge 1$ is the exact boundary of spine cancellativity.
\end{remark}

\begin{definition}[Spine-indexed characteristic argument positions]
\label{def:spine-positions}
For each poly-reflective sort $\tau$ and spine selector $\delta$, let $\DP_\delta$ and $\UP_\delta$ be $\Rules$-compatible downward and upward maps defined exactly as in Definitions~\ref{def:dp} and~\ref{def:up-ext} using $\RA_\delta(g) = \delta(g)$, $\RPos_\delta$, $\DPos_\delta$, and $\UPos_\delta$. For $f : \tau_1 \times \dots \times \tau_n \to \tau$ with poly-reflective $(\tau_i, \delta_i)$ and $(\tau, \delta)$:
\begin{itemize}[leftmargin=1.8em]
  \item $i = \UCP_{\delta_i \to \delta}(f)$ (\emph{spine-indexed up-contextual}) if for every $l \equiv f(l_1, \dots, l_n) \to r \in \Rules$, either ($l_i \equiv \bot^{\tau_i}$ and $r \equiv \bot^\tau$) or ($l_i \equiv u[x]_p \in \Terms(\ConF, \Vars)$ with $p \in \RPos_{\delta_i}(u) \setminus \{\varepsilon\}$, $x$ linear in $l$ and $r$, and $r/q \equiv l[x]_i$ for some $q \in \DPos_\delta(r)$).
  \item $i = \DCP_{\delta_i \to \delta}(f)$ (\emph{spine-indexed down-contextual}) is defined identically with $q \in \UPos_\delta(r)$ in place of $q \in \DPos_\delta(r)$. (Spine-indexed accumulators $(i, k) \in \DACP_{\delta_i \to \delta}(f)$ and $\UACP_{\delta_i \to \delta}(f)$ are defined analogously via Definition~\ref{def:acp}.)
\end{itemize}
For a term $t$ of poly-reflective sort $\tau$ and spine selector $\delta$, the set $\MPos_\delta(t)$ and bilateral triple $\langle \lftf_\delta(t,p), \midf_\delta(t,p), \rgtf_\delta(t,p) \rangle$ are defined exactly as in Definition~\ref{def:bilateral}, switching the active spine from $\delta$ to $\delta_i$ whenever descending through $i \in \UCP_{\delta_i \to \delta}(f) \cup \DCP_{\delta_i \to \delta}(f)$ (or $\DACP_{\delta_i \to \delta} \cup \UACP_{\delta_i \to \delta}$).
\end{definition}

\begin{theorem}[Poly-Reflective Bilateral Partitioning and Sound Generalization]
\label{thm:poly-main}
Let $\tau$ be a poly-reflective sort with spine selector $\delta$.
\begin{enumerate}[leftmargin=1.8em]
  \item If $i = \UCP_{\delta_i \to \delta}(f)$, then $t_g[\bot]_i\downarrow \equiv \bot^\tau$ and $t_g[u_g \otimes_{\delta_i} v_g]_i\downarrow \equiv t_g[u_g]_i\downarrow \otimes_\delta t_g[v_g]_i\downarrow$. If $i = \DCP_{\delta_i \to \delta}(f)$, then $t_g[\bot]_i\downarrow \equiv \bot^\tau$ and $t_g[u_g \otimes_{\delta_i} v_g]_i\downarrow \equiv t_g[v_g]_i\downarrow \otimes_\delta t_g[u_g]_i\downarrow$.
  \item For every term $t$ of sort $\tau$ and $p \in \MPos_\delta(t)$, $t\theta_g\downarrow \equiv \lftf_\delta(t,p)\theta_g\downarrow \otimes_\delta \midf_\delta(t,p)\theta_g\downarrow \otimes_\delta \rgtf_\delta(t,p)\theta_g\downarrow$ and $\lftf_\delta(t,p)\theta_g\downarrow \otimes_\delta \rgtf_\delta(t,p)\theta_g\downarrow \equiv t[\bot]_p\theta_g\downarrow$.
  \item \textbf{Theorems~\ref{thm:bilateral-main} and~\ref{thm:comm-partition} hold verbatim} for any poly-reflective equation $s \doteqind t$ (with ground-inhabited variable sorts) equipped with root spine $\delta$ (with $p \in \MPos_\delta(s)$ and $q \in \MPos_\delta(t)$).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), normalize $c_j \equiv (t_g/j)\downarrow \in \Terms(\ConF)$ ($j \neq i$) and induct on $|u_g|$. When $u_g \not\equiv \bot^{\tau_i}$, $f(c_1, \dots, u_g, \dots, c_n)$ matches a step rule $l \to r$ via $\sigma$ with $l_i \equiv u[x]_p$ ($p \in \RPos_{\delta_i}(u) \setminus \{\varepsilon\}$) and $u_g \equiv u\sigma[u']_p$ ($|u'| < |u_g|$). By Lemma~\ref{lem:spine-monoid}, $u_g \otimes_{\delta_i} v_g \equiv u\sigma[u' \otimes_{\delta_i} v_g]_p$, so $\sigma$ and $\sigma' = \sigma[x := u' \otimes_{\delta_i} v_g]$ agree on all variables other than $x$---including any variables matching off-spine tree branches in $u$! Because $x$ is linear in $l$ and $r$ (occurring solely inside $r/q \equiv l[x]_i$), $(r\sigma')[\bot]_q \equiv (r\sigma)[\bot]_q$ even when off-spine variables appear inside recursive calls outside $q$. $\delta$-downward (or $\delta$-upward) decomposition at $q \in \DPos_\delta(r\sigma)$ and the IH complete~(1). Parts~(2) and~(3) then follow identically to Theorems~\ref{thm:bilateral-factor}, \ref{thm:bilateral-main}, and~\ref{thm:comm-partition} using Lemma~\ref{lem:spine-monoid}.
\end{proof}

\begin{corollary}[Spine-indexed $\otimes_\delta$-internalizing functions and tree homomorphisms]
\label{cor:poly-coincide}
By Lemma~\ref{lem:spine-monoid}, Theorems~\ref{thm:syntactic-assoc} and~\ref{thm:coincide-dist} lift verbatim to any poly-reflective spine $(\tau, \delta)$: if $1 = \UP_\delta(\oplus_\delta)$, $2 = \DP_\delta(\oplus_\delta)$, and $(\bot^\tau \oplus_\delta \bot^\tau)\downarrow \equiv \bot^\tau$, then $\oplus_\delta$ internalizes $\otimes_\delta$, is inductively associative, and emits zero-search object-level self-decompositions and spine-homomorphism laws across every $\UCP_{\delta_i \to \delta}$, $\DCP_{\delta_i \to \delta}$, $\DACP_{\delta_i \to \delta}$, and $\UACP_{\delta_i \to \delta}$.
\end{corollary}

\begin{example}[Non-monomorphic tree equations and tree-to-list traversals]
\label{ex:trees}
Let $\Sorts = \{\sfname{Nat}, \sfname{List}, \sfname{Tree}\}$ with $\ConF^{\sfname{Tree}} = \{\sfname{empty}, \sfname{node}\}$ (left spine $L(\sfname{node}) = 1$, right spine $R(\sfname{node}) = 3$) and rules:
\begin{align*}
  \sfname{mirror}(\sfname{empty}) &\to \sfname{empty}, &
  \sfname{mirror}(\sfname{node}(l, a, r)) &\to \sfname{node}(\sfname{mirror}(r), a, \sfname{mirror}(l)), \\
  \sfname{graftL}(\sfname{empty}, y) &\to y, &
  \sfname{graftL}(\sfname{node}(l, a, r), y) &\to \sfname{node}(\sfname{graftL}(l, y), a, r), \\
  \sfname{graftR}(\sfname{empty}, y) &\to y, &
  \sfname{graftR}(\sfname{node}(l, a, r), y) &\to \sfname{node}(l, a, \sfname{graftR}(r, y)), \\
  \sfname{inorder}(\sfname{empty}) &\to \sfname{nil}, &
  \sfname{inorder}(\sfname{node}(l, a, r)) &\to \sfname{append}(\sfname{inorder}(l), \sfname{cons}(a, \sfname{inorder}(r))).
\end{align*}
Definition~\ref{def:spine-positions} classifies:
\begin{itemize}[leftmargin=1.8em]
  \item $\sfname{mirror}$: $1 = \UCP_{L \to R}(\sfname{mirror})$ and $1 = \UCP_{R \to L}(\sfname{mirror})$ (a spine-swapping isomorphism!);
  \item $\sfname{graftL}$ / $\sfname{graftR}$: $1 = \UP_L(\sfname{graftL})$, $2 = \DP_L(\sfname{graftL})$, $1 = \UP_R(\sfname{graftR})$, $2 = \DP_R(\sfname{graftR})$;
  \item $\sfname{inorder}$: $1 = \UCP_{R \to \sfname{List}}(\sfname{inorder})$ (as $2.2 \in \DPos(\text{RHS})$) \emph{and} $1 = \DCP_{L \to \sfname{List}}(\sfname{inorder})$ (as $1 \in \UPos(\text{RHS})$).
\end{itemize}
Notice first that by Corollary~\ref{cor:poly-coincide}, $\sfname{graftL}$ internalizes $\otimes_L$ and $\sfname{graftR}$ internalizes $\otimes_R$, immediately certifying associativity of $\sfname{graftL}$ and $\sfname{graftR}$ and emitting four non-trivial tree/list homomorphism lemmas via a constant number of classification lookups with zero search:
\begin{align*}
  \sfname{mirror}(\sfname{graftL}(t_1, t_2)) &\;\doteqind\; \sfname{graftR}(\sfname{mirror}(t_1), \sfname{mirror}(t_2)), \\
  \sfname{mirror}(\sfname{graftR}(t_1, t_2)) &\;\doteqind\; \sfname{graftL}(\sfname{mirror}(t_1), \sfname{mirror}(t_2)), \\
  \sfname{inorder}(\sfname{graftR}(t_1, t_2)) &\;\doteqind\; \sfname{append}(\sfname{inorder}(t_1), \sfname{inorder}(t_2)), \\
  \sfname{inorder}(\sfname{graftL}(t_1, t_2)) &\;\doteqind\; \sfname{append}(\sfname{inorder}(t_2), \sfname{inorder}(t_1)).
\end{align*}
Consider next the non-monomorphic $\sfname{Tree}$ conjecture
\[
  s \equiv \sfname{mirror}\big(\sfname{graftL}(t_1,\; \sfname{graftR}(t_2, t_2))\big) \;\doteqind\; \sfname{graftR}\big(\sfname{mirror}(t_1),\; \sfname{mirror}(\sfname{graftR}(t_2, t_2))\big) \equiv t.
\]
Choosing root spine $\delta = R$, path $p = 1.2 \in \MPos_R(s)$ switches $R \xrightarrow{\sfname{mirror}} L \xrightarrow{\sfname{graftL}} L$ and $q = 2.1 \in \MPos_R(t)$ switches $R \xrightarrow{\sfname{graftR}} R \xrightarrow{\sfname{mirror}} L$, with $\rgtf_R(s, 1.2) \equiv \sfname{empty} \equiv \rgtf_R(t, 2.1)$ and $\midf_R(s, 1.2) \equiv \sfname{mirror}(\sfname{graftR}(t_2, t_2)) \equiv \midf_R(t, 2.1)$. Theorem~\ref{thm:poly-main}(3) soundly generalizes $\sfname{graftR}(t_2, t_2) \mapsto z$ (and reduces $s \doteqind t$ via partition to $\sfname{mirror}(\sfname{graftL}(t_1, \sfname{empty})) \doteqind \sfname{graftR}(\sfname{mirror}(t_1), \sfname{empty})$).

Second, consider the cross-sort $\sfname{List}$ conjecture involving non-monomorphic $\sfname{Tree}$ subterms:
\[
  \sfname{inorder}\big(\sfname{mirror}(\sfname{node}(w, a, v))\big) \;\doteqind\; \sfname{append}\big(\sfname{rev}(\sfname{inorder}(v)),\; \sfname{cons}(a, \sfname{inorder}(\sfname{mirror}(w)))\big),
\]
where $w \equiv \sfname{mirror}(u)$. Path $p = 1.1.1$ on the left ($\sfname{List} \xrightarrow{\sfname{inorder}} R \xrightarrow{\sfname{mirror}} L \xrightarrow{\sfname{node}_1} L$) and $q = 2.2.1.1$ on the right both have $\rgtf \equiv \sfname{nil}$ and $\midf \equiv \sfname{inorder}(\sfname{mirror}(w))$, soundly generalizing the $\sfname{Tree}$ subterm $w \mapsto z$.
\end{example}

\section{End-to-End Lemma Generation in Inductive Proofs}
\label{sec:case-studies}

The preceding sections established the soundness of individual generalization, partition, and syntactic certification rules. To show how these theorems synthesize useful lemmas during actual proof search, we trace five end-to-end inductive proofs---in explicit structural induction and rewriting induction~\cite{Aoto08,Reddy90}---where standard induction stalls or diverges, and where our rules automatically generate the exact auxiliary lemmas required to finish the proof without risking over-generalization.

In an automated prover, our theorems operate in three complementary modes:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Upfront zero-search $AC$, homomorphism, and distributivity bootstrapping:} Prior to proof search, once argument-position and comparative classifications are computed over $\Rules$, a constant number of classification lookups per symbol pair populates the lemma store (or $F_{AC}$) with associativity/commutativity of $\otimes$-internalizing operators and distributivity/homomorphism laws across $\UCP$/$\DCP$/$\DACP$ and $\bot$-projective comparative functions (Theorems~\ref{thm:coincide-dist}, \ref{thm:syntactic-comm}, and~\ref{thm:comp-dist}).
  \item \emph{Lemma synthesis via sound generalization:} When an induction step produces an unorientable or blocked subgoal $s \doteqind t$ containing compound subterms (or coupled occurrences of a repeated variable), generalizing $s[x]_p \doteqind t[x]_q$ synthesizes a standalone, reusable lemma guaranteed to be inductively valid iff $s \doteqind t$ is.
  \item \emph{Variable decoupling and subgoal reduction via partitioning:} Replacing a prominent or comparative-shifted subterm with $\bot$ (Theorems~\ref{thm:bilateral-main}(1), \ref{thm:comm-partition}(2), and~\ref{thm:comp-generalization}) strips shared context layers and decouples entangled induction variables---even inside non-monomorphic $\sfname{Bool}$ obligations.
\end{itemize}

\subsection{Case Study 1: Tail-Recursive Palindrome Reversal via \texorpdfstring{$\DACP$}{DACP}}
\label{sec:cs-rev2}

Consider $\sfname{List}$ with $\sfname{append}$ ($1 = \UP(\sfname{append})$, $2 = \DP(\sfname{append})$) and tail-recursive reverse $\sfname{rev2}$ ($2 = \DP(\sfname{rev2})$, $(1, 2) \in \DACP(\sfname{rev2})$; Example~\ref{ex:accumulators}), with \emph{no} pre-loaded lemmas. Suppose we wish to prove the palindrome-reversal identity:
\[
  e_0:\quad \sfname{rev2}\big(\sfname{append}(xs,\; \sfname{cons}(a, xs)),\; \sfname{nil}\big)
  \;\doteqind\;
  \sfname{rev2}\big(xs,\; \sfname{cons}(a,\; \sfname{rev2}(xs, \sfname{nil}))\big).
\]
\paragraph{Why standard induction fails.}
Inducting directly on $xs := \sfname{cons}(b, xs')$ rewrites $e_0$ to
\begin{align*}
  &\sfname{rev2}\big(\sfname{append}(xs', \sfname{cons}(a, \sfname{cons}(b, xs'))),\; \sfname{cons}(b, \sfname{nil})\big) \\
  &\quad\doteqind\;
  \sfname{rev2}\big(xs',\; \sfname{cons}(b, \sfname{cons}(a, \sfname{rev2}(xs', \sfname{cons}(b, \sfname{nil}))))\big),
\end{align*}
where the induction hypothesis $e_0$ cannot apply: $\sfname{cons}(a, xs')$ has mutated to $\sfname{cons}(a, \sfname{cons}(b, xs'))$ while three accumulators simultaneously changed from $\sfname{nil}$ to $\sfname{cons}(b, \sfname{nil})$. Moreover,~\cite{Aoto08,UrsoKounalis04} cannot generalize $e_0$ because argument~1 of $\sfname{rev2}$ has no prominent path.

\paragraph{Automated lemma synthesis and proof closure.}
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{Apart generalization and decoupling via $\DACP$:} In $e_0$, select $p = 1.2.2 \in \MPos(e_{0,L})$ (via $(1,2) \in \DACP(\sfname{rev2})$, $2 = \DP(\sfname{append})$, $2 = \RA(\sfname{cons})$) and $q = 1 \in \MPos(e_{0,R})$ (via $(1,2) \in \DACP(\sfname{rev2})$). Both point to the repeated variable $xs$, with
  \begin{align*}
    \lftf(e_{0,L}, 1.2.2) &\equiv \sfname{rev2}(\sfname{nil}, \sfname{nil}) \equiv \lftf(e_{0,R}, 1), \\
    \Cctx_{e_{0,L}, 1.2.2}[zs] &\equiv \sfname{rev2}(zs, \sfname{nil}) \equiv \Cctx_{e_{0,R}, 1}[zs].
  \end{align*}
  Theorem~\ref{thm:bilateral-main}(2) soundly separates the coupled occurrences of $xs$ into a fresh variable $zs$, synthesizing the more general two-list lemma:
  \[
    \mathrm{Lem}_1:\quad \sfname{rev2}\big(\sfname{append}(xs, \sfname{cons}(a, zs)),\; \sfname{nil}\big)
    \;\doteqind\;
    \sfname{rev2}\big(zs,\; \sfname{cons}(a, \sfname{rev2}(xs, \sfname{nil}))\big).
  \]
  Furthermore, Theorem~\ref{thm:bilateral-main}(1a) cancels $\midf$ (equivalently sets $zs := \sfname{nil}$ and normalizes $\rgtf(e_{0,R}, 1)$ in one $\rew$-step), reducing $\mathrm{Lem}_1$ equivalently to the single-list lemma:
  \[
    \mathrm{Lem}_2:\quad \sfname{rev2}\big(\sfname{append}(xs, \sfname{cons}(a, \sfname{nil})),\; \sfname{nil}\big)
    \;\doteqind\;
    \sfname{cons}\big(a,\; \sfname{rev2}(xs, \sfname{nil})\big).
  \]
  \item \emph{Synthesizing the accumulator lemma from the induction step:} Now induct on $xs$ in $\mathrm{Lem}_2$. The base case $xs := \sfname{nil}$ normalizes on both sides to $\sfname{cons}(a, \sfname{nil})$. The step case $xs := \sfname{cons}(b, xs')$ rewrites to the subgoal
  \[
    e_1:\quad \sfname{rev2}\big(\sfname{append}(xs', \sfname{cons}(a, \sfname{nil})),\; \sfname{cons}(b, \sfname{nil})\big)
    \;\doteqind\;
    \sfname{cons}\big(a,\; \sfname{rev2}(xs',\; \sfname{cons}(b, \sfname{nil}))\big).
  \]
  Here $e_1$ has prominent paths $p' = 2 \in \MPos(e_{1,L})$ ($2 = \DP(\sfname{rev2})$) and $q' = 2.2 \in \MPos(e_{1,R})$ ($2 = \RA(\sfname{cons})$, $2 = \DP(\sfname{rev2})$) pointing to the compound accumulator $\sfname{cons}(b, \sfname{nil})$, with $\Cctx[ys] \equiv ys$ and $\rgtf \equiv \sfname{nil}$ on both sides. Applying Theorem~\ref{thm:bilateral-main}(2) generalizes $\sfname{cons}(b, \sfname{nil}) \mapsto ys$, automatically synthesizing the classic accumulator lemma:
  \[
    \mathrm{Lem}_3:\quad \sfname{rev2}\big(\sfname{append}(xs', \sfname{cons}(a, \sfname{nil})),\; ys\big)
    \;\doteqind\;
    \sfname{cons}\big(a,\; \sfname{rev2}(xs', ys)\big).
  \]
  \item \emph{Immediate proof completion:} Proving $\mathrm{Lem}_3$ by induction on $xs'$ now succeeds without further lemmas: for $xs' := \sfname{nil}$ both sides reduce to $\sfname{cons}(a, ys)$, and for $xs' := \sfname{cons}(c, xs'')$ both sides reduce to the $\mathrm{Lem}_3$ instance with $ys := \sfname{cons}(c, ys)$. (Alternatively, applying Theorem~\ref{thm:bilateral-main}(1b) to $e_1$ directly strips $\sfname{cons}(b, \sfname{nil})$ back to the induction hypothesis $\mathrm{Lem}_2$ on $xs'$, closing $\mathrm{Lem}_2$ in a single induction!)
\end{enumerate}

\subsection{Case Study 2: Gauss's Summation Identity Modulo \texorpdfstring{$AC$}{AC}}
\label{sec:cs-gauss}

Consider $(\Rules, E)$ over $\sfname{Nat}$ with $F_{AC} = \{\sfname{plus}, \sfname{mult}\}$, standard rules $\sfname{plus}(0, y) \to y$, $\sfname{plus}(\sfname{s}(x), y) \to \sfname{s}(\sfname{plus}(x, y))$, $\sfname{mult}(0, y) \to 0$, $\sfname{mult}(\sfname{s}(x), y) \to \sfname{plus}(y, \sfname{mult}(x, y))$, $\sfname{dbl}(0) \to 0$, $\sfname{dbl}(\sfname{s}(x)) \to \sfname{s}(\sfname{s}(\sfname{dbl}(x)))$, and summation $\sfname{sumto}(0) \to 0$, $\sfname{sumto}(\sfname{s}(n)) \to \sfname{plus}(\sfname{sumto}(n), \sfname{s}(n))$. Both $\sfname{plus}$ and $\sfname{mult}$ are left-direct-match complete (Definition~\ref{def:ac-compat}), so $\{1, 2\}$ are $\DP_{AC}$/$\UP_{AC}$ for $\sfname{plus}$ and $\UCP$ for $\sfname{mult}$, while $1 = \UCP(\sfname{dbl})$.

We trace an inductive proof of Gauss's identity $2 \sum_{i=0}^n i = n(n+1)$ from scratch:
\[
  e_{\mathrm{Gauss}}:\quad \sfname{dbl}(\sfname{sumto}(n)) \;\doteqind\; \sfname{mult}(n, \sfname{s}(n)).
\]
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{Induction step modulo $AC$:} In the base case $n := 0$, both sides reduce to $0$. In the step case $n := \sfname{s}(k)$, assume the induction hypothesis $\sfname{dbl}(\sfname{sumto}(k)) \doteqind \sfname{mult}(k, \sfname{s}(k))$. Rewriting modulo $AC(\sfname{plus}, \sfname{mult})$ unfolds both sides:
  \begin{align*}
    \sfname{dbl}(\sfname{sumto}(\sfname{s}(k))) &\rewE \sfname{dbl}(\sfname{plus}(\sfname{sumto}(k), \sfname{s}(k))) \rewE \sfname{s}^2\big(\sfname{dbl}(\sfname{plus}(\sfname{sumto}(k), k))\big), \\
    \sfname{mult}(\sfname{s}(k), \sfname{s}^2(k)) &\rewEs \sfname{s}^2\big(\sfname{plus}(k, \sfname{mult}(k, \sfname{s}^2(k)))\big) \rewE \sfname{s}^2\big(\sfname{plus}(k, \sfname{plus}(k, \sfname{mult}(k, \sfname{s}(k))))\big).
  \end{align*}
  Applying the induction hypothesis $\sfname{mult}(k, \sfname{s}(k)) \leftarrow_{\mathrm{IH}} \sfname{dbl}(\sfname{sumto}(k))$ on the right yields the stuck subgoal:
  \[
    e_1:\quad \sfname{s}^2\big(\sfname{dbl}(\sfname{plus}(\sfname{sumto}(k), k))\big)
    \;\doteqind\;
    \sfname{s}^2\big(\sfname{plus}(k, \sfname{plus}(k, \sfname{dbl}(\sfname{sumto}(k))))\big).
  \]
  Notice why~\cite{Aoto08} fails on $e_1$ even without $AC$: on the left, $\sfname{sumto}(k)$ lies on a top path ($p = 1.1.1.1$) whose head part retains $\sfname{s}^2$, i.e.\ $\topf(e_{1,L}, p) \equiv \sfname{s}^2(\sfname{dbl}(\sfname{sumto}(k)))$, whereas on the right it lies on a bottom path ($q = 1.1.2.2.1$) whose tail part drops $\sfname{s}^2$, i.e.\ $\botf(e_{1,R}, q) \equiv \sfname{dbl}(\sfname{sumto}(k))$.
  \item \emph{Lemma generation via Theorem~\ref{thm:comm-partition}:} In our modulo-$AC$ calculus, $p = 1.1.1.1 \in \MPos_{AC}(e_{1,L})$ and $q = 1.1.2.2.1 \in \MPos_{AC}(e_{1,R})$ satisfy $\Cctx_{e_{1,L}, p}[m] \equiv \sfname{dbl}(m) \equiv \Cctx_{e_{1,R}, q}[m]$. Theorem~\ref{thm:comm-partition}(2) soundly generalizes $\sfname{sumto}(k) \mapsto m$, eliminating $\sfname{sumto}$ to synthesize the pure arithmetic lemma:
  \[
    \mathrm{Lem}_{G,1}:\quad \sfname{s}^2\big(\sfname{dbl}(\sfname{plus}(m, k))\big)
    \;\doteqind\;
    \sfname{s}^2\big(\sfname{plus}(k, \sfname{plus}(k, \sfname{dbl}(m)))\big).
  \]
  Moreover, the remainder equivalence $e_1[0]_p \doteqind e_1[0]_q$ of Theorem~\ref{thm:comm-partition}(2) (followed by cancelling $\sfname{s}^2$ via $\RA(\sfname{s})$) reduces $\mathrm{Lem}_{G,1}$ directly to the fundamental single-variable lemma:
  \[
    \mathrm{Lem}_{G,2}:\quad \sfname{dbl}(k) \;\doteqind\; \sfname{plus}(k, k).
  \]
  \item \emph{Proof completion:} $\mathrm{Lem}_{G,2}$ is proved by a two-line structural induction on $k$ ($k := 0$ gives $0 \equiv 0$; $k := \sfname{s}(k')$ gives $\sfname{s}^2(\sfname{dbl}(k')) \to_{\mathrm{IH}} \sfname{s}^2(\sfname{plus}(k', k')) \mathrel{\overset{*}{\leftarrow}_{\Rules/E}} \sfname{plus}(\sfname{s}(k'), \sfname{s}(k'))$), completing the proof of $e_{\mathrm{Gauss}}$. (Dually, if $\mathrm{Lem}_{G,2}$ is already in the prover's lemma store, Theorem~\ref{thm:multipath} applies to $e_1$ at $P = \{1.1.1.2\}$ vs.\ $Q = \{1.1.1, 1.1.2.1\}$ with $|P| = 1 \neq 2 = |Q|$, generalizing all three occurrences of $k$ simultaneously!)
\end{enumerate}

\subsection{Case Study 3: Multi-Sort Aggregation via Flattened \texorpdfstring{$AC$}{AC}-Submultisets}
\label{sec:cs-submultiset}

Extend Case Study~2 with $\sfname{List}$, $\sfname{len}$ ($1 = \UCP(\sfname{len})$), $\sfname{sum}$ ($1 = \UCP(\sfname{sum})$), $\sfname{sum\_acc}$ ($2 = \DP(\sfname{sum\_acc})$, $(1,2) \in \DACP(\sfname{sum\_acc})$), and $\sfname{map\_dbl}(\sfname{nil}) \to \sfname{nil}$, $\sfname{map\_dbl}(\sfname{cons}(x, xs)) \to \sfname{cons}(\sfname{dbl}(x), \sfname{map\_dbl}(xs))$ ($1 = \UCP(\sfname{map\_dbl})$). Consider the four-variable, two-sort conjecture:
\begin{align*}
  e_0:\quad &\sfname{dbl}\Big(\sfname{plus}\big(\sfname{mult}(x, y),\; \sfname{plus}(\sfname{sum\_acc}(zs, 0),\; \sfname{len}(ws))\big)\Big) \\
  &\quad\doteqind\;
  \sfname{plus}\Big(\sfname{sum}(\sfname{map\_dbl}(zs)),\; \sfname{dbl}\big(\sfname{plus}(\sfname{len}(ws),\; \sfname{mult}(x, y))\big)\Big).
\end{align*}
Direct induction on $x$, $ws$, or $zs$ forces nested four-way inductions because $\sfname{mult}(x,y)$ and $\sfname{len}(ws)$ are separated across nested $\sfname{plus}$ nodes on the left. Instead:
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{Flattened $AC$-submultiset generalization:} At paths $p = 1 \in \MPos_{AC}(e_{0,L})$ and $q = 2.1 \in \MPos_{AC}(e_{0,R})$, both sides share $\Cctx[u] \equiv \sfname{dbl}(u)$ and the $\sfname{plus}$-submultiset $\{\sfname{mult}(x, y), \sfname{len}(ws)\}$. Theorem~\ref{thm:ac-submultiset} replaces this non-contiguous submultiset by a single fresh variable $u$, eliminating $x$, $y$, $ws$, $\sfname{mult}$, and $\sfname{len}$ in one sound step:
  \[
    \mathrm{Lem}_{A,1}:\quad \sfname{dbl}\big(\sfname{plus}(u, \sfname{sum\_acc}(zs, 0))\big)
    \;\doteqind\;
    \sfname{plus}\big(\sfname{sum}(\sfname{map\_dbl}(zs)),\; \sfname{dbl}(u)\big).
  \]
  \item \emph{Decoupling and accumulator lemma generation:} Applying Theorem~\ref{thm:comm-partition}(2) at $u$ ($p' = 1.1$, $q' = 2$) reduces $\mathrm{Lem}_{A,1}$ to the single-variable lemma
  \[
    \mathrm{Lem}_{A,2}:\quad \sfname{dbl}(\sfname{sum\_acc}(zs, 0)) \;\doteqind\; \sfname{sum}(\sfname{map\_dbl}(zs)).
  \]
  Inducting on $zs := \sfname{cons}(a, zs')$ in $\mathrm{Lem}_{A,2}$ and applying the IH $\sfname{sum}(\sfname{map\_dbl}(zs')) \leftarrow_{\mathrm{IH}} \sfname{dbl}(\sfname{sum\_acc}(zs', 0))$ yields
  \[
    e_1:\quad \sfname{dbl}(\sfname{sum\_acc}(zs', a)) \;\doteqind\; \sfname{plus}\big(\sfname{dbl}(a),\; \sfname{dbl}(\sfname{sum\_acc}(zs', 0))\big).
  \]
  At $p'' = 1.2$ ($1 = \UCP(\sfname{dbl})$, $2 = \DP(\sfname{sum\_acc})$) and $q'' = 1$, we have $\midf(e_{1,L}, 1.2) \equiv \sfname{dbl}(a) \equiv \midf(e_{1,R}, 1)$; Theorem~\ref{thm:comm-partition}(2) reduces $e_1$ via $a := 0$ straight to $\sfname{dbl}(\sfname{sum\_acc}(zs', 0)) \doteqind \sfname{dbl}(\sfname{sum\_acc}(zs', 0))$, closing the proof! (Alternatively, if $\sfname{sum\_acc}(zs, 0) \doteqind \sfname{sum}(zs)$ is proved separately, its stuck step $\sfname{sum\_acc}(zs', \sfname{s}(b)) \doteqind \sfname{plus}(\sfname{s}(b), \sfname{sum}(zs'))$ generalizes via Theorem~\ref{thm:comm-partition}(2) at $\sfname{s}(b) \mapsto v$ to synthesize the classic accumulator lemma $\sfname{sum\_acc}(zs', v) \doteqind \sfname{plus}(v, \sfname{sum}(zs'))$.)
\end{enumerate}

\subsection{Case Study 4: Pointer-Reversal Tree Traversals via Poly-Reflective Spines}
\label{sec:cs-trees}

Finally, consider non-monomorphic binary trees $\sfname{Tree}$ ($\sfname{empty}, \sfname{node}$) with $\sfname{mirror}$ (Example~\ref{ex:trees}) and left/right spine pointer-reversal functions---the core operations of Schorr--Waite and zipper tree traversals:
\begin{align*}
  \sfname{revSpineL}(\sfname{empty}, y) &\to y, &
  \sfname{revSpineL}(\sfname{node}(l, a, r), y) &\to \sfname{revSpineL}\big(l,\; \sfname{node}(y, a, r)\big), \\
  \sfname{revSpineR}(\sfname{empty}, y) &\to y, &
  \sfname{revSpineR}(\sfname{node}(l, a, r), y) &\to \sfname{revSpineR}\big(r,\; \sfname{node}(l, a, y)\big).
\end{align*}
On the left spine $L(\sfname{node}) = 1$ and right spine $R(\sfname{node}) = 3$, Definition~\ref{def:spine-positions} classifies $2 = \DP_L(\sfname{revSpineL})$, $(1, 2) \in \DACP_{L \to L}(\sfname{revSpineL})$, $2 = \DP_R(\sfname{revSpineR})$, and $(1, 2) \in \DACP_{R \to R}(\sfname{revSpineR})$.

\paragraph{(a) Proving the pointer-reversal restoration invariant.}
Consider proving that reversing the left spine twice restores the original tree:
\[
  e_{\mathrm{inv}}:\quad \sfname{revSpineL}\big(\sfname{revSpineL}(t, \sfname{empty}),\; \sfname{empty}\big) \;\doteqind\; t.
\]
For $t := \sfname{empty}$, both sides reduce to $\sfname{empty}$. For $t := \sfname{node}(l, a, r)$, unfolding the inner call and applying the IH $l \leftarrow_{\mathrm{IH}} w$ (where $w \equiv \sfname{revSpineL}(\sfname{revSpineL}(l, \sfname{empty}), \sfname{empty})$) on the right produces the stuck $\sfname{Tree}$ subgoal:
\[
  e_1:\quad \sfname{revSpineL}\big(\sfname{revSpineL}(l,\; \sfname{node}(\sfname{empty}, a, r)),\; \sfname{empty}\big)
  \;\doteqind\;
  \sfname{node}(w, a, r).
\]
Standard induction provers stall on $e_1$ unless a two-argument accumulator lemma is guessed. Using Theorem~\ref{thm:poly-main} on spine $\delta = L$, decompose $e_{1,L}$ at $p = 1.2 \in \MPos_L(e_{1,L})$ ($\DACP_{L \to L}$ then $\DP_L$) and $e_{1,R}$ at $q = 1 \in \MPos_L(e_{1,R})$ ($\RA_L(\sfname{node}) = 1$), writing $u \equiv \sfname{node}(\sfname{empty}, a, r)$:
\begin{align*}
  \lftf_L(e_{1,L}, 1.2) &\equiv \sfname{revSpineL}(\sfname{empty}, \sfname{empty}) \rew \sfname{empty}, &
  \lftf_L(e_{1,R}, 1) &\equiv u, \\
  \midf_L(e_{1,L}, 1.2) &\equiv \sfname{revSpineL}(u, \sfname{empty}) \rews u, &
  \midf_L(e_{1,R}, 1) &\equiv w, \\
  \rgtf_L(e_{1,L}, 1.2) &\equiv w, &
  \rgtf_L(e_{1,R}, 1) &\equiv \sfname{empty}.
\end{align*}
Thus both sides have identical $L$-spine normal-form factorizations $u\theta_g\downarrow \otimes_L w\theta_g\downarrow$, discharging $e_1$ immediately without even requiring a secondary induction!

\paragraph{(b) Synthesizing a spine-duality accumulator lemma.}
Now consider proving mirror duality for non-empty initial accumulators, e.g.:
\[
  e_{\mathrm{dual}}:\quad \sfname{mirror}\big(\sfname{revSpineL}(t,\; \sfname{mirror}(v))\big)
  \;\doteqind\;
  \sfname{revSpineR}\big(\sfname{mirror}(t),\; \sfname{mirror}(\sfname{mirror}(v))\big).
\]
Inducting on $t$ directly fails because the accumulator $\sfname{mirror}(v)$ grows to $\sfname{node}(\sfname{mirror}(v), a, r)$, breaking the pattern $\sfname{mirror}(\dots)$ required by the IH. Instead, choosing root spine $\delta = R$, path $p = 1.2 \in \MPos_R(e_{\mathrm{dual},L})$ ($1 = \UCP_{L \to R}(\sfname{mirror})$ switching $R \to L$, then $2 = \DP_L(\sfname{revSpineL})$) and path $q = 2.1 \in \MPos_R(e_{\mathrm{dual},R})$ ($2 = \DP_R(\sfname{revSpineR})$, then $1 = \UCP_{L \to R}(\sfname{mirror})$) both target $\sfname{mirror}(v)$ with $\Cctx[z] \equiv \sfname{mirror}(z)$ and $\rgtf_R \equiv \sfname{empty}$. Theorem~\ref{thm:poly-main}(3) soundly generalizes $\sfname{mirror}(v) \mapsto z$, synthesizing the key non-monomorphic accumulator lemma:
\[
  \mathrm{Lem}_{\mathrm{tree}}:\quad \sfname{mirror}(\sfname{revSpineL}(t, z))
  \;\doteqind\;
  \sfname{revSpineR}\big(\sfname{mirror}(t),\; \sfname{mirror}(z)\big).
\]
Structural induction on $t$ now closes $\mathrm{Lem}_{\mathrm{tree}}$ effortlessly: for $t := \sfname{empty}$, both sides reduce to $\sfname{mirror}(z)$; for $t := \sfname{node}(l, a, r)$, instantiating the IH on $l$ with $z := \sfname{node}(z, a, r)$ rewrites the LHS in two steps to $\sfname{revSpineR}(\sfname{mirror}(l), \sfname{node}(\sfname{mirror}(r), a, \sfname{mirror}(z)))$, matching the RHS identically.

\subsection{Case Study 5: Clamped Bounds and \texorpdfstring{$\sfname{Bool}$}{Bool} Inequalities via Comparative Functions}
\label{sec:cs-comparative}

To illustrate how symmetry transfer (Proposition~\ref{prop:symmetry-transfer}), branched comparative paths (Theorem~\ref{thm:comp-generalization}), and comparative distributivity (Theorem~\ref{thm:comp-dist}) interact even in a \emph{plain syntactic TRS} ($\Rules$, $E = \emptyset$) without built-in $AC$-matching, consider $\Sorts = \{\sfname{Nat}, \sfname{List}, \sfname{Bool}\}$ with $\sfname{plus}$, $\sfname{mult}$, $\sfname{append}$, $\sfname{len}$, $\sfname{sum}$, $\sfname{sum\_acc}$, and the orthogonal comparative definitions of $\sfname{max}$ (Type~1), $\sfname{sub}$ (Type~2), and $\sfname{leq} : \sfname{Nat} \times \sfname{Nat} \to \sfname{Bool}$ (Type~2; Example~\ref{ex:comparative-defs}). Assume $\Rules \vdashind \sfname{mult}(x, y) \doteqind \sfname{mult}(y, x)$ is in the lemma store. Since $1 = \UCP(\sfname{mult})$ syntactically, Proposition~\ref{prop:symmetry-transfer} immediately unlocks $2 = \UCP_{\mathrm{sym}}(\sfname{mult})$ in the plain TRS $\Rules$.

\paragraph{(a) Clamped difference verification via composed branched paths and zero-search distributivity.}
Consider the four-variable, two-sort conjecture $e_{\mathrm{clamp}}$:
\begin{align*}
  &\sfname{sub}\Big(\sfname{mult}\big(z,\; \sfname{max}(\sfname{len}(\sfname{append}(xs, ys)),\; \sfname{plus}(\sfname{len}(xs), k))\big),\;\; \sfname{mult}(z, \sfname{len}(xs))\Big) \\
  &\quad\doteqind\;
  \sfname{max}\big(\sfname{mult}(z, \sfname{len}(ys)),\; \sfname{mult}(z, k)\big).
\end{align*}
Direct induction on $xs$ or $z$ diverges into nested four-way case splits across $\sfname{sub}$, $\sfname{mult}$, and $\sfname{max}$. Instead:
\begin{enumerate}[leftmargin=1.8em]
  \item Inside argument~1 of $\sfname{sub}$, $A \equiv \sfname{mult}(z, \sfname{max}(s_{11}, s_{12}))$ traverses $2 = \UCP_{\mathrm{sym}}(\sfname{mult})$ into Type-1 comparative $\sfname{max}$, where branch~1 ($1.1 \in \MPos(\sfname{len}(\sfname{append}(xs, ys)))$) and branch~2 ($1.1 \in \MPos(\sfname{plus}(\sfname{len}(xs), k))$) both extract $\midf \equiv \sfname{len}(xs)$. By Lemma~\ref{lem:comp-shift}(2) and $2 = \UCP_{\mathrm{sym}}(\sfname{mult})$,
  \[
    A\theta_g\downarrow \;\equiv\; \sfname{mult}(z, \sfname{len}(xs))\theta_g\downarrow \;\otimes\; \sfname{mult}\big(z, \sfname{max}(\sfname{len}(ys), k)\big)\theta_g\downarrow,
  \]
  matching the shift in argument~2 of $\sfname{sub}$.
  \item Cancelling the shared shift $\sfname{mult}(z, \sfname{len}(xs))$ across Type-2 comparative $\sfname{sub}$ via $xs := \sfname{nil}$ (Theorem~\ref{thm:comp-generalization}(1)) reduces $e_{\mathrm{clamp},L}$ ($\iff$-equivalently) to
  \[
    \sfname{sub}\big(\sfname{mult}(z, \sfname{max}(\sfname{len}(ys), k)),\; 0\big) \;\rew\; \sfname{mult}\big(z, \sfname{max}(\sfname{len}(ys), k)\big).
  \]
  \item Because $\sfname{max}$ passes the 3-term $\bot$-projectivity test of Theorem~\ref{thm:comp-dist}(2) and $2 = \UCP_{\mathrm{sym}}(\sfname{mult})$, zero-search comparative distributivity rewrites that term directly to $\sfname{max}(\sfname{mult}(z, \sfname{len}(ys)),\allowbreak \sfname{mult}(z, k)) \equiv e_{\mathrm{clamp},R}$, proving $e_{\mathrm{clamp}}$ with \emph{zero induction steps}.
\end{enumerate}

\paragraph{(b) Closing a diverging inductive proof on non-monomorphic $\sfname{Bool}$.}
Now consider a genuinely inductive three-sort $\sfname{Bool}$ conjecture $e_{\mathrm{bool}}$ (where~\cite{Aoto08,UrsoKounalis04} do not apply because $\sfname{Bool}$ has two constants $\sfname{true}, \sfname{false}$, and Presburger reductions~\cite{FalkeKapur12,GieslKapur03} do not apply due to nonlinear $\sfname{mult}$ and list recursion):
\begin{align*}
  &\sfname{leq}\Big(\sfname{sum\_acc}\big(xs,\; \sfname{mult}(z, \sfname{len}(\sfname{append}(ys, ws)))\big),\;\; \sfname{plus}\big(\sfname{mult}(z, \sfname{len}(ys)),\; \sfname{sum}(xs)\big)\Big) \\
  &\quad\doteqind\;
  \sfname{leq}\big(\sfname{mult}(z, \sfname{len}(ws)),\; 0\big).
\end{align*}
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{Pre-induction decoupling inside $\sfname{Bool}$:} In $e_{\mathrm{bool},L} \equiv \sfname{leq}(s_1, s_2)$, path $p_1 = 2.2.1.1 \in \MPos(s_1)$ ($\DP(\sfname{sum\_acc}) \cdot \UCP_{\mathrm{sym}}(\sfname{mult}) \cdot \UCP(\sfname{len}) \cdot \UP(\sfname{append})$) and path $p_2 = 1.2.1 \in \MPos(s_2)$ ($\UP(\sfname{plus}) \cdot \UCP_{\mathrm{sym}}(\sfname{mult}) \cdot \UCP(\sfname{len})$) both target $ys$ with $\Cctx[v] \equiv \sfname{mult}(z, \sfname{len}(v))$. Theorem~\ref{thm:comp-generalization}(1) cancels $ys := \sfname{nil}$ ($\iff$), synthesizing the decoupled $\sfname{Bool}$ lemma:
  \[
    \mathrm{Lem}_{B}:\quad
    \sfname{leq}\big(\sfname{sum\_acc}(xs, \sfname{mult}(z, \sfname{len}(ws))),\; \sfname{sum}(xs)\big)
    \;\doteqind\;
    \sfname{leq}\big(\sfname{mult}(z, \sfname{len}(ws)),\; 0\big).
  \]
  \item \emph{Unblocking the stuck $\sfname{Bool}$ induction step:} Induct on $xs$ in $\mathrm{Lem}_B$. For $xs := \sfname{nil}$, both sides normalize to $\sfname{leq}(\sfname{mult}(z, \sfname{len}(ws)), 0)$. For $xs := \sfname{cons}(a, xs')$, unfolding $\sfname{sum\_acc}$ and $\sfname{sum}$ produces the stuck $\sfname{Bool}$ subgoal $e_{\mathrm{step}}$:
  \begin{align*}
    &\sfname{leq}\Big(\sfname{sum\_acc}\big(xs',\; \sfname{plus}(a, \sfname{mult}(z, \sfname{len}(ws)))\big),\;\; \sfname{plus}(a, \sfname{sum}(xs'))\Big) \\
    &\quad\doteqind\;
    \sfname{leq}\big(\sfname{mult}(z, \sfname{len}(ws)),\; 0\big),
  \end{align*}
  where the mutated accumulator prevents $\mathrm{Lem}_B(xs')$ from matching. Applying Theorem~\ref{thm:comp-generalization}(1) to $\sfname{leq}$ on the LHS at $p'_1 = 2.1$ ($2 = \DP(\sfname{sum\_acc})$, $1 = \UP(\sfname{plus})$) and $p'_2 = 1$ ($1 = \UP(\sfname{plus})$), both with $\midf \equiv a$, cancels $a := 0$ ($\iff$) and reduces $e_{\mathrm{step}}$ \emph{directly to the induction hypothesis $\mathrm{Lem}_B(xs')$}, closing the proof in a single induction with no auxiliary accumulator lemmas.
\end{enumerate}

\section{Related Work}
\label{sec:related-work}

\paragraph{Prominent Paths, Term Partitioning, and Sound Generalization.}
Our framework directly extends the prominent-path and term-partition methodology introduced by Urso and Kounalis~\cite{UrsoKounalis03,UrsoKounalis04} and corrected and localized by Aoto~\cite{Aoto08}. Subsequent work by Shimazu, Aoto, and Toyama~\cite{ShimazuAotoToyama09} integrated Aoto's monomorphic sound generalization with Walsh's divergence critic~\cite{Walsh96} inside a rewriting-induction prover with disproof, retaining the two-way $\TPath$/$\BPath$ calculus on monomorphic sorts. None of these works internalize $\otimes$ into object-level self-decomposition and zero-search $AC$/distributivity theorems, nor do they support pass-through upward delegation, tail-recursive accumulators ($\DACP$/$\UACP$), bilateral 3-way middle-path factorizations, rewriting modulo $AC$, comparative functions ($\sfname{max}, \sfname{min}, \sfname{sub}, \sfname{leq}$), or non-monomorphic data types such as binary trees (explicitly left open in~\cite{Aoto08}).

\paragraph{Proving Inductive Theorems Without Induction and Safe Generalization.}
Toyama~\cite{Toyama91} and Aoto and Stratulat~\cite{AotoStratulat14} prove classes of inductive equations \emph{without induction} by reducing inductive validity to quasi-reducibility and ground confluence of combined reduction systems, while Kapur and Subramaniam~\cite{KapurSubramaniam00}, Giesl and Kapur~\cite{GieslKapur03}, and Falke and Kapur~\cite{FalkeKapur12} decide inductive validity by combining \emph{safe} ($\iff$-preserving) generalization with Presburger / linear-arithmetic decision procedures. Our induction-free certifications (Theorems~\ref{thm:syntactic-assoc}, \ref{thm:coincide-dist}, \ref{thm:syntactic-comm}, and~\ref{thm:comp-dist}) and comparative generalizations (Theorem~\ref{thm:comp-generalization}) differ fundamentally in both mechanism and scope:
(i)~rather than running global ground-confluence checks or Presburger solvers, a constant number of lookups of established classifications (together with the three-term $\bot$-projectivity check on comparative functions) directly certifies associativity, commutativity, and nonlinear distributivity (such as $\sfname{mult}(\sfname{sub}(x,y), z) \doteqind \sfname{sub}(\sfname{mult}(x,z), \sfname{mult}(y,z))$ and $\sfname{inorder}(\sfname{graftL}(t_1,t_2)) \doteqind \sfname{append}(\sfname{inorder}(t_2), \sfname{inorder}(t_1))$), while Theorem~\ref{thm:up-undecidable} establishes the exact $\Pi_1^0$ undecidability boundary once syntactic $\DP$ witnesses are dropped; and
(ii)~whereas Giesl and Kapur's \emph{no-theory condition}~\cite{GieslKapur03} abstracts an \emph{entire} defined call (e.g.\ $\sfname{min}(u,v) \mapsto z$) only when it is not inductively equal to any pure theory/constructor term, Theorem~\ref{thm:comp-generalization} extracts or cancels shared shifts \emph{across} the branches of $\sfname{max}, \sfname{min}, \sfname{sub}$, and $\sfname{leq}$---even when the shift is a pure constructor term $\sfname{s}(x)$ (violating the no-theory condition) or a nonlinear cross-sort term $\sfname{mult}(z, \sfname{len}(ys))$ (escaping Presburger arithmetic).

\paragraph{Heuristic Lemma Discovery and Functional Homomorphisms.}
A broad spectrum of inductive provers discover generalizations, distributivity laws, and accumulator lemmas heuristically or reactively: failure analysis of blocked subgoals in RRL~\cite{KapurSubramaniam96}, rippling critics~\cite{BundyRippling05,IrelandBundy96}, loop-initialization generalization in constrained rewriting induction for LCTRSs~\cite{FuhsKopNishida17}, \textsc{IndGen} inference rules in superposition provers such as Vampire~\cite{HajduEtAl20}, and QuickCheck-filtered theory exploration in HipSpec~\cite{ClaessenEtAl13}. Unlike reactive speculation (which must still prove speculated distributivity or generalization candidates by nested induction and prune over-generalizations via testing or backtracking), our bilateral, modulo-$AC$, and comparative rules provide zero-backtracking $\iff$-equivalences and upfront zero-search homomorphism lemmas from established classifications (analogous to catamorphism fusion in functional programming~\cite{MeijerFokkingaPaterson91}, but applicable to multi-argument contextual, accumulator, and spine-switching first-order TRSs).

\paragraph{Equational Rewriting Induction, Zippers, and Monoidal Contexts.}
Handling non-orientable and $AC$ axioms in rewriting induction has been studied extensively~\cite{Aoto06,BouhoulaKounalisRusinowitch95,JouannaudKirchner86,PetersonStickel81}, but without prominent-path term partitioning or syntactic $\iff$-sound generalization; as Example~\ref{ex:ac-ucp-counterexample} demonstrates, root $AC$-commutation introduces genuine soundness subtleties requiring direct-match completeness. Finally, from a programming-languages perspective, two-sided monoid contexts and selectable constructor paths also arise in Huet's \emph{zipper}~\cite{Huet97} and in Leijen and Lorenzen's \emph{Tail Recursion Modulo Context} (TRMC) compiler transformation~\cite{LeijenLorenzen23}, which represents non-commutative monoid evaluation contexts as left/right product contexts $L \odot \hole \odot R$. Whereas TRMC transforms recursive programs over arbitrary (possibly non-cancellative) monoids, our bilateral and poly-reflective calculi exploit the \emph{left and right cancellativity} of free spine monoids $(\Terms(\ConF)^\tau, \otimes_\delta, \bot^\tau)$ to cancel contexts and preserve inductive validity in both directions.

\section{Conclusion}
\label{sec:conclusion}

By recasting Urso, Kounalis, and Aoto's prominent-path calculus in terms of cancellative monoids of constructor normal forms, we extended term partitioning, sound generalization, and induction-free lemma generation along five complementary dimensions: (1)~pass-through upward maps, erasing down-contextual rules, and tail-recursive accumulator contextual positions ($\DACP$/$\UACP$); (2)~bilateral 3-way partitioning $\langle \lftf, \midf, \rgtf \rangle$ on unrestricted prominent paths $\MPos(t)$, together with $\otimes$-internalizing functions certifying associativity, self-decomposition, and homomorphism/distributivity laws via a constant number of lookups of established classifications (shown sharp by $\Pi_1^0$-completeness under $1 = \UP(f)$); (3)~syntactic $AC$ bootstrapping, $(i,j)$-symmetry position transfer, and equational rewriting modulo $AC$ via direct-match completeness; (4)~comparative functions ($\sfname{max}, \sfname{min}, \sfname{sub}, \sfname{diff}, \sfname{leq}, \sfname{eq}$), unlocking branched prominent paths, non-monomorphic $\sfname{Bool}$ cancellation, and zero-search comparative distributivity; and (5)~poly-reflective multi-spine sorts covering non-monomorphic algebraic data types such as binary trees.

Promising directions for future work include integrating bilateral, modulo-$AC$, comparative, and spine-indexed sound generalization into rewriting induction provers modulo $AC$, as well as extending cancellative normal-form monoids to logically constrained TRSs (LCTRSs) and quotient data types with inverses (such as integers).


\begin{thebibliography}{99}

\bibitem{Aoto06}
T.~Aoto.
\newblock Dealing with non-orientable equations in rewriting induction.
\newblock In \emph{Proc.\ 17th RTA}, volume 4098 of \emph{LNCS}, pages 242--256. Springer, 2006.

\bibitem{Aoto08}
T.~Aoto.
\newblock Sound lemma generation for proving inductive validity of equations.
\newblock In \emph{Proc.\ 28th FSTTCS}, volume~2 of \emph{LIPIcs}, pages 13--24. Schloss Dagstuhl, 2008.

\bibitem{AotoStratulat14}
T.~Aoto and S.~Stratulat.
\newblock Decision procedures for proving inductive theorems without induction.
\newblock In \emph{Proc.\ 16th PPDP}, pages 237--248. ACM, 2014.

\bibitem{BaaderNipkow98}
F.~Baader and T.~Nipkow.
\newblock \emph{Term Rewriting and All That}.
\newblock Cambridge University Press, 1998.

\bibitem{BouhoulaKounalisRusinowitch95}
A.~Bouhoula, E.~Kounalis, and M.~Rusinowitch.
\newblock Automated mathematical induction.
\newblock \emph{Journal of Logic and Computation}, 5(5):631--668, 1995.

\bibitem{BoyerMoore79}
R.~S. Boyer and J.~S. Moore.
\newblock \emph{A Computational Logic}.
\newblock Academic Press, 1979.

\bibitem{Bundy01}
A.~Bundy.
\newblock The automation of proof by mathematical induction.
\newblock In \emph{Handbook of Automated Reasoning}, volume~1, pages 845--908. MIT Press, 2001.

\bibitem{BundyRippling05}
A.~Bundy, D.~Basin, D.~Hutter, and A.~Ireland.
\newblock \emph{Rippling: Meta-Level Guidance for Mathematical Reasoning}.
\newblock Cambridge University Press, 2005.

\bibitem{ClaessenEtAl13}
K.~Claessen, M.~Johansson, D.~Ros{\'e}n, and N.~Smallbone.
\newblock Automating inductive proofs using theory exploration.
\newblock In \emph{Proc.\ 24th CADE}, volume 7898 of \emph{LNCS}, pages 392--406. Springer, 2013.

\bibitem{Comon01}
H.~Comon.
\newblock Inductionless induction.
\newblock In \emph{Handbook of Automated Reasoning}, volume~1, pages 913--962. MIT Press, 2001.

\bibitem{FalkeKapur12}
S.~Falke and D.~Kapur.
\newblock Rewriting induction + linear arithmetic = decision procedure.
\newblock In \emph{Proc.\ 6th IJCAR}, volume 7364 of \emph{LNCS}, pages 241--255. Springer, 2012.

\bibitem{FuhsKopNishida17}
C.~Fuhs, C.~Kop, and N.~Nishida.
\newblock Verifying procedural programs via constrained rewriting induction.
\newblock \emph{ACM Transactions on Computational Logic}, 18(2):14:1--14:50, 2017.

\bibitem{GieslKapur03}
J.~Giesl and D.~Kapur.
\newblock Deciding inductive validity of equations.
\newblock In \emph{Proc.\ 19th CADE}, volume 2741 of \emph{LNCS}, pages 17--31. Springer, 2003.

\bibitem{Gramlich05}
B.~Gramlich.
\newblock Strategic issues, problems and challenges in inductive theorem proving.
\newblock \emph{Electronic Notes in Theoretical Computer Science}, 125:5--43, 2005.

\bibitem{HajduEtAl20}
M.~Hajd{\'u}, P.~Hozzov{\'a}, L.~Kov{\'a}cs, J.~Schoisswohl, and A.~Voronkov.
\newblock Induction with generalization in superposition reasoning.
\newblock In \emph{Proc.\ 13th CICM}, volume 12236 of \emph{LNCS}, pages 123--137. Springer, 2020.

\bibitem{Huet97}
G.~Huet.
\newblock The zipper.
\newblock \emph{Journal of Functional Programming}, 7(5):549--554, 1997.

\bibitem{HuetHullot82}
G.~Huet and J.-M. Hullot.
\newblock Proof by induction in equational theories with constructors.
\newblock \emph{Journal of Computer and System Sciences}, 25(2):239--266, 1982.

\bibitem{HutterSengler96}
D.~Hutter and C.~Sengler.
\newblock INKA: The next generation.
\newblock In \emph{Proc.\ 13th CADE}, volume 1104 of \emph{LNCS}, pages 288--292. Springer, 1996.

\bibitem{IrelandBundy96}
A.~Ireland and A.~Bundy.
\newblock Productive use of failure in inductive proof.
\newblock \emph{Journal of Automated Reasoning}, 16(1--2):79--111, 1996.

\bibitem{JouannaudKirchner86}
J.-P. Jouannaud and H.~Kirchner.
\newblock Completion of a set of rules modulo a set of equations.
\newblock \emph{SIAM Journal on Computing}, 15(4):1155--1194, 1986.

\bibitem{KapurSubramaniam96}
D.~Kapur and M.~Subramaniam.
\newblock Lemma discovery in automating induction.
\newblock In \emph{Proc.\ 13th CADE}, volume 1104 of \emph{LNCS}, pages 538--552. Springer, 1996.

\bibitem{KapurSubramaniam00}
D.~Kapur and M.~Subramaniam.
\newblock Extending decision procedures with induction schemes.
\newblock In \emph{Proc.\ 17th CADE}, volume 1831 of \emph{LNCS}, pages 324--345. Springer, 2000.

\bibitem{KapurZhang95}
D.~Kapur and H.~Zhang.
\newblock An overview of Rewrite Rule Laboratory (RRL).
\newblock \emph{Computers \& Mathematics with Applications}, 29(2):91--114, 1995.

\bibitem{KaufmannManoliosMoore00}
M.~Kaufmann, P.~Manolios, and J.~S. Moore.
\newblock \emph{Computer-Aided Reasoning: ACL2 Case Studies}.
\newblock Kluwer Academic Publishers, 2000.

\bibitem{LeijenLorenzen23}
D.~Leijen and A.~Lorenzen.
\newblock Tail recursion modulo context: An equational approach.
\newblock \emph{Proceedings of the ACM on Programming Languages}, 7(POPL):40:1--40:30, 2023.

\bibitem{MeijerFokkingaPaterson91}
E.~Meijer, M.~Fokkinga, and R.~Paterson.
\newblock Functional programming with bananas, lenses, envelopes and barbed wire.
\newblock In \emph{Proc.\ 5th FPCA}, volume 523 of \emph{LNCS}, pages 124--144. Springer, 1991.

\bibitem{PetersonStickel81}
G.~E. Peterson and M.~E. Stickel.
\newblock Complete sets of reductions for some equational theories.
\newblock \emph{Journal of the ACM}, 28(2):233--264, 1981.

\bibitem{Reddy90}
U.~S. Reddy.
\newblock Term rewriting induction.
\newblock In \emph{Proc.\ 10th CADE}, volume 449 of \emph{LNCS}, pages 162--177. Springer, 1990.

\bibitem{Rubio02}
A.~Rubio.
\newblock A fully syntactic AC-RPO.
\newblock \emph{Information and Computation}, 178(2):515--533, 2002.

\bibitem{ShimazuAotoToyama09}
S.~Shimazu, T.~Aoto, and Y.~Toyama.
\newblock Automated lemma generation for rewriting induction with disproof.
\newblock \emph{Computer Software}, 26(2):41--55, 2009.
\newblock In Japanese.

\bibitem{Stratulat01}
S.~Stratulat.
\newblock A general framework to build contextual cover set induction provers.
\newblock \emph{Journal of Symbolic Computation}, 32(4):403--445, 2001.

\bibitem{Toyama91}
Y.~Toyama.
\newblock How to prove equivalence of term rewriting systems without induction.
\newblock \emph{Theoretical Computer Science}, 90(2):369--390, 1991.

\bibitem{UrsoKounalis03}
P.~Urso and E.~Kounalis.
\newblock ``Term partition'' for mathematical induction.
\newblock In \emph{Proc.\ 14th RTA}, volume 2706 of \emph{LNCS}, pages 352--366. Springer, 2003.

\bibitem{UrsoKounalis04}
P.~Urso and E.~Kounalis.
\newblock Sound generalizations in mathematical induction.
\newblock \emph{Theoretical Computer Science}, 323(1--3):443--471, 2004.

\bibitem{Walsh96}
T.~Walsh.
\newblock A divergence critic for inductive proof.
\newblock \emph{Journal of Artificial Intelligence Research}, 4:209--235, 1996.

\end{thebibliography}
\end{document}